%% file: generated-2/main.tex
\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{claim}{Claim}{Claims}

\newif\iflean
\leanfalse

\newcommand{\leantag}[2]{\expandafter\def\csname leanname@#1\endcsname{#2}}
\newcommand{\leanref}[1]{%
  \iflean
    \ifcsname leanname@#1\endcsname
      \unskip\nobreak\hfill{\footnotesize\textsf{Lean:} \texttt{\csname leanname@#1\endcsname}}\par
    \fi
  \fi
}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\iO}{\mathsf{iO}}
\newcommand{\Obf}{\mathsf{Obf}}
\newcommand{\Eval}{\mathsf{Eval}}
\newcommand{\Exact}{\mathsf{Exact}}
\newcommand{\Punc}{\mathsf{Punc}}
\newcommand{\negl}{\mathrm{negl}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\cor}{\mathrm{cor}}
\newcommand{\fail}{\mathrm{fail}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}

\newcommand{\cR}{\mathcal{R}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cV}{\mathcal{V}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pr}{\mathsf{P}}
\newcommand{\eqc}{\approx_c}
\newcommand{\Lstar}{L^{*}}
\newcommand{\Lcirc}{L^{\circ}}

\title{Indistinguishability Obfuscation for Quantum Channels}
\author{Aparna Gupte \\
MIT
\and
Andrew Huang \\
UC Berkeley
}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We construct an obfuscator for quantum circuits from $n$ to $m$ qubits, with measurements and discarded qubits allowed, such that for all sufficiently large $\lambda$, two circuits within a common polynomial size bound whose channels are within $2^{-64(\lambda+n+m+2)}$ of each other in diamond norm have obfuscations that no quantum adversary of size $2^\lambda$ distinguishes with advantage more than $2^{-\lambda}$. The construction assumes subexponentially secure post-quantum indistinguishability obfuscation for classical circuits and one-bit lossy functions, in the plain model. The obfuscating algorithm itself is classical, and takes as input a classical description of a quantum circuit and outputs a classically described output quantum circuit that is within $2^{-\lambda}$ of the circuit's channel in diamond norm, except with probability $2^{-\lambda}$ over the obfuscation.

An additional amplification step gives iO for pseudo-deterministic quantum circuits, under the same assumptions. The main result also implies publicly verifiable (succinct non-interactive) CVQC for BQP (and QMA) and a publicly verifiable (non-interactive) two-message proof of quantumness under standard cryptographic and complexity assumptions, in the plain model.
\end{abstract}

\paragraph{Statement of AI Usage.}
The results in this paper were found, proved and written up with extensive use of AI models. Over the next few months, the authors will check the paper in full, improve its exposition. The model used in proof discovery was GPT-6.3 Astra, and this paper was drafted and checked by Claude Opus 5.5 and GPT-6.2 Sol. The proofs are currently in the process of being formalized in Lean~4.

\newpage
\tableofcontents
\newpage

\input{sec/intro}

\paragraph{Acknowledgements.} The authors thank James Bartusek, Eli Goldin, Yael Kalai, Saachi Mutreja, Justin Raizes, Omri Shmueli, Vinod Vaikuntanathan for helpful discussions.

The authors’ access to ChatGPT (Pro subscription and API tokens) was supported by RESI, the UK AISI alignment project, and the Simons Institute for the Theory of Computing; and to Claude (Ultra subscription and API tokens) by RESI. AG was supported by NSF CNS-2534400.

\input{sec/overview}
\input{sec/prelims}
\input{sec/crypto}
\input{sec/construction}
\input{sec/compile}
\input{sec/words}
\input{sec/equal}
\input{sec/encoding}
\input{sec/encsec}
\input{sec/identities}
\input{sec/params}
\input{sec/apps}
\iflean
  \input{sec/lean}
\fi

\input{sec/refs}
\end{document}

%% file: generated-2/sec/intro.tex
\section{Introduction}\label{sec:intro}

Given a quantum circuit, with measurements and discarded qubits allowed, we would like to publish a classical program that lets anyone apply the circuit's channel to an input state of their choice, many times, while hiding how the circuit computes it. The appropriate notion of hiding is indistinguishability obfuscation: two circuits that implement the same channel should have obfuscations that no efficient adversary can tell apart, even if they use different gates, different work qubits, different measurements or different discarded qubits. Since a quantum circuit with gates from a finite set can only approximate most channels, we ask for slightly more: circuits whose channels are very close in diamond norm should have indistinguishable obfuscations.

We construct such an obfuscator in the plain model from two classical assumptions, both post-quantum and subexponentially secure: indistinguishability obfuscation (iO) for Boolean circuits, and one-bit lossy functions, keyed functions with two indistinguishable kinds of keys, under which the function is injective or has at most half as many values (\cref{def:lossy}). The obfuscation is a classical string, and evaluation uses a single copy of the input state.

\begin{theorem}[Informal version of \cref{thm:main}]\label{thm:intro}
Assume subexponentially secure post-quantum iO for classical circuits and subexponentially secure post-quantum one-bit lossy functions. Then there is a probabilistic polynomial-time obfuscator that maps a circuit $Q$ from $n$ to $m$ qubits, with channel $\Phi_Q$, to a classical string $\cO_Q$, and a quantum polynomial-time evaluator, with the following properties, for all sufficiently large security parameters $\lambda$.
\begin{itemize}
  \item \emph{Correctness.} Except with probability $2^{-\lambda}$ over $\cO_Q$, the channel $\rho \mapsto \Eval(\cO_Q, \rho)$ is within $2^{-\lambda}$ of $\Phi_Q$ in diamond norm.
  \item \emph{Security.} If $\norm{\Phi_{Q_0} - \Phi_{Q_1}}_\diamond \le 2^{-64(\lambda + n + m + 2)}$ and $Q_0, Q_1$ have size at most the size bound given to the obfuscator, then no quantum adversary of size $2^\lambda$ distinguishes $\cO_{Q_0}$ from $\cO_{Q_1}$ with advantage more than $2^{-\lambda}$.
\end{itemize}
\end{theorem}

The definitions, with the exact quantifiers and the model of adversaries, are in \cref{sec:prelims}. Correctness holds for all input states simultaneously, including states entangled with a reference system. Restricting to circuits that implement unitary channels gives iO for unitaries (\cref{cor:unitary-io}).

\paragraph{Applications.} Many uses of obfuscation need only channels with classical output whose behavior is close to a fixed function. For these the diamond distance is easy to bound, and amplification makes it as small as \cref{thm:intro} needs (\cref{sec:apps}). We obtain:
\begin{itemize}
  \item iO for pseudo-deterministic quantum circuits in the sense of \cite{BKNY23,BGMS25} (\cref{cor:pseudo-det}) and null-iO with quantum inputs (\cref{cor:null-io});
  \item witness encryption for every QMA promise problem, with classical encryption and ciphertexts, decryptable with one copy of a valid witness, that is, one that the amplified verifier of \cref{sec:we} accepts with probability exponentially close to $1$ (\cref{cor:we});
  \item for every QMA promise problem, a publicly verifiable preprocessing SNARG with classical setup and verification, adaptive soundness against non-uniform QPT provers, and statistical zero knowledge for valid amplified witnesses, in which the prover sends $\lambda + 1$ classical bits (Corollary~\ref{cor:snarg});
  \item if $\mathsf{BQP} \not\subseteq \mathsf{i.o.BPP}$, a publicly verifiable two-message proof of quantumness with classical communication, following Gheorghiu, Gupte, Havl\'{i}\v{c}ek and Liu \cite{GGHL26} (\cref{cor:poq}).
\end{itemize}
Each application uses the assumptions of \cref{thm:intro}.

\subsection{Our approach}\label{sec:approach}

The construction has three layers. The outer layer works with a Stinespring dilation $V$ of the channel, an isometry to the output and an environment. The obfuscation releases a block close to a known multiple of $V$ followed by a mask $M$ on the environment, an isometry built from pseudorandom permutations and phases; the evaluator recovers the dilation by amplitude amplification and discards the environment. Two circuits for the same channel have dilations that differ by an isometry of the environment, and the security proof applies this isometry in many small steps, each a short circuit that $M$ hides. For close channels the dilations themselves need not be close, but their Gram matrices are; the same steps move the small difference between the Gram matrices into pseudorandom rows added to the block.

The middle layer is a compiler for rectangular blocks (\cref{lem:rect-blocks}): given a circuit and two sets of coordinates, it releases a classical description of a unitary whose block between the coordinates is close to a known multiple of the original block, and it hides the difference between implementations with nearby blocks. The inner layer is an obfuscator for circuits of an even number of Hadamard gates and diagonal signs under which two circuits with \emph{equal} accepting blocks have indistinguishable obfuscations (\cref{lem:equal-blocks}). \Cref{sec:overview} explains all three layers and the encoding of bits on which the inner layer rests.

\subsection{Related work}\label{sec:related}
Several previous works study obfuscation in the classical oracle model:
\begin{itemize}
    \item Bartusek and Malavolta \cite{BM22} first constructed obfuscatation for null quantum-input circuits; our \cref{cor:snarg} modifies their constructions along with those of Waters and Wu \cite{WW} to build witness encryption and succinct arguments for QMA.
    \item Bartusek, Kitagawa, Nishimaki and Yamakawa \cite{BKNY23} constructed obfuscatation for pseudodeterministic quantum circuits with classical inputs and outputs, additionally assuming the hardness of LWE. Subsequently, Bartusek, Gupte, Mutreja and Shmueli \cite{BGMS25} dequantized the obfuscator to be entirely classical.
    \item Huang and Tang \cite{HT25} construct obfuscation for arbitrary unitary quantum programs, although their obfsucator is quantum even when the program is entirely classical described.
    \item Huang and Tang \cite{HT26} construct obfuscation for arbitrary classically-describable quantum channels, and a recent preprint by Mantri \cite{Man26} dequantizes the obfuscator. 
\end{itemize}

In the plain model, Gheorghiu, Gupte, Havl\'{i}\v{c}ek and Liu \cite{GGHL26} give conditional routes to quantum iO under further assumptions that they do not instantiate; \cref{cor:poq} follows the proof of quantumness of \cite{GGHL26}. The encoding of bits in \cref{sec:encoding} follows the subspace states and output-permutable pseudorandom permutations of Shmueli and Zhandry \cite{SZ25}, whose lemmas on obfuscated programs we use throughout \cref{sec:crypto}.

Assuming a $\mathsf{QMA}$--$\mathsf{QCIP}[2]$ gap problem, Barhoush, Morimae and Movassagh \cite[Definitions 40--41 and Theorem 42]{BMM26} rule out basing classical-output null-iO on falsifiable assumptions via quantum black-box reductions that preserve the security parameter, query the adversary classically and nonadaptively only on honest obfuscations of the challenge circuits, and convert inverse-polynomial advantage against null-iO into inverse-polynomial advantage against the assumption. We bypass this barrier by directly assuming the existence of post-quantum classical iO (which is already non-falsifiable). Independently, the proof in \cref{sec:security} changes one Stinespring dilation into the other in $2^{16R}$ steps, where $R = \lambda + n + m + 2$. The intermediate releases use partially transformed dilations, regularizing sectors, punctured PRFs and modified environment masks. The proof performs at most $2^{18R+4}$ stack comparisons and row-restoration steps in total, so the hybrid argument can lose an exponential factor in distinguishing advantage. We absorb this loss by choosing polynomially larger security parameters for the subexponentially secure primitives. The separation leaves open a construction from subexponentially secure falsifiable assumptions via such an exponentially lossy reduction.

\subsection{Organization}\label{sec:organization}

\Cref{sec:overview} is a technical overview and can be read on its own. \Cref{sec:prelims} gives the definitions and the main theorem, and \cref{sec:crypto} the cryptographic lemmas we use. \Cref{sec:construction} constructs the obfuscator and proves \cref{thm:main} assuming \cref{lem:rect-blocks}, and \cref{sec:compile} proves \cref{lem:rect-blocks} assuming \cref{lem:equal-blocks}. The rest of the paper proves that lemma: \cref{sec:words,sec:equal} reduce it to a calculus of identities between words of Hadamards and signs (\cref{lem:word-identities}), and \cref{sec:encoding,sec:encsec,sec:identities} prove that each identity preserves the obfuscation; \cref{sec:params} sets the parameters. \Cref{sec:apps} gives the applications. They use \cref{thm:main} and, for the succinct arguments, also classical iO, puncturable PRFs and an injective one-way function, which follow from the same assumptions, together with the reductions of \cite{WW}. A reader interested in the outer layers can read \cref{sec:prelims,sec:construction,sec:compile} and take \cref{lem:equal-blocks} as given; a reader interested in the inner layer can start at \cref{sec:words}.

%% file: generated-2/sec/overview.tex
\section{Technical overview}\label{sec:overview}

The construction uses a coherent test for a specified block of a circuit. For a unitary channel, the block can be a projector that determines a reflection implementing the channel. The same test also lets us recover a rectangular map. This is what we use for arbitrary channels, where the map has to produce both the visible output and a masked environment.

\subsection{From a unitary channel to an accepting block}

Consider a unitary channel $\rho\mapsto U\rho U^\dagger$. Apply $U$ to the first of two registers, swap the registers, and apply $U^\dagger$ to the first. This conjugated swap is a reflection. With the second register initially zero, it puts the desired transformed state in that register. The global phases of $U$ and $U^\dagger$ cancel, so the reflection and its negative-eigenspace projector depend only on the channel. This is the reflection used by Huang and Tang \cite{HT25}.

A circuit can represent that projector through the amplitudes that return its work to zero. If $J$ appends zero work qubits to the input of $C$, this part of $C$ is its \emph{accepting block}
\[
  B(C) = J^\dagger C J .
\]
A coherent Hadamard test with its result marked before uncomputing puts the projector in this block. Equal unitary channels thus have the same ideal block. Gate synthesis and a one-qubit real representation approximate the test by a circuit of diagonal signs and an even number of Hadamards. For such a circuit with block $B$, our obfuscator $\Exact$ publishes a coherent test with acceptance effect $B^{\mathsf T}B/4$ on successful compilations. It also gives indistinguishable descriptions for equal blocks. Running the test, negating the accepting branch and undoing the test yields a block $I-B^{\mathsf T}B/2$. In the ideal unitary example, squaring the projector leaves it unchanged, so amplification recovers the original reflection. We will use the same coherent test with a different block for general channels (Lemmas~\ref{lem:equal-blocks}, \ref{lem:hermitian-test} and~\ref{lem:real-rep}).

\subsection{Building the coherent test}

The first step in $\Exact$ is to rewrite the circuit so that each physical wire has one Hadamard. Each time a logical wire needs a Hadamard, the preparation transfers the logical state to a fresh wire initialized in $\ket+$ and keeps a record from the old wire. Later gates use the record to interpret the new wire. After rewriting, we test the accepting block by running the preparation, marking its rows with zero work output, and undoing the preparation. A two-bit label lets us mark rows in one of four branches, which gives the factor $1/4$ in the acceptance effect (\cref{sec:one-hadamard,sec:exact}).

To publish this test, we schedule its sequence of Hadamards and signs as bit preparations, phases and Hadamard outcomes. Following Shmueli and Zhandry \cite{SZ25}, the evaluator represents each logical bit by a superposition over points of an affine subspace and a classical serial number. An occupied serial admits equally many encodings of each bit value, allowing the evaluator to read the serial while keeping the logical bit coherent. When the encoded point is measured in the Hadamard basis, summing over its free coordinates imposes a linear check. The outcomes that pass retain the logical Hadamard character. We obfuscate one Boolean program for preparing points, reversing the preparation, and computing phases and readout. The evaluator can run these routines reversibly and retain the outcomes in registers to implement the coherent test (\cref{sec:encoding}).

\subsection{Comparing equal accepting blocks}

With one Hadamard per physical wire, fixing an input string $z$, the initial values $y$ of the plus wires, and an output row $r$ fixes a single path. Its sign is $(-1)^{P_r(z,y)}$ for a Boolean predicate $P_r$ computed from the circuit. The plus wires make the accepting amplitude a scaled sum over these signs. Thus equal blocks give equal signed sums, up to a row sign that cancels between the preparation and its inverse. For each fixed $z$, a disagreement of one sign can be paired with a disagreement of the opposite sign. Swapping the two auxiliary strings in each pair changes one predicate into the other. Pairing in lexicographic order lets us describe the intermediate predicate by two cutoffs and the original predicates. The proof uses separate label branches to isolate the row being edited from the rows already processed and those still to come (\cref{sec:exact,sec:equal}).

These swaps reduce to controlled flips of auxiliary bits. The encoding allows the proof to hide them by changing the hidden coordinates, phase and decoding together. It also gives two useful restrictions. For an unused bit, a sparse pseudorandom trigger lets the proof fix the outcome of its Hadamard. For an unused outcome, the serial switch lets the proof make the bit a function of its serial number. These operations justify the word identities that isolate the marks and change the sign predicates. Each intermediate word fits a common polynomial size bound, which allows us to compare its obfuscation with the next one on the path (\cref{sec:encsec,sec:identities,sec:params}).

\subsection{From exact equality to nearby blocks}

Even for equal unitary channels, two implementations can give different rounding errors when we synthesize the real circuits. Allowing the unitary channels themselves to differ introduces a second small change. The conjugated swap is obtained by applying the adjoint channel to the first register of the swap. Since the swap has operator norm one, the diamond distance between the channels bounds the operator-norm change of the conjugated swap, and the projector changes by at most half that distance. Both sources of error therefore lead to the same problem of comparing nearby accepting blocks. The bound also applies when a circuit only approximates a unitary channel. In that case its swap-test block is close to the nearby unitary's projector.

To make each comparison exact, add a small pseudorandom matrix $N_h$ generated from a puncturable pseudorandom function $h$ to the discretized block. Change one entry of the underlying block at a time. Puncture $h$ at that entry, retaining evaluation at all other entries, and replace the punctured value by a uniform value. Shift that value to cancel the change in the block. Away from wraparound, the sum of block and noise is exactly the same in the two hybrids, so $\Exact$ applies. The shifted value remains uniform modulo its range, allowing the proof to restore the full key. The small entry difference makes wraparound unlikely. The changed entries form a row-major prefix of the new block, with the rest supplied by the old block. A few row and column restrictions implement each such intermediate block (\cref{sec:compile-security}).

\subsection{Using the test for arbitrary channels}

For a general channel, keep the measurement records and discarded wires to obtain a Stinespring dilation $V$ into a visible output $\mathsf B$ and an environment $\mathsf E$. For example, to dephase a qubit one can copy its basis value into the environment and discard it, or apply a random phase flip. Keeping the coin coherent gives a second dilation obtained from the first by a Hadamard on $\mathsf E$. Both give the same output channel after discarding the environment. On input $\ket0$, their environments hold $\ket0$ and $\ket+$, respectively. This freedom in the dilation is what the full construction hides.

We first need to recover a rectangular block $T$, the transition between specified input and output coordinates of a unitary. To use the coherent test, pad $T$ to a square matrix and place it and its adjoint off the diagonal of a Hermitian matrix $A_T$. A Hadamard test gives the accepting block $B_T=(I-A_T)/2$. After the real representation, scaling and entry mask, apply $\Exact$. Running the resulting test, negating its accepting branch and undoing it gives a block close to identity minus a known multiple of $B_T^2$. Here
\[
  B_T^2 = \tfrac14(I-2A_T+A_T^2).
\]
The square $A_T^2$ is block diagonal, leaving the term linear in $T$ in the off-diagonal transition. Selecting that transition gives the rectangular compiler $\mathsf{Rel}_p$. It releases a unitary with a block close to $2\sin(\pi/(2q))T$ for $q=513$. The entry-mask argument gives security for sufficiently close blocks of the same shape (\cref{sec:compile} and Lemma~\ref{lem:rect-blocks}).

\begin{samepage}
To use the compiler, write $A$ for the matrix whose column at input $x$ and visible output $c$ is the environment vector $(\bra c\otimes I_{\mathsf E})V\ket x$. The obfuscator places $A$ in the first sector of the stack
\[
  Z(A)=\begin{pmatrix} A\\0\\0\\\theta I_D\\\theta Y \end{pmatrix}.
\]
\end{samepage}
The empty sectors give the proof space for moving the dilation. The small identity block on the $D=2^{n+m}$ columns of $A$ makes short rotations possible, and the pseudorandom rows of $Y$ absorb differences between nearby channels. Rearrange this stack back into a map from the input to the visible output and environment, apply the mask $M$ on the environment, and submit half of the resulting map as $T$. The mask is an isometry that spreads each environment basis state across its own pseudorandom addresses with pseudorandom phases. The released block is close to $\sin(\pi/(2q))(I_{\mathsf B}\otimes M)V$. Amplitude amplification recovers the masked dilation on the one input state. Its operator-norm error also controls the error on an input entangled with a reference. Discarding the environment then gives the target channel up to the stated error (\cref{sec:obfuscator} and Lemma~\ref{lem:block-amplification}).

\subsection{Hiding the choice of dilation}

The security proof uses the mask to hide short circuits applied on the environment before $M$, chosen independently of the mask keys. Basis permutations and diagonal phases can be absorbed into the obfuscated address and phase lookups. A Hadamard makes two branches interfere. The serial switch changes whether the branches share a serial number or receive distinct serial numbers, while hiding this change in the lookup. This lets the proof compare the mask with and without the Hadamard (Lemmas~\ref{lem:hide-env} and~\ref{lem:serial-switch}).

It remains to find short changes that connect the two dilations. The Gram matrix $A^\dagger A$ records the inner products of the environment vectors and is determined by the channel. Equal channels give equal Gram matrices, so a unitary aligning the two families of vectors exists on the padded environment. To implement the alignment, move only a fraction $\eta^2$ of the squared weight at a time. For one move, the two stacks consisting of $\eta A_i$ over $\theta I_D$ have the same Gram matrix. After dividing both stacks by $\theta$, their common Gram matrix is close to the identity and its inverse square root has a short power-series approximation. Right-multiplying the rescaled stacks by this inverse square root gives isometries. The proof uses block amplification to implement them approximately, then undoes one preparation and applies the other in a blank sector. The mask hides the resulting short circuit, and the rectangular compiler absorbs the approximation error (Lemmas~\ref{lem:rearrange}, \ref{lem:env-rotation} and~\ref{lem:move-fraction}).

For nearby channels, the proof changes the identity sector temporarily so that the two stacks have the same Gram matrix for the move. It restores this sector one rank-one term at a time by shifting the squared amplitude of a row of $Y$. As in the entry mask, puncturing lets us randomize and shift one value while retaining all other evaluations. The diamond distance controls the total probability of wraparound in these shifts. Each intermediate circuit has polynomial size. The subexponential security of the underlying primitives at scaled parameters allows the proof to add the losses over exponentially many comparisons (\cref{sec:security}).

%% file: generated-2/sec/prelims.tex
\section{Preliminaries}\label{sec:prelims}

\paragraph{Notation.} PPT and QPT denote classical probabilistic and quantum polynomial-time algorithms. All input and description lengths are polynomial in the security parameter. We write $[M] = \{0, \dots, M-1\}$ and identify bit strings with the integers they denote in binary, so that the order on integers is the lexicographic order on strings. We write $\Z_2$ for the field with two elements, $[E] \in \{0,1\}$ for the indicator of an event or condition $E$, and $\chi(b) = (-1)^b$. Unless stated otherwise, bits are added in $\Z_2$. The operator norm is $\norm{\cdot}_{\op}$, and $\norm{\cdot}_1$ is the trace norm. $O$, $\Omega$ and $o$ refer to the security parameter tending to infinity, and a bound that uses them holds for all sufficiently large values of it.

\paragraph{Advantage.} In \cref{def:indist} below, the guessing probability $\tfrac12 + \epsilon$ corresponds to a difference of at most $2\epsilon$ between the probabilities that $\cA$ outputs $1$ on $X_0$ and on $X_1$. When we add up errors over a sequence of hybrids we work with this difference, which is additive.

\subsection{The model and the main theorem}\label{sec:model}

The following definitions and \cref{thm:main} are the contract of this paper; their text is fixed.

\input{contract}

\begin{corollary}[Unitary iO]\label{cor:unitary-io}
Under the assumptions of \cref{thm:main}, there is an obfuscator for circuits on $n$ qubits that implement unitary channels $\rho \mapsto U\rho U^\dagger$, with the guarantees of \cref{thm:main} for $R = \lambda + 2n + 2$.
\end{corollary}

\begin{proof}
Take $m = n$ in \cref{thm:main} and restrict to circuits that implement unitary channels; then $R = \lambda + n + m + 2 = \lambda + 2n + 2$.
\end{proof}

\Cref{sec:construction} proves \cref{thm:main}, assuming \cref{lem:rect-blocks}, which \cref{sec:compile} proves from \cref{lem:equal-blocks}; \cref{sec:words,sec:equal,sec:encoding,sec:encsec,sec:identities,sec:params} prove that lemma. Internally, the construction runs every primitive at a security parameter that is a fixed polynomial in $\lambda$ and $s$.

\subsection{Classical primitives}\label{sec:primitives}

\begin{remark}[Simultaneous correctness of iO]\label{rem:io-simultaneous}
\Cref{def:io} asks for correctness on each input separately. We use the following stronger form: except with probability $2^{-\kappa}$ over the obfuscation, $\cO_C(x) = C(x)$ for every input $x$. It follows from \cref{def:io} by a standard amplification. For a circuit with several output bits, obfuscate the circuit $(x, i) \mapsto C(x)_i$, which takes the index $i$ of an output bit as an extra input. Take $O(p + \kappa)$ independent obfuscations of it and output, for each $(x,i)$, the majority of their answers. For a single $(x, i)$, by the Chernoff bound, the majority is wrong with probability at most $2^{-2(p+\kappa)}$ once the constant is large enough; a union bound over the at most $p \cdot 2^{p}$ pairs $(x, i)$ (inputs and outputs have at most $p$ bits) gives the claim. A distinguisher between the amplified obfuscations of two circuits gives one between single obfuscations, by a hybrid over the $O(p + \kappa)$ copies, so security degrades by a polynomial factor.
\end{remark}

\begin{lemma}[One-way functions from lossy functions]\label{lem:lf-owf}
Subexponentially secure post-quantum one-bit lossy functions imply subexponentially secure post-quantum one-way functions.
\end{lemma}

\begin{proof}
Let $k(u)$ be the key that $\mathsf{LF.KeyGen}(1^\lambda, 0)$ outputs on coins $u$, and consider the function $f(u, x) = (k(u), F_{k(u)}(x))$. We first show that $f$ is weakly one-way, and then amplify.

Let $\cA$ be an inverter for $f$. Given a key $k$, sample $x \in \{0,1\}^\lambda$ uniformly, run $\cA$ on $(k, F_k(x))$ and accept if the second component of its answer equals $x$. If $k \leftarrow K_0$, then $F_k$ is injective except with negligible probability, so any preimage that $\cA$ finds has second component $x$, and the test accepts with at least the probability that $\cA$ inverts $f$, minus a negligible error. (It may accept more often, since it checks only the second component.) If $k \leftarrow K_1$, then $|\im F_k| \le 2^{\lambda - 1}$ except with negligible probability, and given $F_k(x)$, no algorithm recovers $x$ with probability more than $\sum_{y \in \im F_k} \Pr[F_k(x) = y] \cdot |F_k^{-1}(y)|^{-1} = |\im F_k| / 2^\lambda \le 1/2$. By security of the lossy function against size $2^{\lambda^\vartheta}$, an inverter of size at most $2^{\lambda^\vartheta}/2$ therefore succeeds with probability at most $3/4$ for all sufficiently large $\lambda$.

To amplify, fix $0 < \alpha < \min(1, \vartheta)$ and put $p = 2^{-\lambda^\alpha}$. Apply the hardness amplification theorem of Holenstein and Schoenebeck \cite[Theorem 10]{HS10} to $\lambda$ independent copies of $f$ with the AND predicate, threshold $3/4$ and excess $p/2$. Since $(3/4)^\lambda < p/2$ for large $\lambda$, an algorithm of size $1/p$ that inverts all $\lambda$ copies with probability $p$ would give an algorithm of size $\poly(\lambda, 1/p) < 2^{\lambda^\vartheta}/2$ that inverts one copy with probability above $3/4$, which we have excluded. The $\lambda$-fold function has input length at most $C\lambda^d$ for constants $C, d$. At an input length $N$, take $\lambda = \lfloor (N/C)^{1/d} \rfloor$ and pass the remaining input bits through unchanged; an inverter of the padded function inverts the $\lambda$-fold one. So there is a one-way function at every large input length, subexponentially secure in it with any exponent below $\alpha/d$. The reduction of \cite{HS10} calls the inverter on classical inputs; against adversaries with quantum advice, each call uses a fresh copy of the advice, which multiplies the size by the number of calls and is absorbed in $\poly(\lambda, 1/p)$.
\end{proof}

\begin{definition}[Puncturable PRF]\label{def:pprf}
A puncturable pseudorandom function (P-PRF) is a tuple of efficient classical algorithms $(\mathsf{F}, \Punc, \Eval)$ with the following interface.
\begin{itemize}
  \item $\mathsf{F} \colon \{0,1\}^\kappa \times \{0,1\}^n \to \{0,1\}^m$ is deterministic polynomial-time.
  \item $k\{S\} \leftarrow \Punc(k, S)$ is PPT; it takes a key and a polynomial-size set $S \subseteq \{0,1\}^n$ and outputs a punctured key.
  \item $\Eval(k\{S\}, x)$ is deterministic polynomial-time and evaluates the punctured key at $x$.
\end{itemize}
We require the following for polynomially bounded $n, m$.
\begin{itemize}
  \item \textbf{Correctness.} For every $k$, $S$, every $k\{S\}$ in the support of $\Punc(k, S)$ and every $x \notin S$, $\Eval(k\{S\}, x) = \mathsf{F}(k, x)$.
  \item \textbf{(Post-quantum) security.} For every fixed $S$, with $k \leftarrow \{0,1\}^\kappa$, $k\{S\} \leftarrow \Punc(k, S)$ and independent uniform $u_x \in \{0,1\}^m$ for $x \in S$,
  $(k\{S\}, (\mathsf{F}(k, x))_{x \in S}) \approx_{f,\epsilon} (k\{S\}, (u_x)_{x \in S})$.
\end{itemize}
\end{definition}

\begin{lemma}[Generators and puncturable PRFs]\label{lem:prg-pprf}
Suppose subexponentially secure post-quantum one-way functions exist. Then for some constant $\beta > 0$:
\begin{enumerate}
  \item there is an efficient length-doubling $G \colon \{0,1\}^\kappa \to \{0,1\}^{2\kappa}$ such that $G(x)$, for uniform $x$, and a uniform string are $(2^{\kappa^\beta}, 2^{-\kappa^\beta})$-indistinguishable;
  \item for all polynomially bounded $n, m, t$ there is a P-PRF $\{0,1\}^\kappa \times \{0,1\}^n \to \{0,1\}^m$ whose security for sets of at most $t$ points holds against adversaries of size $2^{\kappa^\beta} - \poly(\kappa, n, m, t)$ with advantage at most $(2n + m)t\,2^{-\kappa^\beta}$.
\end{enumerate}
Both hold against adversaries with classical or with quantum advice, as in \cref{def:indist}.
\end{lemma}

\begin{proof}
The first part uses the construction of Mazor and Pass \cite{MP23}, whose theorems are stated for classical adversaries. We use the version with subexponential security against quantum circuits with either kind of advice \cite{CN128}.
\iflean
The Lean theorem \nolinkurl{QuantumModel.OneWayFunctionExists.generatorExists} proves part 1. It appears in \nolinkurl{LossyFunctions/OneShot/OneWay/Generator.lean} and concludes \nolinkurl{QuantumModel.GeneratorExists}.
\fi

For the second part, use the tree construction of Goldreich, Goldwasser and Micali \cite{GGM86}: write $G(s) = (G_0(s), G_1(s))$, let the seed of the root be $k$ and the seeds of the children of a node with seed $s$ be $G_0(s)$ and $G_1(s)$, and let $\mathsf F(k, x)$ be the first $m$ bits of $G_1(s_0)G_1(s_1)\cdots G_1(s_{q-1})$, where $s_0$ is the seed of the leaf $x$, $s_{i+1} = G_0(s_i)$ and $q = \lceil m/\kappa\rceil \le m$. For a set $S$ of at most $t$ leaves, let $T$ be the set of internal nodes on the paths from the root to the leaves of $S$, so $|T| \le nt$. If $S$ is empty, the punctured key is $k$ itself. Otherwise it consists of the pairs of a node, given by its prefix, and its seed, for the nodes that are not in $T \cup S$ but whose parent is in $T$; for $x \notin S$, walking from the root along the path of $x$, the first node not in $T$ exists and is such a node, and $\Eval$ descends from it. This gives correctness.

For security, list the nodes of $T$ in order of depth, $v_1, \dots, v_{|T|}$, and let $H_i$ be the real experiment except that the two child seeds of each of $v_1, \dots, v_i$ are drawn uniformly and independently instead of as $G(s_{v})$. In $H_{i-1}$ the seed of $v_i$ is uniform and independent of everything else, since $v_i$ is the root or a child of an earlier node of $T$, and it is used only to compute the children of $v_i$, since $v_i$ is on a path and so its seed is not in the punctured key. So $H_{i-1}$ and $H_i$ differ by replacing one output of $G$ on a uniform seed by a uniform string, which costs $2^{-\kappa^\beta}$. In $H_{|T|}$ the punctured key consists of uniform independent seeds, and the seeds of the leaves of $S$ are uniform and independent of it; replacing $G(s_0), \dots, G(s_{q-1})$ for each such leaf by uniform strings, one at a time, costs at most $qt\,2^{-\kappa^\beta}$ and makes the values $(\mathsf F(k, x))_{x \in S}$ uniform and independent of the punctured key. Now the leaf seeds of $S$ are no longer used. Undo the hybrids $H_{|T|}, \dots, H_0$ in reverse order, with the uniform values kept fixed: each step again replaces one output of $G$, at cost $2^{-\kappa^\beta}$, and the final experiment has the real punctured key together with independent uniform values, the ideal experiment of \cref{def:pprf}. Each reduction samples the rest of the tree classically, at polynomial cost, and runs the adversary once on a classical challenge, so it applies to quantum adversaries with classical or quantum advice. The total advantage is at most $(2nt + mt)\,2^{-\kappa^\beta} \le (2n + m)t\,2^{-\kappa^\beta}$.
\end{proof}

By \cref{lem:lf-owf}, \cref{lem:prg-pprf} applies under our assumptions.

\begin{definition}[Output-permutable PRP {\cite{SZ25}}]\label{def:op-prp}
An output-permutable pseudorandom permutation (OP-PRP) for a class $\mathcal{G}$ of permutations is a tuple of efficient algorithms
\[
  (\Pi, \Pi^{-1}, \mathsf{Permute}, \Eval, \Eval^{-1})
\]
with the following properties.
\begin{itemize}
  \item \textbf{Efficient permutations.} For every key $k$ and block length $b$, $\Pi(k, \cdot)$ is a permutation of $\{0,1\}^b$ with inverse $\Pi^{-1}(k, \cdot)$.
  \item \textbf{Correctness.} For every $\Gamma \in \mathcal{G}$ on this domain, every bit $c$, and $k_{\Gamma, c} \leftarrow \mathsf{Permute}(k, \Gamma, c)$,
  \[
    \Eval(k_{\Gamma,c}, \cdot) = \Gamma^c \circ \Pi(k, \cdot), \qquad \Eval^{-1}(k_{\Gamma,c}, \cdot) = \Pi^{-1}(k, \cdot) \circ \Gamma^{-c}.
  \]
  \item \textbf{(Post-quantum) security.} For every such $\Gamma$ and uniform $k \leftarrow \{0,1\}^\kappa$,
  \[
    \mathsf{Permute}(k, \Gamma, 0) \approx_{f,\epsilon} \mathsf{Permute}(k, \Gamma, 1).
  \]
\end{itemize}
\end{definition}

%% file: generated-2/contract.tex
%

\begin{definition}[Adversaries and indistinguishability]\label{def:indist}
An adversary of size at most $f(\lambda)$ is a quantum circuit, which may depend on $\lambda$, with at most $f(\lambda)$ gates and qubits; its advice counts towards its size. Advice is classical, or quantum when the assumptions of \Cref{thm:main} are taken to hold against adversaries with quantum advice.
For ensembles $X_0 = (X_0(1^\lambda))_\lambda$ and $X_1 = (X_1(1^\lambda))_\lambda$ of distributions on classical strings, and functions $f \colon \mathbb{N} \to \mathbb{N}$ and $\epsilon \colon \mathbb{N} \to [0,1]$, we write $X_0 \approx_{f,\epsilon} X_1$ if for all sufficiently large $\lambda$ and every adversary $\mathcal{A}$ of size at most $f(\lambda)$,
\[
  \Pr\bigl[\mathcal{A}(1^\lambda, x) = b \;:\; b \leftarrow \{0,1\},\ x \leftarrow X_b(1^\lambda)\bigr] \le \tfrac12 + \epsilon(\lambda).
\]
A primitive with a security parameter $\kappa$ is \emph{subexponentially secure} if its security condition holds with $(f, \epsilon) = (2^{\kappa^c}, 2^{-\kappa^c})$ for some constant $c > 0$.
\end{definition}

\begin{definition}[Circuits and their channels]\label{def:circuits}
Fix a finite gate set of bounded arity whose entries are computable to $k$ bits of precision in time $\mathrm{poly}(k)$. Circuits may also use Hadamard gates, the phase gate $\mathrm{diag}(1, i)$, adjoints and controlled versions of gates, and reversible classical computation, each counted as bounded-arity gates. A circuit $Q$ from $n$ to $m$ qubits takes $n$ input qubits, may initialize work qubits in $|0\rangle$, measure qubits in the computational basis and discard qubits, and outputs $m$ qubits; $\Phi_Q$ denotes the channel it implements, from $n$-qubit to $m$-qubit states. The size of $Q$ bounds its number of wires, its number of gates and the length of its description. For linear maps $\Phi$ from $n$-qubit to $m$-qubit operators,
\[
  \|\Phi\|_\diamond = \sup_{\rho} \bigl\|(\Phi \otimes \mathrm{id}_{n})(\rho)\bigr\|_1,
\]
the supremum over states $\rho$ on $2n$ qubits.
\end{definition}

\begin{definition}[Quantum channel iO]\label{def:channel-io}
A scheme consists of a pair of algorithms $(\mathsf{Obf}, \mathsf{Eval})$ with public parameters $(1^\lambda, 1^s, n, m)$ and the following interface.
\begin{itemize}
  \item $\mathcal{O}_Q \leftarrow \mathsf{Obf}(1^\lambda, 1^s, Q)$. A PPT algorithm that takes as input the security parameter, a size bound $s$ and a circuit $Q$ of size at most $s$ from $n$ to $m$ qubits, and outputs a classical string $\mathcal{O}_Q$.
  \item $\sigma \leftarrow \mathsf{Eval}(\mathcal{O}_Q, \rho)$. A QPT algorithm that takes the obfuscation and one copy of an $n$-qubit state $\rho$ and outputs an $m$-qubit state $\sigma$.
\end{itemize}
For functions $\epsilon_{\mathrm{cor}}, \epsilon_{\mathrm{fail}}, f, \epsilon$ of $\lambda$ and $\delta$ of $\lambda$, $n$ and $m$, the scheme is a \emph{quantum channel iO with these parameters} if the following hold for every polynomial bound $s = s(\lambda)$.
\begin{itemize}
  \item \textbf{Correctness.} For all sufficiently large $\lambda$ and every circuit $Q$ of size at most $s(\lambda)$ from $n$ to $m$ qubits,
  \[
    \Pr\Bigl[\bigl\|\mathsf{Eval}(\mathcal{O}_Q, \cdot) - \Phi_Q\bigr\|_\diamond \le \epsilon_{\mathrm{cor}}(\lambda) \;:\; \mathcal{O}_Q \leftarrow \mathsf{Obf}(1^\lambda, 1^s, Q)\Bigr] \ge 1 - \epsilon_{\mathrm{fail}}(\lambda).
  \]
  \item \textbf{(Post-quantum) security.} For every two families $(Q_{0,\lambda})_\lambda$, $(Q_{1,\lambda})_\lambda$ of circuits of size at most $s(\lambda)$ from the same number $n = n(\lambda)$ to the same number $m = m(\lambda)$ of qubits, with $\|\Phi_{Q_{0,\lambda}} - \Phi_{Q_{1,\lambda}}\|_\diamond \le \delta(\lambda, n, m)$ for every $\lambda$,
  \[
    \mathsf{Obf}(1^\lambda, 1^s, Q_{0,\lambda}) \approx_{f,\epsilon} \mathsf{Obf}(1^\lambda, 1^s, Q_{1,\lambda}).
  \]
\end{itemize}
\end{definition}

\begin{definition}[Indistinguishability obfuscation]\label{def:io}
An indistinguishability obfuscator $\mathsf{iO}$ for Boolean circuits is a PPT algorithm taking as input $(1^\kappa, 1^p, C)$ and outputting a classical circuit $\mathcal{O}_C$. We require the following for every polynomial $p = p(\kappa)$.
\begin{itemize}
  \item \textbf{Correctness.} For every circuit $C$ of size at most $p$ and every input $x$,
  $\Pr[\mathcal{O}_C(x) = C(x) : \mathcal{O}_C \leftarrow \mathsf{iO}(1^\kappa, 1^p, C)] \ge 1 - \mathrm{negl}(\kappa)$.
  \item \textbf{(Post-quantum) security.} For every two families of circuits $C_0, C_1$ of size at most $p$ that agree on every input,
  $\mathsf{iO}(1^\kappa, 1^p, C_0) \approx_{f,\epsilon} \mathsf{iO}(1^\kappa, 1^p, C_1)$,
  with $(f,\epsilon) = (2^{\kappa^c}, 2^{-\kappa^c})$ for subexponential security.
\end{itemize}
\end{definition}

\begin{definition}[One-bit lossy functions]\label{def:lossy}
A one-bit lossy function (LF) scheme consists of two classical algorithms $(\mathsf{LF.KeyGen}, \mathsf{LF.F})$ with the following interface.
\begin{itemize}
  \item $\mathsf{pk} \leftarrow \mathsf{LF.KeyGen}(1^\lambda, b)$. A PPT algorithm that takes a security parameter $\lambda$ and a mode bit $b$ and outputs a public key.
  \item $y = \mathsf{LF.F}(\mathsf{pk}, x)$. A deterministic polynomial-time algorithm that maps $x \in \{0,1\}^\lambda$ to $y \in \{0,1\}^m$ for some $m \ge \lambda$.
\end{itemize}
Write $K_b = \mathsf{LF.KeyGen}(1^\lambda, b)$ for the key distribution and $F_k = \mathsf{LF.F}(k, \cdot)$. We require the following.
\begin{itemize}
  \item \textbf{Statistical correctness in injective mode.} $\Pr_{k \leftarrow K_0}\bigl[|\mathrm{im}\, F_k| = 2^\lambda\bigr] \ge 1 - \mathrm{negl}(\lambda)$.
  \item \textbf{Statistical correctness in lossy mode.} $\Pr_{k \leftarrow K_1}\bigl[|\mathrm{im}\, F_k| \le 2^{\lambda - 1}\bigr] \ge 1 - \mathrm{negl}(\lambda)$.
  \item \textbf{(Post-quantum) security.} For every polynomial $p$ there is a negligible $\epsilon$ with $K_0 \approx_{p, \epsilon} K_1$. For subexponential security we require $K_0 \approx_{2^{\lambda^\vartheta}, 2^{-\lambda^\vartheta}} K_1$ for some constant $\vartheta > 0$.
\end{itemize}
\end{definition}

\begin{remark}[Representations]\label{rem:representations}
The following choices of representation are part of the definitions above.
\begin{itemize}
  \item \textbf{Inputs of adversaries.} An adversary reads its input from a register of a fixed width $w$: a string of length exactly $w$ as it is, or a string $x$ of length at most $w$ as $x10^{w-|x|}$ on $w+1$ qubits. Every qubit, advice included, counts towards its size. Quantum advice is a pure state on the advice qubits.
  \item \textbf{Circuits.} A circuit is a list of instructions, each a gate on a list of wires or a measurement of one wire in the computational basis; discarding is tracing out, at the end, the wires that are not outputs. An instruction that names a wire that does not exist acts as the identity. Reversible classical computation means the gates $X$, CNOT and Toffoli, each with at most one further control; any other reversible gate of bounded arity can be put in the gate set.
  \item \textbf{Functions.} The error $\epsilon$ in $\approx_{f,\epsilon}$ may be any real-valued function. A polynomial bound $s$ is a function $s(\lambda) = P(\lambda)$ for a polynomial $P$.
  \item \textbf{Algorithms.} $\mathsf{Obf}$ is defined on every circuit, with no requirement on circuits larger than $s$. A QPT algorithm $\mathsf{Eval}$ is a polynomial-time classical algorithm that, given $\mathcal{O}_Q$, $n$ and $m$, prints a circuit whose input register holds $\rho$, whose work qubits start in $|0\rangle$ and whose output is a fixed block of $m$ wires. The obfuscated circuit $\mathcal{O}_C$ of \Cref{def:io} has the input and output lengths of $C$. In \Cref{def:lossy}, $\mathsf{LF.F}(\mathsf{pk}, \cdot)$ is defined on every key, with an output length $m(\lambda)$ that depends only on $\lambda$.
\end{itemize}
\end{remark}

\begin{theorem}\label{thm:main}
Assume that subexponentially secure post-quantum indistinguishability obfuscation for Boolean circuits (\Cref{def:io}) and subexponentially secure post-quantum one-bit lossy functions (\Cref{def:lossy}) exist. Then there is a quantum channel iO (\Cref{def:channel-io}) with parameters
\[
  R = \lambda + n + m + 2, \qquad
  \delta = 2^{-64R}, \qquad
  \epsilon_{\mathrm{cor}}, \epsilon_{\mathrm{fail}} \le 2^{-\lambda}, \qquad
  (f, \epsilon) = (2^\lambda, 2^{-\lambda}).
\]
\end{theorem}

%% file: generated-2/sec/crypto.tex
\section{Cryptographic lemmas}\label{sec:crypto}

This section states the facts about obfuscated programs that the security proof of \cref{sec:encsec} uses. All three are lemmas of Shmueli and Zhandry \cite{SZ25}; for each we say how to obtain the form we need. In each, the adversary receives the entire obfuscated program, including all of its functionalities, and the program is a classical circuit obfuscated by $\iO$.

We write $e_{\mathrm{io}}$, $e_{\mathrm{prf}}$ and $e_{\mathrm{swap}}$ for bounds on the difference of acceptance probabilities in one iO hybrid, one puncturing hybrid and one change of the bit of a permuted key (\cref{lem:permute-outputs}), against the size of adversary under consideration. The size of a reduction includes the time needed to generate the rest of the experiment. Throughout this section we assume subexponentially secure post-quantum iO and one-way functions, which our assumptions give by \cref{lem:lf-owf}.

\subsection{Random sparse triggers}

An injective one-way function is the one primitive here that we do not take from a single source. Its construction is that of Bitansky, Paneth and Wichs \cite[Sections 3.1 and 3.2]{BPW16}; we prove its security against quantum circuits of subexponential size, and replace the hashing theorem they cite by a direct estimate.

\begin{lemma}[Injective one-way functions]\label{lem:injective-owf}
Assume subexponentially secure post-quantum iO for Boolean circuits and a one-way function as given by \cref{lem:lf-owf}. There is a constant $\beta > 0$ such that for every large $n$ there are an efficient key sampler and an efficient keyed function $f_K \colon \{0,1\}^n \to \{0,1\}^*$ with the following properties. The probability over $K$ that $f_K$ is not injective is at most $2^{-n^\beta}$. Every quantum circuit of size $2^{n^\beta}$, with classical or quantum advice, given $(K, f_K(x))$ for a uniform $x$, outputs a preimage of $f_K(x)$ with probability at most $2^{-n^\beta}$.
\end{lemma}

\begin{proof}
We work at a parameter $\lambda$ and pass to every input length $n$ at the end. By \cref{lem:lf-owf} there is a one-way function $f \colon \{0,1\}^\lambda \to \{0,1\}^*$ and a constant $\alpha > 0$ such that every quantum circuit of size $2^{\lambda^\alpha}$, with advice of either kind, inverts $f(x)$ for uniform $x$ with probability at most $2^{-\lambda^\alpha}$. By \cref{lem:prg-pprf}, after shrinking $\alpha$, we also have a generator and a P-PRF with this security at parameter $\lambda$, and iO with this security at parameter $\lambda$ by \cref{def:io}. Each reduction below receives a classical challenge, samples the rest of its experiment classically and runs the adversary once, so it applies to adversaries with advice of either kind.

\emph{Hashing.} Let $h_S(x) = Ax + b$ with $S = (A, b)$ uniform, $A$ an $m \times \lambda$ matrix over $\mathbb F_2$; for $x \ne x'$ the pair $(h_S(x), h_S(x'))$ is uniform. We claim: for every function $D$ of $(S, z)$ with values in $[0,1]$ and every random variable $X$ on $\{0,1\}^\lambda$, independent of $S$, of min-entropy at least $k$,
\[
  \mathbb E\,D(S, h_S(X)) \le \sqrt{(1 + 2^{m-k})\,\mathbb E\,D(S, U)},
\]
with $U$ uniform on $\{0,1\}^m$ and independent of $S$. Let $p(s, z) = \Pr[S = s, h_S(X) = z]$. With $(S', X')$ an independent copy, $\sum_{s,z} p(s,z)^2 = \Pr[S = S']\Pr[h_S(X) = h_S(X') \mid S = S'] \le |\mathcal S|^{-1}(2^{-k} + 2^{-m})$, where $\mathcal S$ is the set of seeds: $X = X'$ has probability at most $2^{-k}$, and otherwise the hash values collide with probability $2^{-m}$. By Cauchy--Schwarz, $\mathbb E\,D(S, h_S(X)) = \sum p D \le (\sum p^2)^{1/2} (\sum_{s,z} D(s,z)^2)^{1/2}$, and $\sum_{s,z} D^2 \le \sum_{s,z} D = |\mathcal S|\,2^m\,\mathbb E\,D(S, U)$. Multiplying gives the claim.

\emph{Sometimes injective.} Write $H(x) = \log_2 |f^{-1}(f(x))|$ and $E_e = \{x : e - 1 \le H(x) < e\}$ for $e = 1, \dots, \lambda$. Since $f$ is one-way it is not constant, so for large $\lambda$ every $x$ lies in exactly one $E_e$. Let $g_{S,e}(x) = (f(x), h_S(x))$ with $e$ uniform in $\{1, \dots, \lambda\}$ and $m = e + 1$, and let $I_{S,e}$ be the set of $x \in E_e$ at which $g_{S,e}$ is injective, that is, no other $x'$ has $g_{S,e}(x') = g_{S,e}(x)$. For $x \in E_e$, the expected number of other $x'$ in its fiber under $f$ with $h_S(x') = h_S(x)$ is at most $2^{H(x)} 2^{-e-1} < 1/2$, so $\Pr_S[x \in I_{S,e}] > 1/2$, and $\Pr_{S,e,x}[x \in I_{S,e}] > 1/(2\lambda)$.

Let $\mathcal B$ be a quantum circuit of size $s$. We bound $\Pr[\mathcal B(S, e, g_{S,e}(x)) = x \wedge x \in I_{S,e}]$. Fix $e$ and a value $y = f(x)$ with $x \in E_e$, and let $D(S, z)$ be the probability that $\mathcal B(S, e, y, z)$ outputs an element of $f^{-1}(y)$. Given $e$ and $f(x) = y$, the input $x$ is uniform on $f^{-1}(y)$, which lies in $E_e$ and has min-entropy at least $e - 1 = m - 2$. By the claim, the conditional probability that $\mathcal B$ outputs a preimage of $y$ is at most $\sqrt{5\,\delta_{e,y}}$, where $\delta_{e,y} = \mathbb E\,D(S, U)$. Averaging and using concavity of the square root,
\[
  \Pr[\mathcal B(S, e, g_{S,e}(x)) = x \wedge x \in I_{S,e}] \le \sqrt{5\,\mathbb E_{e,x}\,\delta_{e, f(x)}}.
\]
The expectation is the probability that the circuit which, given $f(x)$, samples $e$, $S$ and $U$ and runs $\mathcal B$ once on $(S, e, f(x), U)$, inverts $f$. So for $s + \poly(\lambda) \le 2^{\lambda^\alpha}$ the bound is at most $\sqrt5\,2^{-\lambda^\alpha/2}$.

\emph{Commitment.} Let $G_3 \colon \{0,1\}^\lambda \to \{0,1\}^{3\lambda}$ apply the generator to the seed and then to the second half of its output, keeping the first half; two hybrids show that $G_3$ has twice the generator's error. Following Naor, the first message is a uniform $\sigma \in \{0,1\}^{3\lambda}$, and a commitment to $x \in \{0,1\}^\lambda$ with coins $\rho = (s_1, \dots, s_\lambda)$ is $\mathrm{COM}(x, \sigma; \rho) = (G_3(s_i) \oplus x_i\sigma)_{i \le \lambda}$. If two different messages have equal commitments under $\sigma$, then $\sigma = G_3(s) \oplus G_3(s')$ for some seeds $s, s'$, which has probability at most $2^{2\lambda - 3\lambda} = 2^{-\lambda}$ over $\sigma$. For every fixed $x$, replacing the $G_3(s_i)$ by uniform strings one at a time shows that $\mathrm{COM}(x, \sigma; \rho)$ and $\mathrm{COM}(0^\lambda, \sigma; \rho)$, given $\sigma$, are within $4\lambda$ times the generator's error.

\emph{A weak injective one-way function.} Let $\mathsf F$ be the P-PRF with outputs of $\lambda^2$ bits, and $C_{\sigma, k}(x) = \mathrm{COM}(x, \sigma; \mathsf F(k, x))$. The key is $K = \cO(C_{\sigma, k})$, an obfuscation with simultaneous correctness error $2^{-\lambda}$ (\cref{rem:io-simultaneous}) of the circuit padded to the largest size below, and $F_K(x) = K(x)$. If the obfuscation is correct on every input and $\sigma$ is binding, $F_K$ is injective, since distinct inputs give commitments to distinct messages. So $F_K$ is not injective with probability at most $2^{1-\lambda}$.

Let $\cA$ be a quantum circuit of size $s$, $x$ uniform, and consider the probability that $\cA$ outputs $x$ in the following experiments.
\begin{enumerate}
\item $\cA$ gets $(K, K(x))$.
\item $\cA$ gets $(K, M)$ with $M = C_{\sigma,k}(x)$: this changes the probability by at most $2^{-\lambda}$, the probability that $K(x) \ne C_{\sigma,k}(x)$.
\item $K$ obfuscates the circuit that outputs $M$ on $x$ and $\mathrm{COM}(x', \sigma; \Eval(k\{x\}, x'))$ on $x' \ne x$, with $k\{x\}$ the key punctured at $x$. It computes the same function, so the change is at most the iO error.
\item $M = \mathrm{COM}(x, \sigma; \rho)$ with uniform coins $\rho$: at most the P-PRF error.
\item $M = \mathrm{COM}(0^\lambda, \sigma; \rho)$: at most $4\lambda$ times the generator's error.
\item $K$ obfuscates the circuit that outputs $M$ on $x$ and $C_{\sigma,k}(x')$ on $x' \ne x$: the same function, so at most the iO error.
\item Sample also $(S, e)$ independently. If $x \in I_{S,e}$, $K$ obfuscates the circuit that outputs $M$ on inputs $x'$ with $g_{S,e}(x') = g_{S,e}(x)$ and $C_{\sigma,k}(x')$ otherwise; if $x \notin I_{S,e}$, it is as in (6). For $x \in I_{S,e}$ the two circuits compute the same function. For every fixed value of $(x, S, e, \sigma, k, \rho)$, the two obfuscated circuits are therefore equal or of the same function, so iO security for that fixed pair, applied to a reduction that has these values built in, bounds the change by the iO error.
\end{enumerate}
In (7), $\Pr[\cA \text{ outputs } x] \le \Pr[x \notin I_{S,e}] + \Pr[\cA \text{ outputs } x \wedge x \in I_{S,e}]$. The first term is below $1 - 1/(2\lambda)$. For the second, the circuit $\mathcal B$ that, given $(S, e, w)$, samples $\sigma, k, \rho$, builds the obfuscation of the circuit of (7) with $w$ in place of $g_{S,e}(x)$ and the message $\mathrm{COM}(0^\lambda, \sigma; \rho)$, and runs $\cA$ once, gives $\cA$ exactly its view in (7) when $w = g_{S,e}(x)$ and $x \in I_{S,e}$. So the second term is at most $\sqrt5\,2^{-\lambda^\alpha/2}$. Since $F_K$ is injective except with probability $2^{1-\lambda}$, an output that is a preimage is $x$ itself except with this probability. Adding up, for some $\beta_0 > 0$ and large $\lambda$, every quantum circuit of size $2^{\lambda^{\beta_0}}$ inverts $F_K$ with probability at most $1 - 1/(2\lambda) + 2^{-\lambda^{\beta_0}} \le 1 - 1/(4\lambda)$.

\emph{Amplification.} Let $f_K$ be the product of $\lambda^2$ independent copies of $F_K$, with independent keys and inputs. It is injective unless some copy is not, which has probability at most $\lambda^2 2^{1-\lambda}$. Put $p = 2^{-\lambda^{\beta_1}}$ with $0 < \beta_1 < \beta_0$, and apply \cite[Theorem 10]{HS10} to the $\lambda^2$ copies with the AND predicate, threshold $1 - 1/(4\lambda)$ and excess $p/2$, as in the proof of \cref{lem:lf-owf}. Since $(1 - 1/(4\lambda))^{\lambda^2} \le e^{-\lambda/4} < p/2$ for large $\lambda$, a circuit of size $1/p$ that inverts all copies with probability $p$ would give a circuit of size $\poly(\lambda, 1/p) < 2^{\lambda^{\beta_0}}$ that inverts one copy with probability above $1 - 1/(4\lambda)$, which is excluded. The reduction of \cite{HS10} calls the inverter several times on classical inputs, each call with its own copy of any quantum advice, and this factor is inside $\poly(\lambda, 1/p)$. Finally, the input length of $f_K$ is at most $C\lambda^d$ for constants $C, d$; at an input length $n$, take $\lambda = \lfloor (n/C)^{1/d} \rfloor$ and pass the remaining input bits through unchanged, which keeps injectivity and one-wayness. Any $\beta < \beta_1/d$ then satisfies the lemma for large $n$.
\end{proof}

A program may test whether its input equals a hidden random string. If nothing else depends on that string, the test can be removed.

\begin{lemma}[Random sparse triggers {\cite[Lemma 17]{SZ25}}]\label{lem:sparse-trigger}
Suppose a program uses a uniform $\theta \leftarrow \{0,1\}^r$, independent of the rest of the program, only to evaluate the predicate $[x = \theta]$. Then replacing this predicate everywhere by $0$ in the obfuscated program changes the acceptance probability of every adversary of size at most $2^{r^\gamma}$ by at most $2^{-r^\gamma}$, for some constant $\gamma > 0$ and sufficiently large polynomial parameters.
\end{lemma}

\begin{proof}
We follow the hybrids of \cite[Lemma 17]{SZ25}, but replace their length-doubling generator by the injective one-way function of \cref{lem:injective-owf} and a few Goldreich--Levin bits.

\emph{The function.} By \cref{lem:injective-owf} at input length $r$ there is a keyed function $f_K \colon \{0,1\}^r \to \{0,1\}^*$ and a constant $\beta > 0$ such that $\Pr_K[f_K \text{ is not injective}] \le 2^{-r^\beta}$ and every quantum circuit of size $2^{r^\beta}$, with advice of either kind, given $(K, f_K(\theta))$ finds $\theta$ with probability at most $2^{-r^\beta}$ for large $r$.

\emph{The hard-core bits.} Let $\ell = \lceil r^{\beta/4} \rceil$ and let $R$ be a uniform $\ell \times r$ matrix over $\mathbb F_2$. We claim that a quantum circuit of size $2^{r^{\beta/4}}$ distinguishes $(K, R, f_K(\theta), R\theta)$ from $(K, R, f_K(\theta), u)$, with $u$ uniform in $\{0,1\}^\ell$, with advantage at most $2^{-r^{\beta/4}}$ for large $r$. Write $\delta$ for the advantage. By a hybrid over the $\ell$ bits, some row $R_i$ has $\langle R_i, \theta\rangle$ distinguishable from a uniform bit with advantage $\delta/\ell$, given $(K, R, f_K(\theta))$ and the bits $\langle R_j, \theta\rangle$ for $j < i$. The Goldreich--Levin theorem against quantum circuits \cite[Lemma 3 and Theorem 5]{AC02}, applied to the function $(K, x) \mapsto (K, f_K(x))$ with the key as part of its input, turns this distinguisher into a circuit of size $\poly(r\ell/\delta)$ times its size that, given $(K, f_K(\theta))$, the rows $R_j$ and the bits for $j < i$, finds $\theta$; its decoder runs the distinguisher independently, each run with its own copy of any advice.
\iflean
The Lean formalisation uses \nolinkurl{fools_dotProduct} and \nolinkurl{fools_stream} in \nolinkurl{OneShot/OneWay/GoldreichLevin.lean}.
\fi
With $a = \delta/\ell$ and accuracy parameter $c = \lceil 2/a \rceil$, the decoder's error bound $1/c + 2(rc^2 + 1)\varepsilon$ shows that the circuit succeeds with probability $\varepsilon \ge (a - 1/c)/(2(rc^2+1)) = \Omega(a^3/r)$. Guessing the at most $\ell$ earlier bits finds $\theta$ from $(K, f_K(\theta))$ alone with probability $2^{-\ell}\,\Omega(a^3/r)$. If $\delta > 2^{-r^{\beta/4}}$, this circuit has size below $2^{r^\beta}$ and success above $2^{-r^\beta}$ for large $r$, which contradicts the one-wayness of $f$.

\emph{The hybrids.} Sample $K$ and $R$ independently of $\theta$ and of the rest of the program, and let $y^* = f_K(\theta)$ and $b^* = R\theta$. Consider
\begin{enumerate}
\item the real program, with $[x = \theta]$;
\item the program with $[f_K(x) = y^* \wedge Rx = b^*]$ in every call;
\item the same with $b^*$ replaced by a uniform $b \in \{0,1\}^\ell$;
\item the program with the predicate replaced by $0$.
\end{enumerate}
If $f_K$ is injective, the predicates of (1) and (2) agree on every input, so (1) and (2) are obfuscations of equivalent programs; otherwise we lose $\Pr_K[f_K \text{ is not injective}]$. The same holds for (3) and (4) when also $b \ne R\theta$, since then only $x = \theta$ satisfies the first conjunct and it fails the second; $\Pr[b = R\theta] = 2^{-\ell}$. Between (2) and (3), a reduction given $(K, R, y^*, b^*)$ or $(K, R, y^*, b)$ samples the rest of the program, which does not depend on $\theta$, obfuscates it once and runs the adversary once, so the hard-core claim applies to it with advice of either kind. The program sizes are equal after padding to a common polynomial. Altogether the acceptance probability changes by at most
\[
  2e_{\mathrm{io}} + 2^{-r^{\beta/4}} + 2^{-\ell} + 2 \cdot 2^{-r^\beta},
\]
where $e_{\mathrm{io}}$ is the iO error for adversaries of the given size plus the reduction's overhead. With subexponential iO this is at most $2^{-r^\gamma}$ for adversaries of size $2^{r^\gamma}$, for a constant $\gamma > 0$.
\end{proof}

\subsection{Masking a puncturable PRF}

A program that uses a P-PRF key only through its values may have those values shifted by any fixed efficient function.

\begin{lemma}[Masking a P-PRF {\cite[Lemma 18]{SZ25}}]\label{lem:mask-prf}
Suppose a program uses a uniform key $k$ only through $F(x) = \mathsf{F}(k, x)$ for $x \in \mathcal{X}$. Let $D$ be an efficient function, independent of $k$, with the same input and output lengths as $F$. Here $+$ is the operation of an abelian group on the output values that is computable in polynomial time, such as bitwise addition or addition modulo $8$. Replacing $F$ everywhere by $x \mapsto F(x) + D(x)$ inside the obfuscated program costs $O(|\mathcal{X}|(e_{\mathrm{io}} + e_{\mathrm{prf}}))$.
\end{lemma}

\begin{proof}[Proof sketch]
Apply \cite[Lemma 18]{SZ25} with the two samplers $u$ and $u + D(x)$ for the value at address $x$: both are uniform, so they are the same distribution, and the lemma replaces the values one address at a time by puncturing at $x$, hardwiring the value, and changing the hardwired value. The addresses may depend on the answers to earlier queries.
\end{proof}

\subsection{Permuting the outputs of a PRP}

The last lemma is the heart of \cite{SZ25}: an obfuscated program that uses a pseudorandom permutation and its inverse cannot tell whether the permutation is followed by a fixed efficient involution.

\begin{lemma}[Permuting the outputs {\cite[Theorem 39 and Lemma 40]{SZ25}}]\label{lem:permute-outputs}
Suppose a program uses a uniform key $k$ only through a permutation $\pi = \Pi(k, \cdot)$ on $b$ bits and its inverse, where $\Pi$ is the OP-PRP for neighbor swaps described below, with key length at least $b$. Inside the obfuscated program we may simultaneously replace these by
\[
  \Gamma \circ \pi, \qquad \pi^{-1} \circ \Gamma^{-1}
\]
for any efficiently computable involution $\Gamma$ specified independently of $k$. The cost is at most $2^{2b}(2e_{\mathrm{io}} + e_{\mathrm{swap}})$. If instead the program holds a fresh uniform master key $K$ of a P-PRF, uses $K$ only to derive the keys $k_x = \mathsf F(K, x)$ at $I$-bit addresses $x$, and uses each $k_x$ only through $\Pi(k_x, \cdot)$ and its inverse, then the involution may depend efficiently on the address, provided the family of involutions is specified independently of $K$, at the cost of an additional factor $O(2^I)$ and additional terms $O(2^I(e_{\mathrm{io}} + e_{\mathrm{prf}}))$.
\end{lemma}

\begin{proof}
\emph{The primitive.} We use \cref{def:op-prp} for the class of \emph{neighbor swaps}, the transpositions $(y\ y')$ of $\{0,1\}^b$ with $y' = y + 1$ as integers, and write $e_{\mathrm{swap}}$ for its security advantage. Such an OP-PRP, with exact correctness of $\Eval$ and $\Eval^{-1}$ for both values of the bit, block length at most the key length, and subexponential security against quantum circuits with either kind of advice, follows from the length-doubling generator in part 1 of \cref{lem:prg-pprf} by the construction of \cite[Section 6.3]{CN128}.
\iflean
The corresponding Lean theorem is \nolinkurl{QuantumModel.GeneratorExists.permutableFamily} in \nolinkurl{LossyFunctions/Permutable/Quantum.lean}.
\fi

\emph{Decomposition.} Write $N = 2^b$. The involution $\Gamma$ is a product of disjoint transpositions $(a_1\ c_1) \cdots (a_q\ c_q)$ with $a_i < c_i$ and $a_1 < \dots < a_q$, and each $(a\ c)$ is the product $s_a s_{a+1} \cdots s_{c-2}\, s_{c-1}\, s_{c-2} \cdots s_a$ of $2(c - a) - 1$ neighbor swaps $s_y = (y\ y{+}1)$. So $\Gamma = s^{(1)} \cdots s^{(L)}$ with $L \le N^2$. Each partial product $\Gamma_j = s^{(1)} \cdots s^{(j)}$ and its inverse have circuits of size polynomial in $b$ and in the size of the circuit for $\Gamma$: to evaluate $\Gamma_j$ at $x$, compute which transpositions are complete, which is decided by evaluating $\Gamma$ and comparing the smaller endpoint with the current one, and within the current transposition compare $x$ with the interval already traversed and shift.

\emph{The hybrids.} Let $H_j$ be the obfuscated program in which $\pi$ and $\pi^{-1}$ are replaced by $\Gamma_j \circ \pi$ and $\pi^{-1} \circ \Gamma_j^{-1}$, so $H_0$ is the original and $H_L$ the target. From $H_j$ to $H_{j+1}$, with $s = s^{(j+1)}$:
\begin{enumerate}
  \item replace $k$ by $k_{s,0} \leftarrow \mathsf{Permute}(k, s, 0)$, evaluating $\pi$ and $\pi^{-1}$ by $\Eval$ and $\Eval^{-1}$; by correctness the function is unchanged, which costs $e_{\mathrm{io}}$;
  \item replace $k_{s,0}$ by $k_{s,1} \leftarrow \mathsf{Permute}(k, s, 1)$; the reduction receives the key, builds and obfuscates the program, and runs the adversary once, which costs $e_{\mathrm{swap}}$;
  \item now the program computes $\Gamma_j \circ s \circ \pi$ and $\pi^{-1} \circ s \circ \Gamma_j^{-1}$, the functions of $H_{j+1}$, so returning to $k$ with the circuit for $\Gamma_{j+1}$ costs $e_{\mathrm{io}}$.
\end{enumerate}
Summing over $L \le N^2$ steps gives $N^2(2e_{\mathrm{io}} + e_{\mathrm{swap}})$.

For keys at P-PRF addresses, treat one address at a time, as in \cref{lem:mask-prf}: puncture the P-PRF at the address and hardwire its value, which keeps the function; replace the value by a uniform key, at cost $e_{\mathrm{prf}}$; apply the bound above with the involution for this address, inside the surrounding program; then reverse the first two steps. There are $2^I$ addresses.
\end{proof}

%% file: generated-2/sec/construction.tex
\section{The obfuscator}\label{sec:construction}

A circuit $Q$ from $n$ to $m$ qubits has a dilation: an isometry $V$ from the input register to the output register and an environment, with $\Phi_Q(\rho) = \Tr_{\mathrm{env}}(V \rho V^\dagger)$. The obfuscator releases a classical description of a unitary that applies $V$ followed by a random isometry $M$ on the environment, and the evaluator applies it and discards everything except the output. Two circuits for the same channel have dilations that differ by an isometry of the environment, but this isometry may have no short circuit. The security proof therefore changes one dilation into the other in many small steps, each implemented by a short circuit on the environment that the mask $M$ hides. All of this rests on a compiler for rectangular blocks, \cref{lem:rect-blocks}, which \cref{sec:compile} proves.

In \cref{sec:rect} we state the compiler and the amplification that turns its output into an isometry. \Cref{sec:obfuscator} defines the obfuscator and proves correctness. \Cref{sec:hide-env} shows that the mask hides short circuits on the environment, \cref{sec:short-circuits} builds the short circuits that the proof needs, and \cref{sec:security} proves security and \cref{thm:main}.

\subsection{Rectangular blocks and amplification}\label{sec:rect}

A \emph{coordinate embedding} $J$ maps a register of $k$ qubits into a larger register by appending qubits in $\ket0$ and then relabelling the qubits. For a unitary $W$ and two coordinate embeddings $J_{\mathrm{in}}, J_{\mathrm{out}}$ into the register of $W$, of $k_{\mathrm{in}}$ and $k_{\mathrm{out}}$ qubits, the \emph{block}
\[
  T = J_{\mathrm{out}}^\dagger W J_{\mathrm{in}}
\]
is the part of $W$ that starts in the input coordinates and ends in the output coordinates. Its \emph{shape} is $(k_{\mathrm{in}}, k_{\mathrm{out}})$, and we put $v = 1 + \max\{k_{\mathrm{in}}, k_{\mathrm{out}}\}$. A \emph{block implementation} is a circuit for $W$ together with $J_{\mathrm{in}}$ and $J_{\mathrm{out}}$. Write $\Pi_{\mathrm{in}} = J_{\mathrm{in}}J_{\mathrm{in}}^\dagger$ and $\Pi_{\mathrm{out}} = J_{\mathrm{out}}J_{\mathrm{out}}^\dagger$ for the projectors onto the two sets of coordinates.

\begin{lemma}[Rectangular blocks]\label{lem:rect-blocks}
Under the assumptions of \cref{thm:main}, let $q = 513$. For every polynomial $s'$ there is a PPT algorithm $\mathsf{Rel}_p$ that takes a block implementation of size at most $s'(p)$ with $v \le p$ and outputs a classical description of a unitary circuit $W'$ with coordinate embeddings $J'_{\mathrm{in}}, J'_{\mathrm{out}}$ of the same shape. We write $\mathsf{Rel}_p(T)$ for this output, leaving the implementation and $s'$ implicit. For all sufficiently large $p$:
\begin{itemize}
  \item \textbf{Correctness.} Except with probability $2^{-p}$, the block of $W'$ satisfies $\norm{J'^\dagger_{\mathrm{out}} W' J'_{\mathrm{in}} - 2\sin(\pi/(2q))\, T}_{\op} \le 2^{-p}$.
  \item \textbf{Security.} For block implementations of the same shape whose blocks satisfy $\norm{T - T'}_{\op} \le 2^{-64(p + v + 2)}$, every quantum test of size at most $2^p$ accepts $\mathsf{Rel}_p(T)$ and $\mathsf{Rel}_p(T')$ with probabilities that differ by at most $2 \cdot 2^{-p}$.
\end{itemize}
\end{lemma}

The security statement is for two fixed implementations. When the implementations are random, for instance because they contain keys, it applies to each fixed value of the randomness and hence to the average.

To use the lemma we take $T$ close to $\sin(\pi/(2q))$ times an isometry and recover the isometry by amplitude amplification.

\begin{lemma}[Amplifying a block]\label{lem:block-amplification}
Let $q$ be a fixed odd positive integer. Let $W$ be a unitary with coordinate embeddings $J_{\mathrm{in}}, J_{\mathrm{out}}$ and block $T$, and suppose $\norm{T - \sin(\pi/(2q)) F}_{\op} \le \zeta$ for an isometry $F$. Then
\[
  W_q = \bigl((2W\Pi_{\mathrm{in}}W^\dagger - I)(I - 2\Pi_{\mathrm{out}})\bigr)^{(q-1)/2} W
  \quad\text{satisfies}\quad
  \norm{W_q J_{\mathrm{in}} - J_{\mathrm{out}} F}_{\op} \le c_q \sqrt{\zeta}
\]
for a constant $c_q$ that depends only on $q$.
\end{lemma}

\begin{proof}
\emph{The singular value planes.} Write $T = \sum_i z_i \ket{o_i}\bra{u_i}$ in a singular value decomposition, with $z_i \in [0,1]$ since $T$ is a block of a unitary, and put $z_i = \sin\theta_i$ with $\theta_i \in [0, \pi/2]$. Let $g_i = J_{\mathrm{out}}\ket{o_i}$. If $\theta_i < \pi/2$, then $WJ_{\mathrm{in}}\ket{u_i} = \sin\theta_i\, g_i + \cos\theta_i\, b_i$ for a unit vector $b_i$ with $\Pi_{\mathrm{out}} b_i = 0$; if $\theta_i = \pi/2$, then $WJ_{\mathrm{in}}\ket{u_i} = g_i$, and we put $b_i = 0$. The subspaces $\mathrm{span}(g_i, b_i)$ are mutually orthogonal: $\langle g_i, g_j\rangle = \delta_{ij}$, $\langle g_i, b_j\rangle = 0$, and $\langle b_i, b_j \rangle = 0$ for $i \ne j$, because the vectors $WJ_{\mathrm{in}}\ket{u_i}$ are orthonormal and $\langle g_i, WJ_{\mathrm{in}}u_j\rangle = \langle o_i, T u_j \rangle = z_i\delta_{ij}$. For $\theta_i = \pi/2$ the line through $g_i$ is invariant: $I - 2\Pi_{\mathrm{out}}$ negates $g_i$ and $2W\Pi_{\mathrm{in}}W^\dagger - I$ fixes it, so $W_qJ_{\mathrm{in}}\ket{u_i} = (-1)^{(q-1)/2}g_i = \sin(q\pi/2)\,g_i$. For $\theta_i < \pi/2$, on each plane, $I - 2\Pi_{\mathrm{out}}$ is the reflection that negates $g_i$, and $2W\Pi_{\mathrm{in}}W^\dagger - I$ is the reflection about $WJ_{\mathrm{in}}\ket{u_i}$, since the other vectors $WJ_{\mathrm{in}}\ket{u_j}$ are orthogonal to the plane. Their product rotates the plane by $2\theta_i$ towards $g_i$. Hence $W_qJ_{\mathrm{in}}\ket{u_i} = \sin(q\theta_i)\, g_i + \cos(q\theta_i)\, b_i$, and the block of $W_q$ is
\[
  J_{\mathrm{out}}^\dagger W_q J_{\mathrm{in}} = \sum_i \sin(q\arcsin z_i) \ket{o_i}\bra{u_i} = \sum_{k = 0}^{(q-1)/2} a_k T (T^\dagger T)^k ,
\]
where $\sin(q\arcsin z) = \sum_k a_k z^{2k+1}$ is an odd polynomial of degree $q$ (expand $\sin(q\theta)$ by de Moivre's formula, using that $q$ is odd).

\emph{The new block.} For contractions $X, Y$, telescoping over the $2k + 1$ factors gives $\norm{X(X^\dagger X)^k - Y(Y^\dagger Y)^k}_{\op} \le (2k+1)\norm{X - Y}_{\op}$. Apply this with $X = T$ and $Y = \sin(\pi/(2q))F$, for which $Y(Y^\dagger Y)^k = \sin^{2k+1}(\pi/(2q)) F$. The polynomial at $\sin(\pi/(2q))$ equals $\sin(\pi/2) = 1$, so the block $G$ of $W_q$ satisfies $\norm{G - F}_{\op} \le c'_q \zeta$ with $c'_q = \sum_k |a_k|(2k+1)$.

\emph{The isometry.} Put $X = W_qJ_{\mathrm{in}}$ and $Y = J_{\mathrm{out}}F$, two isometries with $X^\dagger Y = G^\dagger F$. Then
\[
  (X - Y)^\dagger (X - Y) = 2I - G^\dagger F - F^\dagger G = (F - G)^\dagger F + F^\dagger (F - G),
\]
using $F^\dagger F = I$, so $\norm{X - Y}_{\op}^2 \le 2 c'_q \zeta$, and $c_q = (2c'_q)^{1/2}$.
\end{proof}

\subsection{The obfuscator}\label{sec:obfuscator}

\paragraph{The dilation.} Fix a circuit $Q$ of size at most $s$ from $n$ to $m$ qubits. Replace each measurement by a CNOT that copies the measured qubit into a fresh qubit in $\ket0$, and keep the discarded qubits instead of discarding them. The resulting circuit, without measurements or discards, implements an isometry $V$ from the input register $\mathsf X$ of $n$ qubits to the output register $\mathsf B$ of $m$ qubits and an environment $\mathsf E$, which holds the copies and the discarded qubits; a circuit of size at most $s$ has at most $s$ wires and at most $s$ measurements, so we may pad $\mathsf E$ with idle qubits to the width $e_0 = 2s$, common to all such circuits. Since copying in the computational basis and then discarding the copy is a measurement, $\Phi_Q(\rho) = \Tr_{\mathsf E}(V\rho V^\dagger)$.

\paragraph{Rearranging.} Put $D = 2^{n+m}$. We regard $V$ as a matrix with $D$ columns, indexed by an input string $x$ and an output string $c$: for $x \in \{0,1\}^n$ and $c \in \{0,1\}^m$, let
\[
  A\ket{x, c} = (\bra{c}_{\mathsf B} \otimes I_{\mathsf E}) V\ket{x}.
\]
Conversely, for a linear map $Z$ from $\mathbb C^{D}$ to some register, let $\cV(Z)$ map $\mathsf X$ to $\mathsf B$ and that register by $\cV(Z)\ket{x} = \sum_{c} \ket{c} \otimes Z\ket{x, c}$. Then $\cV(A) = V$.

\begin{lemma}[Rearranging a dilation]\label{lem:rearrange}
For linear maps $Z$ from $\mathbb C^D$ and operators $U$ on their target register:
\begin{enumerate}
  \item $\norm{\cV(Z)}_{\mathrm F} = \norm{Z}_{\mathrm F}$ for the Frobenius norm, $\norm{\cV(Z)}_{\op} \le 2^{m/2}\norm{Z}_{\op}$, and $\norm{Z}_{\op} \le 2^{m/2}\norm{\cV(Z)}_{\op}$;
  \item $\cV(UZ) = (I_{\mathsf B} \otimes U)\cV(Z)$;
  \item $\bra{x, c} A^\dagger A \ket{x', c'} = \bra{c'}\Phi_Q(\ket{x'}\bra{x})\ket{c}$. In particular $A^\dagger A$ depends only on $\Phi_Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Both Frobenius norms are $\bigl(\sum_{x,c,y} |\bra{y}Z\ket{x,c}|^2\bigr)^{1/2}$. For a vector $\psi$ on $\mathsf X$, $\norm{\cV(Z)\psi}^2 = \sum_c \norm{Z(\psi \otimes \ket c)}^2 \le 2^m\norm{Z}_{\op}^2\norm\psi^2$. Conversely, for $\phi = \sum_c \phi_c \otimes \ket c$, $Z\phi = \sum_c (\bra c \otimes I)\cV(Z)\phi_c$ has norm at most $\norm{\cV(Z)}_{\op}\sum_c\norm{\phi_c} \le 2^{m/2}\norm{\cV(Z)}_{\op}\norm\phi$ by the Cauchy--Schwarz inequality. (2) holds term by term. (3) The left side is $\bra x V^\dagger (\ket c\bra{c'} \otimes I_{\mathsf E}) V\ket{x'} = \Tr\bigl((\ket c\bra{c'} \otimes I_{\mathsf E}) V\ket{x'}\bra xV^\dagger\bigr) = \bra{c'}\Tr_{\mathsf E}(V\ket{x'}\bra x V^\dagger)\ket c$.
\end{proof}

\paragraph{Parameters.} Let $R = \lambda + n + m + 2$ as in \cref{thm:main}. Let $e$ be a sufficiently large fixed power of $\lambda + s + 2$ (\cref{prop:security} says how large), let $d = d_{\mathrm{out}}(e)$ be the output length of \cref{lem:serial-switch} at parameter $e$, and put
\[
  w = 4(d + 4e + 4), \qquad p = w^2, \qquad \Lambda = p^2, \qquad \theta = 2^{-4R} .
\]
The construction acts on a logical environment of $e$ qubits, which the mask maps to $w$ qubits; $p$ is the parameter of \cref{lem:rect-blocks}; $2^{-\Lambda}$ is the precision of the pseudorandom rows below; and $\theta$ is the weight of the rows that we add to $A$.

\paragraph{The mask.} Sample a permutation $\varpi$ of $\{0,1\}^w$ as in \cref{lem:permute-outputs} and a P-PRF $\varphi \colon \{0,1\}^w \to [8]$. With $\omega = e^{i\pi/4}$, let $Q_{\mathrm{mask}}$ be the unitary on $w$ qubits and $M_t$ the isometry from $e$ to $w$ qubits given by
\[
  Q_{\mathrm{mask}}\ket{z} = \omega^{\varphi(\varpi^{-1}(z))}\ket{\varpi^{-1}(z)}, \qquad
  M_t\ket{x} = Q_{\mathrm{mask}}\bigl(\ket{x}\ket{+}^{\otimes t}\ket{0}^{\otimes(w - e - t)}\bigr),
\]
the exponent taken modulo $8$, and put $M = M_{2e+1}$. Thus $M$ spreads each basis state of the environment over $2^{2e+1}$ pseudorandom addresses, with pseudorandom eighth roots of unity as phases.

\paragraph{The random rows.} The security proof adds the difference of two Gram matrices to a set of random rows, and for that it needs rows in every direction of a spanning family of rank-one projectors. Index a family of $8D^2$ rows by the labels $\ell = (u, u', k) \in \mathcal L = [D]^2 \times [8]$, ordered lexicographically. For $u < u'$ and $k < 4$ put
\[
  v_\ell = \tfrac{1}{\sqrt2}\bigl(\ket{u} + z_k\ket{u'}\bigr), \qquad (z_0, z_1, z_2, z_3) = (1, -1, i, -i),
\]
put $v_{(u,u,0)} = \ket{u}$, and $v_\ell = \ket{0}$ for every other label, and let $P_\ell = v_\ell v_\ell^\dagger$. With a P-PRF $\ell \mapsto r_\ell \in [2^\Lambda]$, put
\[
  \gamma = 2^{-\Lambda - 4}, \qquad y_\ell = \tfrac1{16} + \gamma r_\ell \in \bigl[\tfrac1{16}, \tfrac18\bigr), \qquad Y = \sum_{\ell \in \mathcal L} \sqrt{y_\ell}\, \ket{\ell} v_\ell^\dagger .
\]

\paragraph{The stack.} Divide the logical environment into five disjoint \emph{sectors}, subspaces spanned by the basis states with fixed values of three sector bits: three copies of $\mathsf E$, a sector of dimension $D$ and one of dimension $|\mathcal L|$, which fit, with three sector values to spare, since $e \ge e_0 + 2(n + m) + 6$. A map $Z$ from $\mathbb C^D$ to the logical environment is then a column of five blocks, and we write
\begin{equation}\label{eq:stack}
  Z(A) = \begin{pmatrix} A \\ 0 \\ 0 \\ \theta I_D \\ \theta Y \end{pmatrix}, \qquad T(Z) = \tfrac12 (I_{\mathsf B} \otimes M)\cV(Z) .
\end{equation}
$T(Z)$ maps $\mathsf X$ to $\mathsf B$ and $w$ qubits, so its shape is $(n, m + w)$. \Cref{lem:compiler-blocks} gives a block implementation of $T(Z(A))$ of size polynomial in $e$, with block within $2^{-\Lambda/4}$ of $T(Z(A))$, built from $Q$ and the keys of $\varpi$, $\varphi$ and $r$.

\begin{figure}[ht]
\noindent\fbox{\begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}
\textbf{Obfuscation of a quantum channel.}
\begin{itemize}
  \item $\Obf(1^\lambda, 1^s, Q)$. Sample the keys of $\varpi$, $\varphi$ and $r$, and build the implementation of $T(Z(A))$ of \cref{lem:compiler-blocks}, padded to a common polynomial size $s'$ that covers all implementations in \cref{sec:hide-env,sec:security}. Output $\mathsf{Rel}_p(T(Z(A)))$ together with the public parameters.
  \item $\Eval(\cO, \rho)$. Let $W$ be the unitary described by $\cO$, with embeddings $J_{\mathrm{in}}, J_{\mathrm{out}}$. Place $\rho$ in the input coordinates, with all other qubits in $\ket0$, apply the unitary $W_q$ of \cref{lem:block-amplification} for $q = 513$, and output the register $\mathsf B$ of the output coordinates, discarding all other qubits.
\end{itemize}
\end{minipage}}
\end{figure}

The reflection $2W\Pi_{\mathrm{in}}W^\dagger - I = W(2\Pi_{\mathrm{in}} - I)W^\dagger$ needs only $W$, $W^\dagger$ and a sign conditioned on the non-input coordinates being zero, so $\Eval$ is QPT; $\Obf$ is PPT since $\mathsf{Rel}_p$ is.

\begin{proposition}[Correctness]\label{prop:correctness}
For all sufficiently large $\lambda$ and every circuit $Q$ of size at most $s$ from $n$ to $m$ qubits, except with probability $2^{-p} \le 2^{-\lambda}$ over $\Obf$, the channel $\rho \mapsto \Eval(\cO, \rho)$ is within $2^{-\lambda}$ of $\Phi_Q$ in diamond norm.
\end{proposition}

\begin{proof}
\emph{The block.} Let $F = (I_{\mathsf B} \otimes M)V$, with $V$ placed in the first sector, an isometry from $\mathsf X$ to $\mathsf B$ and $w$ qubits; by \cref{lem:rearrange}, $F = (I_{\mathsf B} \otimes M)\cV(Z')$ for the stack $Z'$ with $A$ in the first sector and zero elsewhere. The other two nonzero sectors of $Z(A)$ form a matrix of Frobenius norm $\theta(D + \sum_\ell y_\ell)^{1/2} \le \theta(D + D^2)^{1/2}$. By \cref{lem:rearrange}, and since the operator norm is at most the Frobenius norm,
\[
  \norm{T(Z(A)) - \tfrac12 F}_{\op} \le \tfrac{\theta}{2}(D + D^2)^{1/2} \le \theta D .
\]
The implementation of $T(Z(A))$ has a block $T'$ within $2^{-\Lambda/4}$ of $T(Z(A))$. Except with probability $2^{-p}$, \cref{lem:rect-blocks} gives a unitary $W$ whose block is within $2^{-p}$ of $2\sin(\pi/(2q))T'$, and hence within $\zeta = 2^{-p} + \theta D + 2^{-\Lambda/4}$ of $\sin(\pi/(2q))F$, using $2\sin(\pi/(2q)) \le 1$. By \cref{lem:block-amplification}, $\norm{W_qJ_{\mathrm{in}} - J_{\mathrm{out}}F}_{\op} \le c_q\sqrt\zeta$.

\emph{The channel.} For two isometries $X, Y$ and an operator $\sigma$ on their input and a reference, $\norm{(X \otimes I)\sigma(X \otimes I)^\dagger - (Y \otimes I)\sigma(Y \otimes I)^\dagger}_1 \le 2\norm{X - Y}_{\op}\norm{\sigma}_1$, by adding and subtracting $(Y \otimes I)\sigma(X\otimes I)^\dagger$ and H\"older's inequality. So the channels $\rho \mapsto W_qJ_{\mathrm{in}}\rho J_{\mathrm{in}}^\dagger W_q^\dagger$ and $\rho \mapsto J_{\mathrm{out}}F\rho F^\dagger J_{\mathrm{out}}^\dagger$ are within $2c_q\sqrt\zeta$ in diamond norm, and discarding all qubits except $\mathsf B$, a channel, does not increase this distance. Discarding them in the second process gives $\Tr_{\mathsf E}(V\rho V^\dagger) = \Phi_Q(\rho)$, since $J_{\mathrm{out}}$ only appends zeros and $M$ is an isometry on the environment. Finally $\theta D = 2^{-4R + n + m} \le 2^{-4\lambda}$, and $2^{-p}, 2^{-\Lambda/4} \le 2^{-4\lambda}$ for large $\lambda$, so $2c_q\sqrt\zeta \le 2^{-\lambda}$ for all sufficiently large $\lambda$.
\end{proof}

\subsection{Hiding a change of environment}\label{sec:hide-env}

The security proof applies short circuits to the environment before the mask. An \emph{environment circuit} on $e$ qubits is a product of Hadamard gates, reversible involutions $\ket{x} \mapsto \ket{g(x)}$ with $g \circ g = \mathrm{id}$, and diagonal phases $\ket{x} \mapsto \omega^{f(x)}\ket{x}$ with values $f(x) \in [8]$, where $g$ and $f$ are given by Boolean circuits. Its size counts the gates and the sizes of these Boolean circuits. In this subsection $T$ denotes a block from $\mathsf X$ to $\mathsf B$ and the logical environment, given by an implementation of polynomial size that does not depend on the mask keys, and $(I_{\mathsf B} \otimes M)T$ is implemented by appending the circuit of $M$. The releases below are random over the mask keys and the coins of $\mathsf{Rel}_p$. Let $\delta > 0$ be the constant of \cref{lem:serial-switch}, and fix a constant $c_E$ with $0 < c_E < \min\{1, \delta\}$.

\begin{lemma}[Hiding a change of environment]\label{lem:hide-env}
Let $T$ be a block as above and $U$ an environment circuit of polynomial size, fixed independently of the mask keys. Then for all sufficiently large $\lambda$, every quantum test of size at most $2^{e^{c_E}}$ accepts
\[
  \mathsf{Rel}_p\bigl((I_{\mathsf B} \otimes M)T\bigr) \quad\text{and}\quad \mathsf{Rel}_p\bigl((I_{\mathsf B} \otimes MU)T\bigr)
\]
with probabilities that differ by at most $\poly(e)\, 2^{-e^{c_E}}$, where the polynomial depends on the size bounds.
\end{lemma}

The proof replaces the lookups of the mask by obfuscated classical programs, so that the lemmas of \cref{sec:crypto} apply. Three facts make this possible. By \cref{lem:rect-blocks}, two implementations with the same block have indistinguishable releases. An implementation that uses a classical function $f$ only through reversible evaluation $\ket{x, y} \mapsto \ket{x, y \oplus f(x)}$ has the same unitary when $f$ is replaced by any program with the same truth table. And the rest of the release can then be generated from an obfuscation of that program. We write $\cO_f$ for an obfuscation of $f$ by \cref{def:io}, at a security parameter polynomial in $w$ and padded to a common size, with simultaneous correctness except with probability $2^{-w^2}$ (\cref{rem:io-simultaneous}).

\begin{lemma}[Disjoint supports]\label{lem:disjoint-supports}
Let $t \le w/2 - e$, let $a$ be an injective map from $\{0,1\}^e \times \{0,1\}^t$ to strings of $w/2$ bits, and let $\phi_0$ map $\{0,1\}^e \times \{0,1\}^t$ to $[8]$, such that $a$, its inverse on the image (extended by a fixed default value) and $\phi_0$ have Boolean circuits of polynomial size, fixed independently of the mask keys. Let
\[
  M_{a, \phi_0}\ket{x} = Q_{\mathrm{mask}}\Bigl(2^{-t/2}\sum_{r \in \{0,1\}^t} \omega^{\phi_0(x, r)}\ket{a(x, r)}\ket{0^{w/2}}\Bigr).
\]
Then for every block $T$ as above, every quantum test of size at most $2^{e}$ accepts the releases of $(I_{\mathsf B} \otimes M_{a,\phi_0})T$ and of $(I_{\mathsf B} \otimes M_t)T$ with probabilities that differ by at most $2^{-e}$, for all sufficiently large $\lambda$.
\end{lemma}

For $a(x, r) = (x, r, 0, \dots, 0)$ and $\phi_0 = 0$ the isometry $M_{a,\phi_0}$ is $M_t$, so the lemma says that all such preparations are interchangeable.

\begin{proof}
\emph{The obfuscated lookup.} Both implementations use the mask keys only through the classical program $\mathcal P$ that maps $z$ to $\varpi^{-1}(z)$, $y$ to $\varpi(y)$, and $y$ to $\varphi(y)$: to apply $Q_{\mathrm{mask}}$, compute $\varpi^{-1}(z)$ into a fresh register, erase $z$ by XORing $\varpi$ of the new register into it, and apply the phase $\omega^{\varphi(\cdot)}$, computing $\varphi$ into a fresh register and erasing it again. Replace $\mathcal P$ by $\cO_{\mathcal P}$. When $\cO_{\mathcal P}$ is correct on all inputs, the implemented unitary is the same, so \cref{lem:rect-blocks} applies with $T = T'$; the change costs at most $2 \cdot 2^{-p} + 2^{-w^2}$. Now a test of the release gives a test of $\cO_{\mathcal P}$, larger by $\poly(e)$, which builds the implementation from $\cO_{\mathcal P}$ and runs $\mathsf{Rel}_p$. We make this change for both implementations, at the beginning, and undo it at the end.

\emph{Removing the phases.} The state that $M_{a,\phi_0}$ feeds to $Q_{\mathrm{mask}}$ has the phase $\omega^{\phi_0(x,r)}$ on the address $(a(x,r), 0^{w/2})$. So applying $Q_{\mathrm{mask}}$ to it is the same as applying, to the state without phases, the unitary $Q_{\mathrm{mask}}$ with $\varphi$ replaced by $\varphi + \Delta_0 \bmod 8$, where $\Delta_0(y) = \phi_0(x, r)$ if $\varpi(y) = (a(x,r), 0^{w/2})$ and $\Delta_0(y) = 0$ if $\varpi(y)$ is not of this form. The function $\Delta_0$ is efficient given $\varpi$, the inverse of $a$ and $\phi_0$, and does not depend on the key of $\varphi$. By \cref{lem:mask-prf}, with addition modulo $8$ in place of XOR (in the cited proof the uniform value $u$ is replaced by $u + \Delta_0(y)$, which is again uniform), we may replace $\varphi + \Delta_0$ by $\varphi$. Now the preparation has no phases, and the phase key is ordinary again. The implementations before and after the move of the phases into the phase key have the same block, so \cref{lem:rect-blocks} compares their releases; we make this move, and the obfuscation of the lookup, before applying \cref{lem:mask-prf}.

\emph{Moving the addresses.} Split $w$ bits into two halves $(\alpha, \beta)$ of $w/2$ bits each, and define three involutions of $\{0,1\}^w$: $\Gamma_1(\alpha, \beta) = (\alpha, \beta \oplus a(\alpha))$, where $a(\alpha)$ is $a$ applied to the first $e + t$ bits of $\alpha$; $\Gamma_2(\alpha, \beta) = (\alpha \oplus \hat a(\beta), \beta)$, where $\hat a(\beta) = (x, r, 0, \dots, 0)$ if $\beta = a(x, r)$ and $\hat a(\beta) = 0$ otherwise; and $\Gamma_3(\alpha, \beta) = (\beta, \alpha)$. Each XORs into one half a function of the other half, or exchanges the halves, so each is an efficient involution independent of the keys. For $\alpha_0 = (x, r, 0, \dots, 0)$,
\[
  \Gamma_3\Gamma_2\Gamma_1(\alpha_0, 0) = \Gamma_3\Gamma_2(\alpha_0, a(x,r)) = \Gamma_3(0, a(x, r)) = (a(x,r), 0).
\]
So with $P = \Gamma_3\Gamma_2\Gamma_1$, the unphased preparation feeds $P\ket{x, r, 0}$ to $Q_{\mathrm{mask}}$. Write $Q_{\mathrm{mask}}(\varpi)$ for the mask with permutation $\varpi$. Since $(P\varpi)^{-1}P = \varpi^{-1}$, we have $Q_{\mathrm{mask}}(P\varpi)P = Q_{\mathrm{mask}}(\varpi)$. Three applications of \cref{lem:permute-outputs} to the joint forward and inverse lookup in the obfuscated program replace $\varpi$ by $\Gamma_3\varpi$, then by $\Gamma_3\Gamma_2\varpi$, then by $\Gamma_3\Gamma_2\Gamma_1\varpi = P\varpi$; each inserts one involution between the earlier ones and $\varpi$, in a program that uses the key only through $\varpi$ and its inverse. Before these steps, write the preparation of $M_{a,0}$ as the standard preparation of $M_t$ followed by the explicit involutions $P$, and obfuscate $P$ together with the lookup; both changes keep the block, so \cref{lem:rect-blocks} compares them. After the three steps the obfuscated program, $P$ followed by the lookup for $P\varpi$, computes the lookup of $Q_{\mathrm{mask}}(\varpi)$, which turns the preparation of $M_{a,0}$ into that of $M_t$.

\emph{Cost.} Choose the security parameters of $\varpi$, $\varphi$ and the inner obfuscations so that each elementary comparison in \cref{lem:mask-prf,lem:permute-outputs} costs at most $2^{-w^2}$ against size $2^{w^2}$; this is possible since all these primitives are subexponentially secure. The masking step costs $O(2^{w} \cdot 2^{-w^2})$ and each permutation step $2^{O(w)}2^{-w^2}$. The comparisons with equal blocks, at most eight in all (the obfuscation and its removal around each of the two cryptographic steps, and the two rewritings of the preparation), cost $2 \cdot 2^{-p} + 2^{-w^2}$ each. The total is $2^{O(w) - w^2} + 16 \cdot 2^{-p} \le 2^{-e}$, and every reduction has size $2^e + \poly(e) \le 2^{w^2}$.
\end{proof}

The Hadamard gates need one more idea. Two preparations can be compared through a classical lookup that sends two strings either to the same serial number or to different ones, so that their amplitudes either interfere or stay apart. \Cref{lem:serial-switch} says that obfuscations of these two lookups are indistinguishable. For $l \in \{0,1\}$ and $z \in \{0,1\}^e$ it uses permutations $\sigma_0, \sigma_1$ of $\{0,1\}^e$ and $\pi_o$ of $\{0,1\}^d$, and the lookups
\[
  f_i(l, z) = \pi_o^{-1}\bigl(\mathrm{pad}(\sigma_l(z) \,\|\, i \cdot l)\bigr), \qquad i \in \{0, 1\},
\]
where $\mathrm{pad}$ appends zeros. Thus $f_0(0, z_0) = f_0(1, z_1)$ when $\sigma_0(z_0) = \sigma_1(z_1)$, while $f_1$ is injective.

\begin{lemma}[A Hadamard gate before the mask]\label{lem:mask-hadamard}
Let $b$ be one of the $e$ qubits of the logical environment. For every block $T$ as above, every quantum test of size at most $2^{e^{c_E}}$ accepts the releases of $(I_{\mathsf B} \otimes MH_b)T$ and of $(I_{\mathsf B} \otimes M)T$ with probabilities that differ by at most $4 \cdot 2^{-e^{c_E}}$, for all sufficiently large $\lambda$.
\end{lemma}

\begin{proof}
We prove two comparisons, for every block $T$:
\[
  \text{(a)}\ M_{2e+1} \approx M_{2e+2}H_b, \qquad \text{(b)}\ M_{2e+1} \approx M_{2e+2},
\]
where $X \approx Y$ means that the releases of $(I \otimes X)T$ and $(I \otimes Y)T$ are close as in the lemma, each with half the stated error. Applying (b) to the block $H_bT$ and then (a) gives $M_{2e+1}H_b \approx M_{2e+2}H_b \approx M_{2e+1}$, which is the claim, since $M = M_{2e+1}$. In each comparison we use fresh keys $\sigma_0, \sigma_1, \pi_o$ for $f_i$, at the parameter $e$ of \cref{lem:serial-switch}, and two preparations that differ only in the choice $i \in \{0,1\}$ of lookup.

\emph{Comparison (a).} Write $x = (u, b)$ with $u \in \{0,1\}^{e-1}$. The preparation applies $H$ to $b$ and calls the result $l$; prepares a bit $c$ and a string $z \in \{0,1\}^e$ in $\ket{+}$; applies the sign $\chi(lc)$; computes the serial number $f_i(l, z)$ into a fresh register of $d$ qubits; and applies Hadamards to $l$ and $z$, calling the results $l'$ and $z'$. Before $Q_{\mathrm{mask}}$ the state is
\[
  \sum_{l, c, l', z, z'} 2^{-e - 3/2}\, \chi\bigl(l(b + c + l') + z' \cdot z\bigr) \ket{u, f_i(l, z), z', c, l', 0 \cdots 0},
\]
whose addresses use $2e + d + 1 \le w/2$ bits. For $i = 0$, fix $o = \sigma_l(z)$ and write $z_l = \sigma_l^{-1}(o)$. The two terms $l = 0, 1$ with the same $(o, c, l', z')$ have the same address. Their amplitudes $\chi(z' \cdot z_0)$ and $\chi(b + c + l' + z' \cdot z_1)$ cancel unless $c = b + l' + z' \cdot (z_0 + z_1)$, and then they add up to $2^{-e-1/2}\chi(z' \cdot z_0)$. So the state is $2^{-e-1/2}\sum_{o, z', l'} \omega^{4 z' \cdot z_0}\ket{a(x, (o, z', l'))}$ for the address map
\[
  a(x, (o, z', l')) = \bigl(u, \pi_o^{-1}(\mathrm{pad}(o)), z', b + l' + z'\cdot(z_0 + z_1), l', 0\cdots0\bigr),
\]
which is injective: the address determines $u, o, z', l'$, and then $b$. By \cref{lem:disjoint-supports} with $t = 2e + 1$, this preparation is interchangeable with $M_{2e+1}$. For $i = 1$, the serial number determines $l$ and $o$, so different $(l, z, z', c, l')$ have different addresses. Factoring out $2^{-1/2}\chi(lb)$, the amplitude of $H$ on $b$, the state is $H_b$ followed by the preparation
\[
  \ket{u, l} \mapsto 2^{-e-1}\sum_{z, z', c, l'}\chi\bigl(l(c + l') + z' \cdot z\bigr)\ket{u, f_1(l, z), z', c, l', 0\cdots0},
\]
which has the form of \cref{lem:disjoint-supports} with $t = 2e + 2$. So this preparation is interchangeable with $M_{2e+2}H_b$.

\emph{Comparison (b).} Keep $x$ unchanged, prepare $l$ and $z$ in $\ket+$, apply the phase $\omega^{2l}$, compute $f_i(l, z)$, and apply Hadamards to $l$ and $z$, with results $l', z'$. The address is $(x, f_i(l, z), z', l', 0 \cdots 0)$. For $i = 0$ and fixed $o$, the two terms $l = 0, 1$ add up to
\[
  2^{-e-1}\chi(z' \cdot z_0)\bigl(1 + \omega^2\chi(l' + z' \cdot (z_0 + z_1))\bigr),
\]
which has absolute value $2^{-e-1/2}$, since $|1 \pm i| = \sqrt2$, and whose phase is an eighth root of unity, since $1 \pm i = \sqrt2\,\omega^{\pm1}$. The free bits are $o, z', l'$, so this has the form of \cref{lem:disjoint-supports} with $t = 2e + 1$. For $i = 1$ every address has amplitude of absolute value $2^{-e-1}$ and the free bits are $l, z, z', l'$, which is the form with $t = 2e + 2$.

\emph{The switch and the cost.} In each comparison, the two preparations use the serial keys only through forward evaluations of $f_i$. Replace $f_i$ by $\cO_{f_i}$ as in the proof of \cref{lem:disjoint-supports}; then a test of the release gives a test of $\cO_{f_i}$, larger by $\poly(e)$, and \cref{lem:serial-switch} changes $i = 0$ to $i = 1$ at cost $2^{-e^{\delta}}$ against size $2^{e^{\delta}}$. At either end we use \cref{lem:disjoint-supports}, for which the inverse of the address map is efficient given the serial keys. A test of size $2^{e^{c_E}}$, with the $\poly(e)$ overhead of the reductions, has size within the bounds $2^e$, $2^{e^\delta}$ and $2^p$, so each of (a) and (b) costs at most $2^{-e^\delta} + 2 \cdot 2^{-e} + 4\cdot 2^{-p} + 2^{1-w^2} \le 2 \cdot 2^{-e^{c_E}}$ for large $\lambda$.
\end{proof}

\begin{proof}[Proof of \cref{lem:hide-env}]
Write $U = U_k \cdots U_1$ as a product of gates. For $i = k, k - 1, \dots, 1$ we remove $U_i$, the gate next to the mask, by a comparison applied to the block $U_{i-1}\cdots U_1 T$. A reversible involution $g$ gives $MU_i = M_{a, 0}$ with $a(x, r) = (g(x), r, 0, \dots, 0)$, which is injective with inverse $(g(x'), r)$ on its image; a diagonal phase $f$ gives $MU_i = M_{a, \phi_0}$ with $a(x, r) = (x, r, 0, \dots, 0)$ and $\phi_0(x, r) = f(x)$. In both cases \cref{lem:disjoint-supports} compares $MU_i$ with $M = M_{2e+1}$. A Hadamard gate is \cref{lem:mask-hadamard}. Each step costs at most $4 \cdot 2^{-e^{c_E}}$, and $k$ is polynomial in $e$.
\end{proof}

\subsection{Short circuits}\label{sec:short-circuits}

This subsection builds the circuits that the security proof needs: block implementations of the stacks, and environment circuits that change one stack into the next. We first describe circuits with exact scalar gates and then their precision.

\paragraph{Normalization.} For a real number $\nu > 0$, an operator $C$ between two registers \emph{has normalization} $\nu$ if there is a block implementation of polynomial size whose block is $C/\nu$.

\begin{lemma}[Combining blocks]\label{lem:normalization}
If $C_1$ and $C_2$ have normalizations $\nu_1$ and $\nu_2$, then $C_2C_1$ has normalization $\nu_1\nu_2$ and $C_1^\dagger$ has normalization $\nu_1$. If $C_1, \dots, C_k$, with $k$ polynomial, map between the same registers and have normalizations $\nu_1, \dots, \nu_k$, then $\sum_i c_iC_i$, for complex $c_i$, has normalization $\nu$ for every $\nu > 0$ with $\nu \ge \sum_i |c_i|\nu_i$. Here the selector amplitudes and phases of the proof are taken to be exact; with the gates of \cref{def:circuits} they are rounded as in the paragraph \emph{Precision} of the proof of \cref{lem:compiler-blocks}, which bounds the resulting error.
\end{lemma}

\begin{proof}
For the product, run the implementation of $C_1$ and then that of $C_2$ on its output coordinates, with separate work. The second circuit does not touch the work of the first, so projecting that work onto zero at the end is the same as projecting it between the two circuits, and the block is $(C_2/\nu_2)(C_1/\nu_1)$. For the adjoint, run the inverse circuit with the two embeddings exchanged. For the sum, drop the terms with $c_i = 0$, which contribute nothing, and prepare a selector register in $\sum_i (|c_i|\nu_i/\nu)^{1/2}\ket{i} + (1 - \sum_i|c_i|\nu_i/\nu)^{1/2}\ket{\bot}$, apply the implementation of $C_i$ and the phase $c_i/|c_i|$ controlled on $\ket i$, and on $\ket\bot$ flip a fresh work qubit, which gives a zero block; then undo the preparation and project the selector onto its initial state. The block is $\sum_i (|c_i|\nu_i/\nu) \cdot (c_i/|c_i|) C_i/\nu_i = \nu^{-1}\sum_i c_iC_i$.
\end{proof}

For two circuits $Q_0, Q_1$ from $n$ to $m$ qubits, let $V_0, V_1$ be their dilations, padded to the same environment, $A_0, A_1$ their rearrangements, and
\[
  \Delta = A_1^\dagger A_1 - A_0^\dagger A_0 ,
\]
a Hermitian $D \times D$ matrix. \Cref{lem:gram-decomp} below writes $\Delta = \sum_{\ell \in \mathcal L}\Delta_\ell P_\ell$ with real coefficients $\Delta_\ell$ given by its entries. For $j \in [|\mathcal L| + 1]$ put $\Delta_{\ge j} = \sum_{\ell \ge j}\Delta_\ell P_\ell$, identifying $\mathcal L$ with $[|\mathcal L|]$ in lexicographic order.

\begin{lemma}[Blocks from the circuits]\label{lem:dilation-blocks}
$A_i$ has normalization $2^{m/2}$. If $Z$ has normalization $\nu$, then $\cV(Z)$ has normalization $2^{m/2}\nu$. $\Delta$ has normalization $2^{m+1}$, and $\Delta_{\ge j}$ has normalization $2^{m+1}|\mathcal L|$ for every $j$, by a circuit built from $Q_0$, $Q_1$ and $j$.
\end{lemma}

\begin{proof}
Let $\mathsf C$ be a register of $m$ qubits and $\ket{\Phi^+} = 2^{-m/2}\sum_c \ket{c, c}$. For $A_i$: on input $\ket{x, c}$ in $\mathsf X\mathsf C$ apply the dilated circuit of $V_i$ to $\mathsf X$, then the inverse of the preparation of $\ket{\Phi^+}$ on $\mathsf B\mathsf C$ (CNOTs and Hadamards), and take $\mathsf B \mathsf C$ to be work, selected zero. The block is $(\bra{\Phi^+}_{\mathsf B\mathsf C} \otimes I_{\mathsf E})V_i\ket{x}\ket{c} = 2^{-m/2}(\bra c \otimes I_{\mathsf E})V_i\ket x = 2^{-m/2}A_i\ket{x,c}$. For $\cV(Z)$: prepare $\ket{\Phi^+}$ on $\mathsf B\mathsf C$ and apply the implementation of $Z$ to $\mathsf X\mathsf C$; the block maps $\ket x$ to $2^{-m/2}\sum_c \ket{c} \otimes \nu^{-1}Z\ket{x, c} = 2^{-m/2}\nu^{-1}\cV(Z)\ket x$.

By \cref{lem:normalization}, $A_i^\dagger A_i$ has normalization $2^m$ and $\Delta$ has normalization $2^{m+1}$. For a label $\ell = (u, u', k)$, the scalar $\bra u \Delta \ket{u'}/2^{m+1}$ is the block of a circuit that writes $u'$ into a zero register, applies the implementation of $\Delta/2^{m+1}$, XORs $u$ into the result and selects zero. Its adjoint gives the complex conjugate, so by \cref{lem:normalization} the real and imaginary parts, and hence $\Delta_\ell/2^{m+1}$, have normalization one; for the labels with $\Delta_\ell = 0$ we use a zero block. For $k \ge 4$ the label has the default vector and the zero coefficient, and we use a zero block. To prepare $v_\ell$ for $u < u'$ and $k < 4$, prepare a qubit in $(\ket0 + z_k\ket1)/\sqrt2$, write $u$ or $u'$ into a zero register according to its value, and erase the qubit by comparing the register with $u'$. Applying the inverse of this preparation, selecting zero, and applying the preparation gives the block $P_\ell$. Finally prepare a uniform label $\ell \in \mathcal L$ by Hadamards ($|\mathcal L|$ is a power of two), apply the block $\Delta_\ell P_\ell/2^{m+1}$ controlled on $\ell$ if $\ell \ge j$ and a zero block otherwise, and undo the preparation of $\ell$. The block is $|\mathcal L|^{-1}\sum_{\ell \ge j}\Delta_\ell P_\ell/2^{m+1}$.
\end{proof}

\begin{lemma}[Square roots by series]\label{lem:series}
Let $S$ be a Hermitian operator such that $4S$ has normalization one. Then for $\mu \in \{\tfrac12, -\tfrac12\}$ there is an operator $X_\mu$ of normalization $2$ with $\norm{X_\mu - (I + S)^{\mu}}_{\op} \le 4^{-\Lambda}$, whose implementation uses one copy of the work of $4S$ and $O(\log(\Lambda + 2))$ further qubits.
\end{lemma}

\begin{proof}
\emph{The series.} Put $X_\mu = \sum_{k=0}^{\Lambda}\binom{\mu}{k} S^k = \sum_{k=0}^{\Lambda}\binom{\mu}{k}4^{-k}(4S)^k$. Since $\norm{S}_{\op} \le 1/4$ and $|\binom{\mu}{k}| \le 1$, the omitted tail of the binomial series of $(I + S)^\mu$ has norm at most $\sum_{k > \Lambda}4^{-k} \le 4^{-\Lambda}$. The terms of the binomial series of $(1 - x)^{1/2}$ beyond the first are negative, and those of $(1-x)^{-1/2}$ are positive, so at $x = 1/4$ the absolute weights add up to at most $2 - (3/4)^{1/2}$ for $\mu = \tfrac12$ and $(3/4)^{-1/2}$ for $\mu = -\tfrac12$, both below $4/3$. By \cref{lem:normalization}, $X_\mu$ therefore has normalization $2$, provided each power $(4S)^k$ has normalization one.

\emph{The powers.} Let $U_S$ implement $4S$ with work register $\mathsf w$, and add a counter of $\lceil\log_2(\Lambda + 1)\rceil$ qubits starting at zero. Controlled on the selector value $k$, run $\Lambda$ rounds and act only in the first $k$ of them: apply $U_S$ if the counter is zero, then increment the counter if $\mathsf w$ is nonzero. Select the counter and $\mathsf w$ to be zero at the end. After the first round in which $\mathsf w$ is nonzero, $U_S$ is never applied again, so $\mathsf w$ stays fixed and nonzero while the counter increases, without wrapping since there are at most $\Lambda$ increments. Hence the final selection keeps exactly the terms in which $\mathsf w$ returned to zero after every application, and the block is $(4S)^k$.
\end{proof}

\begin{lemma}[Rotating the environment]\label{lem:env-rotation}
Let $X_0, X_1$ map $\mathbb C^D$ into the span of a set $\mathcal S$ of basis states of the logical environment with an \emph{efficient indexing}: an injective map $\mathrm{ind}$ from $\mathcal S$ to strings of a fixed length $k_{\mathcal S}$ such that membership in $\mathcal S$, $\mathrm{ind}$, and its inverse on its image, with a flag for strings outside the image, have Boolean circuits of polynomial size. Suppose $X_0, X_1$ satisfy $X_0^\dagger X_0 = X_1^\dagger X_1 = G$ with $\norm{G - I}_{\op} \le 1/4$. Write $\iota$ for the inclusion of that span. Let $\zeta_1 \le 1$, and write $\hat\iota$ for the isometry $\ket u \mapsto \ket{\mathrm{ind}(u)}$ from that span to $k_{\mathcal S}$ qubits, and suppose that $\hat\iota X_0/3$, $\hat\iota X_1/3$ and $G^{-1/2}/2$ are within $\zeta_1$ in operator norm of the blocks of implementations of polynomial size and width at most $e_w$, made of Hadamards, reversible involutions and diagonal eighth-root phases. Thus the implementations of $X_i/3$ output in the coordinates given by $\mathrm{ind}$, a register of $k_{\mathcal S} \le e_w$ qubits, with zero extension outside the image of $\mathrm{ind}$. Suppose also that a \emph{blank sector}, the basis states with one fixed value of the sector bits, is disjoint from $\mathcal S$ and has at least $2e_w + 4$ free qubits. Then there is an environment circuit $U$ of polynomial size and an absolute constant $c$ with
\[
  \norm{U\iota X_0 - \iota X_1}_{\op} \le c\,(\zeta_1 + 2^{-4\Lambda})^{1/2},
\]
and $U$ fixes every basis state outside $\mathcal S$ and the blank sector.
\end{lemma}

\begin{proof}
\emph{The isometries.} Since $\norm{G - I}_{\op} \le 1/4$, we have $3I/4 \preceq G \preceq 5I/4$, so $\norm{X_i/3}_{\op} \le 1$ and $\norm{G^{-1/2}/2}_{\op} \le 1$. Running the implementation of $G^{-1/2}/2$ and then that of $X_i/3$ (\cref{lem:normalization}) gives a block within $3\zeta_1$ of $\hat\iota F_i/6$, where $F_i = X_iG^{-1/2}$ is an isometry. The implementations of $W_0$ and $W_1$ are padded and relabelled to common input and output embeddings before $U_1U_0^\dagger$ is formed. We identify the span of $\mathcal S$ with its image under $\hat\iota$, so below $F_i$ and $X_i$ stand for $\hat\iota F_i$ and $\hat\iota X_i$, maps into the register of $k_{\mathcal S}$ qubits. Multiply this block by the scalar $6\sin(\pi/26) < 1$, using a rotation of a fresh qubit synthesized by \cref{lem:synthesis}. This gives block implementations $W_i$, whose two parts use separate work, of width at most $2e_w + 1$, whose blocks are within $\zeta = 3\zeta_1 + O(2^{-4\Lambda})$ of $\sin(\pi/26)F_i$.

\emph{The rotation.} By \cref{lem:block-amplification} with $q = 13$, the unitaries $U_i = (W_i)_{13}$ satisfy $\norm{U_iJ_{\mathrm{in}} - J_{\mathrm{out}}F_i}_{\op} \le c_{13}\sqrt\zeta =: \zeta_0$. Hence $U_0^\dagger J_{\mathrm{out}}F_0$ is within $\zeta_0$ of $J_{\mathrm{in}}$, and, using $X_i = F_iG^{1/2}$,
\[
  \norm{U_1U_0^\dagger J_{\mathrm{out}}X_0 - J_{\mathrm{out}}X_1}_{\op}
  \le \bigl(\norm{U_1U_0^\dagger J_{\mathrm{out}}F_0 - U_1J_{\mathrm{in}}}_{\op} + \norm{U_1J_{\mathrm{in}} - J_{\mathrm{out}}F_1}_{\op}\bigr)\norm{G^{1/2}}_{\op} \le 2\zeta_0 (5/4)^{1/2}.
\]
The reflections in $U_i$ need $W_i$, its inverse and a sign conditioned on the non-input coordinates being zero, computed into one more fresh qubit, so $U_i$ has width at most $2e_w + 3$. Place the qubits of $U_0$ and $U_1$ in the free qubits of the blank sector, with the output coordinates indexing $\mathcal S$. Let $U$ exchange each basis state $u \in \mathcal S$ with the basis state of the blank sector whose output coordinates hold $\mathrm{ind}(u)$ and whose other free qubits are zero, and fix all other basis states. This map is an involution, and it is computable by polynomial-size circuits: test membership in $\mathcal S$ and compute $\mathrm{ind}$ in one direction; test the blank sector value, the zero free qubits and the image flag, and compute the inverse of $\mathrm{ind}$, in the other. Then let $U$ apply $U_1U_0^\dagger$ controlled on the sector bits having the blank value, and undo the exchange. The control needs no extra qubit. Let $\beta(x)$ be the predicate that the sector bits of $x$ have the blank value; the gates of $U_1U_0^\dagger$ act only on free qubits of the blank sector, never on the sector bits, so $\beta$ is unchanged by them. Control each gate on $\beta$: an involution $g$ becomes $x \mapsto g(x)$ if $\beta(x)$ and $x$ otherwise, again an involution given by a Boolean circuit; a phase $\omega^{f(x)}$ becomes $\omega^{\beta(x)f(x)}$. A Hadamard on a free qubit $q$ becomes $A\,X_q^{\beta}A^\dagger$, where $X_q^\beta$ flips $q$ if $\beta(x)$, an involution, and $A = S^\dagger H T^\dagger$ on $q$ with $S = \mathrm{diag}(1, i)$ and $T = \mathrm{diag}(1, e^{i\pi/4})$; indeed $AXA^\dagger = H$ and $AA^\dagger = I$. These are allowed gates, and on every basis state with $\beta = 0$ the controlled circuit acts as the identity. Then $U$ fixes every basis state outside $\mathcal S$ and the blank sector. So $\norm{U\iota X_0 - \iota X_1}_{\op} \le 3\zeta_0 = 3c_{13}\zeta^{1/2}$, which is at most $c(\zeta_1 + 2^{-4\Lambda})^{1/2}$.
\end{proof}

\paragraph{The stacks of the proof.} The security proof uses stacks of the form
\begin{equation}\label{eq:hybrid-stack}
  Z = \begin{pmatrix} c_1 A_{i_1} \\ c_2 A_{i_2} \\ c_3 A_{i_3} \\ \theta X \\ \theta Y' \end{pmatrix}, \qquad c_1^2 + c_2^2 + c_3^2 = 1,
\end{equation}
with real $c_1, c_2, c_3 \ge 0$, $i_1, i_2, i_3 \in \{0,1\}$, $X$ an operator of normalization $2$, and $Y'$ equal to $Y$ except that one row may carry a fixed amplitude in $[0,1]$ in place of $\sqrt{y_\ell}$.

\begin{lemma}[Implementing the stacks]\label{lem:compiler-blocks}
Every stack \eqref{eq:hybrid-stack} has a block implementation of $T(Z) = \tfrac12(I_{\mathsf B} \otimes M)\cV(Z)$, of size polynomial in $e$ and using only Hadamards, reversible computation and diagonal eighth-root phases, whose block is within $2^{-\Lambda/4}$ of $T(Z)$. For $Z = Z(A)$ it is built from $Q$ and the keys alone.
\end{lemma}

\begin{proof}
\emph{Exact scalars.} By linearity of $\cV$, the first three sectors contribute $\sum_k c_k V_{i_k}$, with $V_{i_k}$ placed in sector $k$; each $V_i$ is implemented by its dilated circuit, with normalization one, and $\sum_k|c_k| \le \sqrt3$. For $\theta Y'$, prepare a uniform label $\ell$, apply the block $v_\ell^\dagger$ of the inverse preparation of $v_\ell$, multiply by the amplitude of row $\ell$, write $\ell$ into a fresh output register, and erase the selector by XORing the output register into it. This gives the block $|\mathcal L|^{-1/2}Y'$, so $Y'$ has normalization $|\mathcal L|^{1/2}$. By \cref{lem:dilation-blocks,lem:normalization}, $\cV(Z)$ has normalization
\[
  \sqrt3 + \theta\, 2^{m/2}\bigl(2 + |\mathcal L|^{1/2}\bigr) < 2,
\]
since $\theta 2^{m/2}|\mathcal L|^{1/2} \le 2^{-4R + 2 + n + 2m} < 2^{-4}$. Appending the circuit of $M$, which is exact, gives a block implementation of $T(Z)$. The stack $Z(A)$ needs no Gram matrix and no circuit other than $Q$.

\emph{Precision.} An amplitude $\sqrt{y}$ is implemented by preparing a uniform $4\Lambda$-bit integer, flagging it if it is at least $\lfloor 2^{4\Lambda}\sqrt{y}\rfloor$, and undoing the preparation; the selected amplitude is $2^{-4\Lambda}\lfloor 2^{4\Lambda}\sqrt{y}\rfloor$, within $2^{-4\Lambda}$ of $\sqrt y$. The selector probabilities of \cref{lem:normalization} are rounded down to the same precision, with the remaining mass on the branch $\bot$, whose block is zero, and the selector is prepared on $O(\log\Lambda)$ qubits by splitting the mass at successive binary prefixes with controlled rotations; this changes the selected block by $\poly(e)2^{-4\Lambda}$. Each remaining gate, including its controls, is synthesized to error $O(2^{-4\Lambda})$ by \cref{lem:synthesis}. With polynomially many gates and selectors the block is within $\poly(e)2^{-4\Lambda} \le 2^{-\Lambda/4}$ of $T(Z)$ for large $\lambda$.
\end{proof}

\begin{lemma}[Gate synthesis]\label{lem:synthesis}
Every gate of bounded arity has a circuit of size $\poly(\Lambda)$ made of Hadamards, reversible involutions and diagonal eighth-root phases, using one spare qubit in $\ket0$, that is within $O(2^{-4\Lambda})$ of it in operator norm on inputs with the spare qubit in $\ket0$, exactly and not only up to a global phase: if $J$ appends the spare qubit in $\ket0$, the circuit $\tilde U$ satisfies $\norm{\tilde U J - J U}_{\op} \le O(2^{-4\Lambda})$.
\end{lemma}

\begin{proof}
Decompose the gate into CNOTs and single-qubit gates in $SU(2)$, up to an overall phase \cite{Bar95}, and implement the phase $e^{i\beta}$ by the diagonal gate $\mathrm{diag}(e^{i\beta}, e^{-i\beta})$ on the spare qubit, which is in $SU(2)$. A single-qubit $U \in SU(2)$ is, in its eigenbasis, $\mathrm{diag}(e^{i\beta}, e^{-i\beta}) = D_*XD_*^\dagger X$ with $D_* = \mathrm{diag}(e^{i\beta/2}, e^{-i\beta/2})$ and the bit flip $X$, since $XD_*^\dagger X = D_*$. So $U = KYK^\dagger Y^\dagger$ for single-qubit unitaries $K$ and $Y$. Approximate $K$ and $Y$ up to global phases by words in $H$, $\mathrm{diag}(1, \omega^2)$ and $\mathrm{diag}(1, \omega)$ with the Solovay--Kitaev algorithm \cite{DN05}, and use the exact inverses of these words for $K^\dagger$ and $Y^\dagger$. The global phases cancel, and the errors add up. The words have length $\poly(\Lambda)$ for error $O(2^{-4\Lambda})$, and CNOTs are reversible involutions. A gate with several controls is applied with one control, after computing the conjunction of the controls into a fresh qubit by Toffoli gates and before erasing it; the singly controlled gate is a gate of bounded arity.
\end{proof}

\paragraph{The width of the rotations.} The environment circuits of \cref{sec:security} come from \cref{lem:env-rotation}, and their implementations must fit in a blank sector of the logical environment of $e$ qubits. The stacks themselves are released through \cref{lem:compiler-blocks}, whose implementations are not environment circuits and whose width is only required to be polynomial; the $4\Lambda$-bit registers for the amplitudes $\sqrt{y_\ell}$ occur only there. The implementations of $X_0, X_1$ and $G^{-1/2}$ used in \cref{lem:move-fraction,lem:restore-row} are built from the following parts, with synthesized gates.
\begin{itemize}
  \item The dilated circuits of $Q_0, Q_1$ and their inverses, of width $O(s)$, the register $\mathsf C$ of \cref{lem:dilation-blocks}, and the registers for the labels $\ell$ and the vectors $v_\ell$, of $O(n + m)$ qubits.
  \item The counter and the selector of \cref{lem:series}, and the selectors of \cref{lem:normalization} for sums of $O(1)$ terms, on $O(\log\Lambda)$ qubits.
  \item Fixed scalars: the coefficients $\eta/\theta$, the scalar $\sqrt{y}$ of \eqref{eq:restore} with $y$ fixed by the hybrid, and the scalings of \cref{lem:dilation-blocks}, each a rotation of one fresh qubit with a hardwired angle, or a product of Hadamards.
  \item Reversible computation of comparisons, conjunctions of controls and sector exchanges, on $O(s + \log \Lambda)$ scratch qubits, and the spare qubit of \cref{lem:synthesis}.
\end{itemize}
In both uses $\mathcal S$ consists of the populated basis states of two sectors, those in the coordinate subspaces that the stacks occupy before zero padding, or of those of one sector and one row of another, so it is indexed efficiently by the sector bits, the row index and the remaining bits, and the implementations of $X_i/3$ below are read in these index coordinates: they compute the sector and row of each output basis state into the index register, which adds only reversible computation. So $e_w = \poly(s + \log\Lambda) = \poly(s + \log e)$, and $e \ge 2e_w + 7$ when $e$ is a sufficiently large power of $\lambda + s + 2$; the stacks use five of the eight sector values, so a blank sector is available. With synthesized gates and the truncation of \cref{lem:series}, these implementations have blocks within $\zeta_1 = O(4^{-\Lambda}) + \poly(e)2^{-4\Lambda}$ of $X_0/3$, $X_1/3$ and $G^{-1/2}/2$, so the error of \cref{lem:env-rotation} is at most $c(\zeta_1 + 2^{-4\Lambda})^{1/2} \le 2^{-\Lambda/2}$ for large $\lambda$.

\subsection{Changing the dilation}\label{sec:security}

We now compare the obfuscations of two circuits $Q_0, Q_1$ of size at most $s$ from $n$ to $m$ qubits, and write $\Phi_i = \Phi_{Q_i}$. All stacks below have the form \eqref{eq:hybrid-stack}, and the release of a stack $Z$ means $\mathsf{Rel}_p(T(Z))$ with the implementation of \cref{lem:compiler-blocks}. The first lemma reduces every step of the proof to a short circuit.

\begin{lemma}[Comparing stacks]\label{lem:mask-compare}
Let $Z, Z'$ be stacks and $U$ an environment circuit of polynomial size, all fixed independently of the mask keys, with
\begin{equation}\label{eq:stack-close}
  \norm{UZ - Z'}_{\op} \le 2^{-\Lambda/4}.
\end{equation}
Then every quantum test of size at most $2^{e^{c_E}}$ accepts the releases of $Z$ and $Z'$ with probabilities that differ by at most $\poly(e)2^{-e^{c_E}}$.
\end{lemma}

\begin{proof}
By \cref{lem:hide-env} applied to the block $\tfrac12\cV(Z)$ and $U$, we may insert $U$ before the mask. By \cref{lem:rearrange}, the resulting block implementation has block within $2^{-\Lambda/4}$ of $\tfrac12(I \otimes MU)\cV(Z) = T(UZ)$, and $\norm{T(UZ) - T(Z')}_{\op} \le \tfrac12 2^{m/2}\norm{UZ - Z'}_{\op}$. With both implementation errors the two blocks are within $(2 + 2^{m/2}/2)2^{-\Lambda/4}$, which is below $2^{-64(p + v + 2)}$ since $v = 1 + \max\{n, m + w\} \le p$ and $\Lambda = p^2$. They have the same shape, so \cref{lem:rect-blocks} completes the comparison.
\end{proof}

With $U = I$ the lemma also lets us change the implementation of a stack, for instance by puncturing a key, as long as the block stays the same.

\paragraph{The Gram difference.} For equal channels, $A_0^\dagger A_0 = A_1^\dagger A_1$ by \cref{lem:rearrange}, and the change of dilation will be a sequence of rotations between matrices with equal Gram matrices. For close channels we first bound the difference.

\begin{lemma}[The Gram difference]\label{lem:gram-decomp}
Let $\epsilon = \norm{\Phi_1 - \Phi_0}_\diamond$. Every entry of $\Delta$ has absolute value at most $2\epsilon$. Put $\Delta_{(u,u,0)} = \Delta_{uu}$; for $u < u'$ put $(\Delta_{(u,u',0)}, \dots, \Delta_{(u,u',3)}) = (\Re\Delta_{uu'}, -\Re\Delta_{uu'}, -\Im\Delta_{uu'}, \Im\Delta_{uu'})$; and put $\Delta_\ell = 0$ for all other labels. Then $\Delta = \sum_{\ell}\Delta_\ell P_\ell$ and $|\Delta_\ell| \le 2\epsilon$.
\end{lemma}

\begin{proof}
By \cref{lem:rearrange}, $\Delta_{(x,c),(x',c')} = \bra{c'}(\Phi_1 - \Phi_0)(\ket{x'}\bra x)\ket c$. If $n = 0$, the only input is the scalar $1$ and $|\Delta_{c,c'}| = |\bra{c'}(\Phi_1 - \Phi_0)(1)\ket c| \le \epsilon$. Otherwise let $\psi = (\ket{x'}\ket0 + \ket x\ket1)/\sqrt2$ on $\mathsf X$ and a reference qubit, which we pad with $n - 1$ reference qubits in $\ket0$. The operator $\frac12(\Phi_1 - \Phi_0)(\ket{x'}\bra x)$ is the compression of $((\Phi_1 - \Phi_0) \otimes \mathrm{id})(\psi\psi^\dagger)$ between $\ket0$ and $\ket1$ on the reference qubit, so its trace norm is at most $\epsilon$ (\cref{def:circuits}), and the entry has absolute value at most $2\epsilon$. For the decomposition, $P_{(u,u',k)} = \tfrac12(\ket u\bra u + \ket{u'}\bra{u'} + \bar z_k\ket u\bra{u'} + z_k\ket{u'}\bra{u})$ for $u < u'$ and $k < 4$. With the stated coefficients the diagonal contributions cancel in pairs, and the entry at $(u, u')$ is $\tfrac12(\Re\Delta_{uu'} + \Re\Delta_{uu'} + i\Im\Delta_{uu'} + i\Im\Delta_{uu'}) = \Delta_{uu'}$, using $(\bar z_0, \dots, \bar z_3) = (1, -1, -i, i)$. The entry at $(u', u)$ is its conjugate, and the labels $(u,u,0)$ give the diagonal.
\end{proof}

Put
\[
  \eta = 2^{-8R}, \qquad \tau = \eta^2/\theta^2 = 2^{-8R}, \qquad \Sigma_j = (I - \tau\Delta_{\ge j})^{1/2} \quad \bigl(j \in [|\mathcal L| + 1]\bigr).
\]
If $\epsilon \le 1$, these are positive square roots, since $\norm{\tau\Delta_{\ge j}}_{\op} \le 2\tau|\mathcal L|\epsilon < 1/4$; moreover $\Sigma_0^2 = I - \tau\Delta$, $\Sigma_{|\mathcal L|} = I$, and $\Sigma_{j+1}^2 = \Sigma_j^2 + \tau\Delta_jP_j$, writing $\Delta_j, P_j$ for the $j$-th label. By \cref{lem:dilation-blocks}, $-4\tau\Delta_{\ge j}$ has normalization one, since $2^{m+3}\tau|\mathcal L| < 1$, so by \cref{lem:series} the operator $X_{1/2}$ for $S = -\tau\Delta_{\ge j}$ has normalization $2$ and is within $4^{-\Lambda}$ of $\Sigma_j$. A stack with $\theta\Sigma_j$ in its fourth sector is implemented with $\theta X_{1/2}$ there; this changes $\cV(Z)$ by at most $2^{m/2}\theta 4^{-\Lambda}$, which \cref{lem:compiler-blocks} absorbs. For $0 \le k \le \eta^{-2}$ consider the stacks
\[
  Z_k = \begin{pmatrix} (1 - k\eta^2)^{1/2} A_0 \\ (k\eta^2)^{1/2} A_1 \\ 0 \\ \theta I_D \\ \theta Y \end{pmatrix}.
\]
$Z_0 = Z(A_0)$ is the stack of $\Obf(Q_0)$, and $Z_{\eta^{-2}}$ is the stack of $\Obf(Q_1)$ with the first two sectors exchanged; the exchange is a reversible involution of the sector bits, so \cref{lem:mask-compare} compares them.

\begin{lemma}[Moving one fraction]\label{lem:move-fraction}
For integers $k \ge 0$ with $(k+1)\eta^2 \le 1$, three applications of \cref{lem:mask-compare} change $Z_k$ into the stack $Z_k^+$ that agrees with $Z_{k+1}$ except that its fourth sector is $\theta\Sigma_0$.
\end{lemma}

\begin{proof}
\emph{Split.} Rotate the labels of the first and third sectors by the angle with sine $(\eta^{-2} - k)^{-1/2}$. This moves $\eta A_0$ into the third sector and leaves $(1 - (k+1)\eta^2)^{1/2}A_0$ in the first, since $(1 - k\eta^2)^{1/2}(\eta^{-2} - k)^{-1/2} = \eta$.

\emph{Change.} On the third and fourth sectors, make the change
\begin{equation}\label{eq:change}
  \theta\begin{pmatrix} (\eta/\theta)A_0 \\ I_D \end{pmatrix} \longrightarrow \theta\begin{pmatrix} (\eta/\theta)A_1 \\ \Sigma_0 \end{pmatrix}.
\end{equation}
The two inner matrices $X_0, X_1$ have the common Gram matrix $G = I + \tau A_0^\dagger A_0 = \tau A_1^\dagger A_1 + I - \tau\Delta$, and $\norm{G - I}_{\op} \le \tau 2^m \le 1/4$. Implement $X_0/3$ exactly, by \cref{lem:dilation-blocks,lem:normalization}, since $(\eta/\theta)2^{m/2} + 1 \le 3$; implement $X_1/3$ with $X_{1/2}$ in place of $\Sigma_0$, within $4^{-\Lambda}$; and implement $G^{-1/2}/2$ by \cref{lem:series} with $S = \tau A_0^\dagger A_0$, for which $4S$ has normalization $4\tau 2^m \le 1$, within $4^{-\Lambda}/2$. So \cref{lem:env-rotation}, with the width bound above, gives an environment circuit $U$ with $\norm{UZ - Z'}_{\op} \le \theta 2^{-\Lambda/2} \le 2^{-\Lambda/4}$ for the stacks before and after the change, the intermediate stack $Z'$ holding $\theta\Sigma_0$ exactly.

\emph{Merge.} Rotate the labels of the third and second sectors by the angle with sine $(k+1)^{-1/2}$, which moves $\eta A_1$ into the second sector; it now holds $((k+1)\eta^2)^{1/2}A_1$, and the first three sectors agree with $Z_{k+1}$. Label the first, second and third sectors by the sector-bit values $000$, $011$ and $001$, so that the third differs from each of the others in one bit, and place the rows of each sector in the same coordinates, with the remaining coordinates of the smaller sectors zero. Then the two rotations are single-qubit rotations of one sector bit, controlled on the other two having the values of the two sectors concerned, and are synthesized by \cref{lem:synthesis}.
\end{proof}

For equal channels, $\Sigma_0 = I$, and \cref{lem:move-fraction} already gives $Z_{k+1}$. In general the fourth sector must be restored to $\theta I_D$, and we move $\tau\Delta$ into the random rows, one label at a time.

\begin{lemma}[Restoring one row]\label{lem:restore-row}
Let $Z^{(j)}$ agree with $Z_{k+1}$ except that its fourth sector is $\theta\Sigma_j$, and suppose $\epsilon \le 1$. For $j < |\mathcal L|$, every quantum test of size $2^\lambda$ accepts the releases of $Z^{(j)}$ and $Z^{(j+1)}$, averaged over the key of $Y$, with probabilities that differ by at most $16\tau|\Delta_j| + 2^{-\Lambda} + 4 \cdot 2^{-p} + \poly(e)2^{-e^{c_E}}$.
\end{lemma}

\begin{proof}
\emph{Puncturing.} Puncture the key of $Y$ at $j$ and store the value $r_j$ separately. The block is unchanged, so \cref{lem:mask-compare} with $U = I$ applies. By puncturing security (\cref{def:pprf}), replace the stored value by an independent uniform $r \in [2^\Lambda]$; the reduction receives the punctured key and the value, and runs the rest of the experiment itself. Write $r = r' + c_j \bmod 2^\Lambda$ with $r'$ uniform and the integer $c_j = \mathrm{round}(\tau\Delta_j/\gamma)$, fixed non-uniformly.

\emph{The change.} Fix the punctured key and $r'$, and let $y = \tfrac1{16} + \gamma r$. On the fourth sector and row $j$ of the fifth make the change
\begin{equation}\label{eq:restore}
  \theta\begin{pmatrix} \Sigma_j \\ \sqrt{y}\, v_j^\dagger \end{pmatrix} \longrightarrow \theta\begin{pmatrix} \Sigma_{j+1} \\ \sqrt{y - \tau\Delta_j}\, v_j^\dagger \end{pmatrix}.
\end{equation}
Both inner matrices have the Gram matrix $G = I - \tau\Delta_{\ge j} + yP_j$, since $\Sigma_{j+1}^2 = \Sigma_j^2 + \tau\Delta_jP_j$. Here $\norm{G - I}_{\op} \le 1/4$, and $4(G - I) = -4\tau\Delta_{\ge j} + 4yP_j$ has normalization one since $4(2^{m+1}\tau|\mathcal L| + 1/8) < 1$. With $X_{1/2}$ in place of $\Sigma_j$ and $\Sigma_{j+1}$, the inner matrices divided by $3$ have implementations within $4^{-\Lambda}$, and $G^{-1/2}/2$ one within $4^{-\Lambda}/2$, by \cref{lem:series,lem:normalization}. So \cref{lem:env-rotation}, with the width bound of \cref{sec:short-circuits}, gives an environment circuit for \eqref{eq:restore}; its exchanges locate row $j$ by one comparison of the row index with $j$. If $r' + c_j$ does not wrap modulo $2^\Lambda$, then $\tfrac1{16} + \gamma r'$ is within $\gamma/2$ of $y - \tau\Delta_j$, both are at least $1/32$, and so their square roots differ by at most $3\gamma$. Hence the stack after \eqref{eq:restore}, with row $j$ replaced by $\sqrt{1/16 + \gamma r'}\,v_j^\dagger$, satisfies \eqref{eq:stack-close}, and \cref{lem:mask-compare} applies for each fixed punctured key and $r'$. The wrap has probability at most $|c_j|2^{-\Lambda} \le (\tau|\Delta_j|/\gamma + \tfrac12)2^{-\Lambda} \le 16\tau|\Delta_j| + 2^{-\Lambda}$.

\emph{Unpuncturing.} The new row value $r'$ is uniform and independent of the punctured key, so puncturing security and \cref{lem:mask-compare} with $U = I$, in reverse, restore the key of $Y$, now with $\Sigma_{j+1}$ in the fourth sector. If the P-PRF has error $2^{-p}$ against size $2^p$, the two uses of puncturing security cost $2 \cdot 2 \cdot 2^{-p}$.
\end{proof}

\begin{proposition}[Security]\label{prop:security}
Let $Q_0, Q_1$ be circuits of size at most $s$ from $n$ to $m$ qubits with $\norm{\Phi_{Q_0} - \Phi_{Q_1}}_\diamond \le \delta = 2^{-64R}$. For all sufficiently large $\lambda$, every quantum test of size at most $2^\lambda$ accepts $\Obf(1^\lambda, 1^s, Q_0)$ and $\Obf(1^\lambda, 1^s, Q_1)$ with probabilities that differ by at most $2^{-\lambda}$.
\end{proposition}

\begin{proof}
\emph{Parameters.} Choose $e$ so large that $e^{c_E} \ge (\lambda + s + 2)^2$, and the P-PRF for $Y$ with error at most $2^{-p}$ against size $2^p$. Fix the mask and row parameters, and then a common polynomial size bound $s'$ for $\mathsf{Rel}_p$ that covers every implementation in the hybrids. Every reduction has size $2^\lambda + \poly(e)$, within $2^{e^{c_E}}$ and $2^p$, and every hybrid stack and environment circuit has a description of polynomial length.

\emph{The hybrids.} Pass from $Z_0$ to $Z_{\eta^{-2}}$ by \cref{lem:move-fraction} and, after each of its $\eta^{-2}$ steps, \cref{lem:restore-row} for $j = 0, \dots, |\mathcal L| - 1$; then exchange the first two sectors. By \cref{lem:gram-decomp}, $|\Delta_j| \le 2\delta$, and $\eta^{-2}\tau = \theta^{-2}$, so the wrap terms add up to at most
\[
  \eta^{-2}|\mathcal L| \cdot 32\tau\delta = 32|\mathcal L|\delta/\theta^2 = 2^{8 + 2(n+m) - 56R} \le 2^{8 - 54R} .
\]
There are at most $\eta^{-2}(|\mathcal L| + 3) + 1 \le 2^{18R + 4}$ applications of \cref{lem:mask-compare} and \cref{lem:restore-row}, since $\log_2(\eta^{-2}(|\mathcal L| + 4)) \le 16R + 2(n + m) + 4$, and the other costs of each are at most $\poly(e)2^{-e^{c_E}} + 4 \cdot 2^{-p} + 2^{-\Lambda}$.

\emph{The total.} Since $n, m \le s$, we have $R \le \lambda + 2s + 2$, and $p, \Lambda \ge e^{c_E}$. So the total is at most $2^{8 - 54R} + 2^{18(\lambda + 2s + 2) + 4}\poly(e)2^{-(\lambda+s+2)^2} \le 2^{-\lambda}$ for all sufficiently large $\lambda$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
$\Obf$ is PPT and $\Eval$ is QPT (\cref{sec:obfuscator}). Correctness with $\epsilon_{\cor}, \epsilon_{\fail} \le 2^{-\lambda}$ is \cref{prop:correctness}. For security, \cref{prop:security} applies to every pair of families with $\norm{\Phi_{Q_{0,\lambda}} - \Phi_{Q_{1,\lambda}}}_\diamond \le \delta = 2^{-64R}$ for every $\lambda$; a difference of at most $2^{-\lambda}$ in acceptance probabilities is a guessing probability of at most $\tfrac12 + 2^{-\lambda - 1}$, so $(f, \epsilon) = (2^\lambda, 2^{-\lambda})$. The assumptions enter through \cref{lem:rect-blocks}, proved in \cref{sec:compile}; through \cref{lem:serial-switch}, which uses lossy functions; and through the puncturable PRFs and permutations, which follow from one-way functions (\cref{sec:primitives,sec:crypto}) and so from \cref{lem:lf-owf}.
\end{proof}

%% file: generated-2/sec/compile.tex
\section{Compiling a rectangular block}\label{sec:compile}

This section proves \cref{lem:rect-blocks}, taking as given an inner obfuscator $\Exact$, \cref{lem:equal-blocks} below, which hides everything about a circuit of Hadamards and signs except its accepting block. A rectangular block $T$ is not a measurement, so we first embed it in one: the Hermitian matrix with $T$ and $T^\dagger$ off the diagonal is the block of a unitary, and the Hadamard test for that unitary accepts with effect $(I - A)/2$ (\cref{sec:hermitian}). \Cref{sec:compile-construction} turns this test into a circuit of Hadamards and signs, adds a small pseudorandom matrix to its block, and obfuscates it with $\Exact$; the released circuit reflects about the answer, and its off-diagonal block is a known multiple of $T$. \Cref{sec:compile-security} proves security by moving the difference of two blocks into the pseudorandom matrix one entry at a time.

\subsection{Equal accepting blocks}\label{sec:equal-blocks}

For a circuit $C$ that acts on an input register and on work qubits, write $J$ for the isometry that appends the work qubits in $\ket{0}$, and
\[
  B(C) = J^\dagger C J
\]
for the \emph{accepting block} of $C$: the part of its unitary that starts and ends with all work in zero. We use circuits of a special form: \emph{real circuits}, consisting of an even number of Hadamard gates and diagonal signs $D_F\ket{x} = (-1)^{F(x)}\ket{x}$ for Boolean circuits $F$. These include reversible classical computation, since conjugating a controlled sign by Hadamards on its target gives a controlled flip. The inner obfuscator handles exactly these circuits.

\begin{lemma}[Equal accepting blocks]\label{lem:equal-blocks}
Under the assumptions of \cref{thm:main}, there is a PPT algorithm $\Exact(1^t, 1^s, C)$ that outputs a classical description of a coherent quantum circuit with an answer qubit, with the following guarantees for real circuits $C$ of size at most $s = \poly(t)$, the size including all predicates $F$ of its signs.
\begin{itemize}
  \item \textbf{Correctness.} With probability at least $1 - 2^{-t}$ over $\Exact$, the circuit accepts every input state $\rho$ with probability $\tfrac14 \Tr\bigl(B(C)^{\mathsf T} B(C) \rho\bigr)$.
  \item \textbf{Security.} For real circuits $C_0, C_1$ with equal input lengths and $B(C_0) = B(C_1)$,
  \[
    \Exact(1^t, 1^s, C_0) \approx_{2^t, 2^{-t}} \Exact(1^t, 1^s, C_1).
  \]
\end{itemize}
\end{lemma}

\Cref{sec:words,sec:equal,sec:encoding,sec:encsec,sec:identities,sec:params} prove \cref{lem:equal-blocks}. The factor $\tfrac14$ comes from two label qubits used in the security proof (\cref{sec:exact}). Since $C$ is real, $B(C)^{\mathsf T} = B(C)^\dagger$.

\subsection{The Hermitian extension}\label{sec:hermitian}

Fix a block implementation of size at most $s'(p)$, with unitary $W$, coordinate embeddings of shape $(k_{\mathrm{in}}, k_{\mathrm{out}})$, and block $T$, and let $k = v - 1 = \max\{k_{\mathrm{in}}, k_{\mathrm{out}}\}$. Relabelling qubits before and after $W$, we may assume that both embeddings place their qubits first and append zeros. For $a \le k$ let $I_{a \to k}$ append $k - a$ qubits in $\ket0$ after $a$ qubits, and put
\[
  \hat T = I_{k_{\mathrm{out}} \to k}\, T\, I_{k_{\mathrm{in}} \to k}^\dagger ,
\]
an operator on $k$ qubits that acts as $T$ on the strings whose last $k - k_{\mathrm{in}}$ bits are zero and vanishes on the others. Put
\[
  A_T = \begin{pmatrix} 0 & \hat T^\dagger \\ \hat T & 0 \end{pmatrix}, \qquad B_T = \tfrac12(I - A_T),
\]
Hermitian matrices on $v$ qubits, the block structure referring to the first of them.

\begin{lemma}[The Hadamard test]\label{lem:hermitian-test}
There is a circuit $C_T$ of size $O(s'(p) + v)$, made of the gates of $W$ and their inverses, controlled on one qubit, Hadamard gates and reversible computation, whose accepting block is $B_T$ and which is the identity when one of its CNOT gates, the flag flip below, is removed.
\end{lemma}

\begin{proof}
\emph{The zero extension.} Let $\hat W$ act on $k$ input qubits and the work of $W$: it flips a fresh flag if one of the last $k - k_{\mathrm{in}}$ input qubits is nonzero, applies $W$ with those qubits as part of its register, and then flips a second fresh flag if one of the last $k - k_{\mathrm{out}}$ output qubits is nonzero. Taking the flags and the work of $W$ as work, the accepting block of $\hat W$ on $k$ qubits is $\hat T$. On a string whose last $k - k_{\mathrm{in}}$ bits are zero, the first flag stays zero and $W$ receives the image under $J_{\mathrm{in}}$ of its first $k_{\mathrm{in}}$ bits; selecting the second flag and the work of $W$ zero then keeps exactly the outputs in the image of $I_{k_{\mathrm{out}} \to k}$, with the amplitudes of $T$. On every other string the first flag is set, so the block vanishes there. The inverse circuit has block $\hat T^\dagger$.

\emph{The off-diagonal block.} On a control qubit and the $k$ qubits, apply $\hat W$ if the control is $0$ and $\hat W^{-1}$ if it is $1$, then flip the control. The accepting block of this unitary $\tilde W$ on $v$ qubits is $A_T$: the control $0$ is sent to $1$ through $\hat T$, and $1$ to $0$ through $\hat T^\dagger$.

\emph{The test.} Let $V_T$ prepare a test qubit in $\ket+$, apply $\tilde W$ controlled on it, and apply $H$ to the test qubit. On an input $\ket\psi$ with zero work, $V_T$ gives $\tfrac12\ket0(I + \tilde W)\ket\psi + \tfrac12\ket1(I - \tilde W)\ket\psi$. Let $C_T$ apply $V_T$, flip a fresh flag if the test qubit is $0$, and apply $V_T^{-1}$. Selecting zero work, including the test qubit and the flag, keeps only the branch with test qubit $1$, so
\[
  B(C_T) = \tfrac14 J^\dagger(I - \tilde W)^\dagger(I - \tilde W)J = \tfrac14 J^\dagger(2I - \tilde W - \tilde W^\dagger)J = \tfrac12\Bigl(I - \tfrac{A_T + A_T^\dagger}{2}\Bigr) = B_T,
\]
since $A_T$ is Hermitian. Without the flag flip, $C_T = V_T^{-1}V_T = I$.
\end{proof}

\subsection{The construction}\label{sec:compile-construction}

\paragraph{Gate synthesis.} Put $a = p + v + 2$ and $\delta_0 = 2^{-64a}$. By Kitaev's universality theorem and the Solovay--Kitaev theorem \cite[Theorem 1 and the discussion following Definition 2]{Aha03}, we can approximate $V_T$, up to a global phase, to operator-norm error $\delta_0/4$ by a circuit $\tilde V$ of Hadamard gates and controlled $\mathrm{diag}(1,i)$ gates, approximating each gate to error $\delta_0/(4s_V)$ for the size $s_V$ of $V_T$. We use the exact inverse $\tilde V^{-1}$ in place of $V_T^{-1}$, so that the global phase cancels.

\paragraph{The real representation.} The gates of $\tilde V$ have complex entries. We remove them with one extra qubit shared by all gates: for an operator $M + iN$ with $M, N$ real, put
\[
  \cR(M + iN) = \begin{pmatrix} M & -N \\ N & M \end{pmatrix},
\]
the block structure referring to the extra qubit. This is a real $*$-homomorphism, $\cR(XY) = \cR(X)\cR(Y)$ and $\cR(X^\dagger) = \cR(X)^{\mathsf T}$, and it preserves the operator norm, since $\cR(X)$ is unitarily equivalent to $X \oplus \bar X$. With $\ket{\eta} = (\ket0 - i\ket1)/\sqrt2$ and $\ket{\bar\eta} = (\ket0 + i\ket1)/\sqrt2$ on the extra qubit, one checks directly that
\[
  \cR(X)\bigl(\ket\psi\ket\eta\bigr) = X\ket\psi \otimes \ket\eta, \qquad \cR(X)\bigl(\ket\psi\ket{\bar\eta}\bigr) = \bar X\ket\psi \otimes \ket{\bar\eta}.
\]
Multiplication by $i$ becomes $XZ$ on the extra qubit, a sign followed by a flip, and the flip is $HZH$. Hence $\cR$ maps each gate of $\tilde V$ to a circuit of Hadamards, signs and flips; a single Hadamard becomes $H \otimes I$, which is not an even-Hadamard circuit, but the composed circuit below is, since $\tilde V$ and $\tilde V^{-1}$ contribute equal numbers of Hadamards and the sign-controlled flips come in pairs. Let $C$ be the real circuit obtained by applying $\cR$ to the gates of $\tilde V$, the flag flip and $\tilde V^{-1}$, with the extra qubit as part of the input. Its Hadamards occur in pairs: $\tilde V$ and $\tilde V^{-1}$ have the same number, and each flip contributes two.

\begin{lemma}[A real circuit for the test]\label{lem:real-rep}
The real circuit $C$ satisfies $\norm{B(C) - \cR(B_T)}_{\op} \le \delta_0/2$, and removing its flag flip gives a circuit whose unitary is the identity.
\end{lemma}

\begin{proof}
Since $\cR$ is multiplicative and acts on the input, $B(C) = \cR(J^\dagger \tilde V^{-1} F_{\mathrm{flag}} \tilde V J)$ for the flag flip $F_{\mathrm{flag}}$, a unitary. We have $\norm{\tilde V - e^{i\varphi_0}V_T}_{\op} \le \delta_0/4$ for a phase $\varphi_0$, so
\[
  \norm{\tilde V^{-1}F_{\mathrm{flag}}\tilde V - V_T^{-1}F_{\mathrm{flag}}V_T}_{\op} \le \norm{(\tilde V - e^{i\varphi_0}V_T)^\dagger F_{\mathrm{flag}} \tilde V}_{\op} + \norm{V_T^\dagger e^{-i\varphi_0} F_{\mathrm{flag}} (\tilde V - e^{i\varphi_0} V_T)}_{\op} \le \delta_0/2 .
\]
Compressing by $J$ does not increase the norm, $\cR$ preserves it, and $J^\dagger V_T^{-1}F_{\mathrm{flag}}V_TJ = B_T$ by \cref{lem:hermitian-test}. Without the flag flip the circuit is $\cR(\tilde V^{-1})\cR(\tilde V) = I$.
\end{proof}

So a \emph{controlled} version of $C$, which acts as $C$ when a control predicate $c$ of other wires is $1$ and as the identity when it is $0$, is obtained by replacing the flag flip $H D_{x_{\mathrm{flag}} \cdot [\text{test} = 0]} H$ by $H D_{c \cdot x_{\mathrm{flag}}\cdot[\text{test} = 0]} H$.

\paragraph{Perturbation.} Put
\[
  K = 2^{v+1}, \qquad t = 8a, \qquad L = 2^t .
\]
$K$ is the dimension of the input of $C$: the $v$ qubits of $B_T$ and the extra qubit of $\cR$. Let $2g$ be a polynomial bound on the number of Hadamards in $C$, common to all circuits of the size bound, and $G = 2^g$; since each Hadamard contributes a factor $2^{-1/2}$ and they occur in pairs, $B(C)$ has entries in $G^{-1}\Z$. With $q = 513$, choose $\alpha \in L^{-1}\Z$ within $1/L$ of $(8\sin(\pi/(2q)))^{1/2}$; since $(8\sin(\pi/1026))^{1/2} < 0.157$, we have $0 < \alpha < 1/5$. Sample a P-PRF $h \colon [K]^2 \to [2G]$ and define the $K \times K$ matrix $N_h$ and the target block by
\begin{equation}\label{eq:perturbation}
  (N_h)_{jz} = \frac{G - h(j,z)}{KGL}, \qquad B(\tilde C) = \alpha\bigl(B(C) + N_h\bigr).
\end{equation}

\begin{lemma}[Circuits for the perturbation]\label{lem:noise-circuit}
There is a real circuit, of size polynomial in $v$, $g$, $t$ and the size of $h$, whose accepting block is $N_h$ and which has a controlled version. For real circuits $C_1, \dots, C_k$ with $k \le 5$, equal input lengths and controlled versions, there is a real circuit whose accepting block is $\alpha \sum_{i=1}^k B(C_i)$. In particular there is a real circuit $\tilde C$ with accepting block \eqref{eq:perturbation}.
\end{lemma}

\begin{proof}
\emph{The matrix $N_h$.} On input $\ket z$, $z \in [K]$, prepare uniform superpositions over $j \in [K]$ and $u \in [2GL]$ by Hadamards (both are powers of two). Apply the sign $\chi([u < G(L-1) + h(j,z)])$, swap the first two registers, and apply Hadamards to the last two. The amplitude of $\ket{j'}\ket{0}\ket{0}$ at the end is
\[
  \frac{1}{\sqrt{K \cdot 2GL}} \cdot \frac{1}{\sqrt{K \cdot 2GL}} \sum_{u \in [2GL]} \chi\bigl([u < G(L-1) + h(j',z)]\bigr) = \frac{(2GL - T_0) - T_0}{2KGL} = \frac{G - h(j',z)}{KGL},
\]
with $T_0 = G(L-1) + h(j',z)$, which lies in $[0, 2GL)$ because $h(j', z) < 2G$. Here the first factor is the amplitude of the preparation. After the swap the first register holds $j$, so only the term $j = j'$ contributes; the final Hadamards on the register holding $z$ contribute $K^{-1/2}$ to the amplitude of zero, and those on $u$ contribute $(2GL)^{-1/2}\sum_u$. The circuit has an even number of Hadamards, since its Hadamards on the $j$ and $u$ registers come in pairs. Controlling the sign and the swap gives a controlled version: without them, the Hadamards cancel.

\emph{The sum.} Prepare a register on $[L]$ in the uniform superposition by Hadamards. On $k$ disjoint intervals $I_1, \dots, I_k$ of $[L]$ of length $\alpha L$ each, which fit since $k\alpha < 1$, apply the controlled version of $C_i$ for the predicate $[\ell \in I_i]$ of the register, one after the other; for the remaining values of $\ell$ flip a fresh work bit, by $H D_{[\ell \notin \cup_i I_i]\, x} H$ on that bit, which makes their block zero. For $\ell \in I_i$ every other controlled circuit is the identity, so the block at $\ell$ is $B(C_i)$. Undo the Hadamards on the register. Projecting onto zero work, the register contributes $\frac1L \sum_{\ell \in [L]}$ of the blocks applied at $\ell$, which is $\frac{\alpha L}{L} \sum_i B(C_i)$.
\end{proof}

\begin{figure}[ht]
\noindent\fbox{\begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}
\textbf{Compiling a rectangular block.} $\mathsf{Rel}_p$ on a block implementation of $T$:
\begin{enumerate}
  \item Build $C$ from the implementation (\cref{lem:hermitian-test,lem:real-rep}), sample $h$, and build $\tilde C$ (\cref{lem:noise-circuit}).
  \item Run $\Exact(1^t, 1^{s''}, \tilde C)$, for a common polynomial bound $s''$ that covers the circuits of the hybrids in \cref{sec:compile-security}, and let $D$ be the circuit it describes, preceded by the preparation of $\ket\eta$ on the extra qubit of $\cR$.
  \item Output a description of $W' = X_{\mathrm{ctrl}} D^\dagger Z_{\mathrm{answer}} D$, where $X_{\mathrm{ctrl}}$ flips the control qubit of \cref{lem:hermitian-test}, the first of the $v$ qubits. Let $J'_{\mathrm{in}}$ place the $k_{\mathrm{in}}$ input qubits of $T$ as qubits $2, \dots, k_{\mathrm{in}} + 1$, and $J'_{\mathrm{out}}$ the $k_{\mathrm{out}}$ output qubits as qubits $2, \dots, k_{\mathrm{out}} + 1$, each appending all other qubits of $W'$, the control qubit included, in $\ket0$.
\end{enumerate}
\end{minipage}}
\end{figure}

\begin{lemma}[Correctness of the compiler]\label{lem:compile-correct}
Except with probability $2^{-t} \le 2^{-p}$, the block of $W'$ satisfies $\norm{J'^\dagger_{\mathrm{out}}W'J'_{\mathrm{in}} - 2\sin(\pi/(2q))T}_{\op} \le 2^{-p}$.
\end{lemma}

\begin{proof}
\emph{The effect.} Condition on the correctness event of \cref{lem:equal-blocks}. Then the acceptance effect of $D$ on the $v$ qubits, with zero work, is the compression to $\ket\eta$ of $E = \tfrac{\alpha^2}{4}X^{\mathsf T}X$ for $X = B(C) + N_h$. Every entry of $N_h$ has absolute value at most $G/(KGL)$, so $\norm{N_h}_{\op} \le \norm{N_h}_{\mathrm F} \le 1/L$, and by \cref{lem:real-rep} $X$ is within $\varepsilon = \delta_0/2 + 1/L$ of $Y = \cR(B_T)$. Moreover $Y^{\mathsf T}Y = \cR(B_T^\dagger B_T) = \cR(B_T^2)$, whose compression to $\ket\eta$ is $B_T^2$, and $\norm{X^{\mathsf T}X - Y^{\mathsf T}Y}_{\op} \le \varepsilon(2 + \varepsilon)$. So the effect of $D$ is within $\tfrac{\alpha^2}{4}\varepsilon(2+\varepsilon) \le \varepsilon/2$ of $\tfrac{\alpha^2}{4}B_T^2$.

\emph{The block.} Write $J_v$ for the embedding of the $v$ qubits with all other qubits of $D$ in $\ket0$. Since $D^\dagger Z_{\mathrm{answer}} D = I - 2D^\dagger \Pi_{\mathrm{acc}} D$ for the projector $\Pi_{\mathrm{acc}}$ onto acceptance, $J_v^\dagger D^\dagger Z_{\mathrm{answer}} D J_v$ is $I - 2$ times the effect of $D$, hence within $\varepsilon$ of $I - \tfrac{\alpha^2}{2}B_T^2$. Now $B_T^2 = \tfrac14(I - 2A_T + A_T^2)$, and $A_T^2$ is block diagonal for the control qubit, so the block of $I - \tfrac{\alpha^2}{2}B_T^2$ from control $0$ to control $1$ is $\tfrac{\alpha^2}{4}\hat T$. The flip $X_{\mathrm{ctrl}}$ commutes with $J_v$ and maps control $1$ to control $0$. Since $J'_{\mathrm{in}} = J_v(\ket0 \otimes I_{k_{\mathrm{in}} \to k})$ and $J'_{\mathrm{out}} = J_v(\ket0 \otimes I_{k_{\mathrm{out}} \to k})$, the block of $W'$ is within $\varepsilon$ of $\tfrac{\alpha^2}{4} I_{k_{\mathrm{out}} \to k}^\dagger \hat T I_{k_{\mathrm{in}} \to k} = \tfrac{\alpha^2}{4}T$, and both embeddings append zeros, with shape $(k_{\mathrm{in}}, k_{\mathrm{out}})$. Since $|\alpha^2 - 8\sin(\pi/(2q))| \le 2 \cdot \tfrac15 \cdot \tfrac1L + \tfrac1{L^2} \le \tfrac1L$ and $\norm T_{\op} \le 1$, the block of $W'$ is within $\varepsilon + 1/(4L) \le 2^{-p}$ of $2\sin(\pi/(2q))T$.
\end{proof}

\subsection{Security}\label{sec:compile-security}

Let $T_0, T_1$ be the blocks of two implementations of the same shape with $\norm{T_1 - T_0}_{\op} \le \delta_0 = 2^{-64(p+v+2)}$, and write $B_b = B(C_b)$ for the accepting blocks of the two real circuits. Since $\norm{B_{T_1} - B_{T_0}}_{\op} = \tfrac12\norm{A_{T_1} - A_{T_0}}_{\op} = \tfrac12\norm{T_1 - T_0}_{\op}$, \cref{lem:real-rep} and the fact that $\cR$ preserves the operator norm give
\begin{equation}\label{eq:block-distance}
  \norm{B_1 - B_0}_{\op} \le \tfrac{\delta_0}{2} + \tfrac{\delta_0}{2} + \tfrac{\delta_0}{2} \le 2\delta_0 .
\end{equation}
Order the $K^2$ entries of a $K\times K$ matrix in row-major order. For an entry $(j,z)$, let $M_{(j,z)}$ be the matrix that agrees with $B_1$ on the entries before $(j,z)$ and with $B_0$ on $(j,z)$ and after.

\begin{lemma}[Prefixes are sums of four rectangles]\label{lem:prefix}
For every entry $(j,z)$ there is a real circuit, of size polynomial in the sizes of $C_0$, $C_1$ and the circuit for $N_h$, whose block is $\alpha(M_{(j,z)} + N_h)$.
\end{lemma}

\begin{proof}
$M_{(j,z)}$ is the sum of four restrictions of $B_0$ or $B_1$ to rectangles, sets of the form (an interval of rows) $\times$ (an interval of columns): $B_1$ on the rows above $j$; $B_1$ on row $j$ to the left of $z$; $B_0$ on row $j$ from $z$ on; and $B_0$ on the rows below $j$. To restrict the block of a circuit to rows $I_r$ and columns $I_c$, compute $[\text{column} \notin I_c]$ into a fresh work bit before the circuit and $[\text{row} \notin I_r]$ into another fresh work bit after it: projecting onto zero work removes exactly the entries outside the rectangle. Controlling these two computations together with the flag flip of $C_b$ gives a controlled version. The four restricted circuits and the circuit for $N_h$ are five summands, and \cref{lem:noise-circuit} combines them.
\end{proof}

\begin{lemma}[The shift rarely wraps]\label{lem:wrap}
Let $\Delta \in G^{-1}\Z$ with $|\Delta| \le 2\delta_0$, and let $u$ be uniform in $[2G]$. Then $KGL\Delta$ is an integer, $u' = u + KGL\Delta \bmod 2G$ is uniform in $[2G]$, and $u + KGL\Delta \notin [0, 2G)$ with probability at most $KL\delta_0$.
\end{lemma}

\begin{proof}
$G\Delta$ is an integer and $KL$ is an integer. Adding a constant modulo $2G$ is a bijection of $[2G]$. The sum leaves $[0, 2G)$ for exactly $|KGL\Delta|$ values of $u$ (or all of them, if $|KGL\Delta| \ge 2G$), so with probability at most $KGL|\Delta|/(2G) \le KL\delta_0$.
\end{proof}

\begin{proof}[Proof of \cref{lem:rect-blocks}]
$\mathsf{Rel}_p$ is PPT, since $\Exact$ is, and correctness is \cref{lem:compile-correct}. For security, $\mathsf{Rel}_p(T_b)$ is computed from $\Exact$ applied to the two-interval circuit with block $\alpha(B_b + N_h)$, by a procedure that does not depend on $b$; so it suffices to compare these obfuscations. We pass from $b = 0$ to $b = 1$ through the five-interval circuits of \cref{lem:prefix}, entry by entry.

\emph{At the ends.} The two-interval circuit for $B_0$ and the five-interval circuit for $M_{(0,0)} = B_0$ have the same block, so \cref{lem:equal-blocks} switches between their obfuscations; likewise at the end, between the five-interval circuit with $B_1$ in every entry and the two-interval circuit for $B_1$.

\emph{Changing one entry.} Let $(j,z)$ be the next entry and $(j,z)^+$ its successor, and $\Delta = (B_1 - B_0)_{jz}$; by \eqref{eq:block-distance}, $|\Delta| \le 2\delta_0$, and $\Delta \in G^{-1}\Z$.
\begin{enumerate}
  \item Puncture $h$ at $(j,z)$ and hardwire the value $h(j,z)$. The block is unchanged, so \cref{lem:equal-blocks} applies.
  \item Replace the hardwired value by a uniform $u \in [2G]$, by puncturing security (\cref{def:pprf}); the rest of the experiment is computable from the punctured key.
  \item Replace $M_{(j,z)}$ by $M_{(j,z)^+}$ and, at the same time, $u$ by $u' = u + KGL\Delta \bmod 2G$. If the addition does not wrap, the entry $(j,z)$ of $M + N_h$ changes by $\Delta - (u' - u)/(KGL) = 0$, and no other entry changes, so the blocks are equal and \cref{lem:equal-blocks} applies. By \cref{lem:wrap} the addition wraps with probability at most $KL\delta_0$. The comparison of equal blocks is made for each fixed $u$, so the reduction never needs to compute $\Delta$: for each $u$ it is a fixed pair of circuits.
  \item Since $u'$ is uniform and independent of the punctured key (\cref{lem:wrap}), undo steps 2 and 1 for the new matrix.
\end{enumerate}

\emph{Counting.} Choose the P-PRF so that each puncturing hybrid costs at most $2^{-t}$ against adversaries of size $2^{2t}$, and then choose $s''$ to accommodate all the punctured and five-interval circuits. Every reduction runs the test once and generates the rest of its experiment in size $\poly(p) + 2^p \le 2^t$, so each use of \cref{lem:equal-blocks}, and each puncturing hybrid, changes the acceptance probability by at most $2 \cdot 2^{-t}$. With $K^2$ entries, each using $O(1)$ applications of \cref{lem:equal-blocks} and of puncturing security and one wrap event, the total change is at most
\[
  O\bigl(K^2 (2^{-t} + KL\delta_0)\bigr) = O\bigl(2^{2v + 2 - 8a} + 2^{3v + 3 + 8a - 64a}\bigr) \le 2 \cdot 2^{-p}
\]
for all sufficiently large $p$, since $a = p + v + 2$.
\end{proof}

%% file: generated-2/sec/words.tex
\section{Exact equality: words and one Hadamard per wire}\label{sec:words}

This section reduces \cref{lem:equal-blocks} to a statement about words of Hadamards and signs. \Cref{sec:word-identities} defines words and states \cref{lem:word-identities}: an obfuscator for words under which four rules of rewriting are undetectable. \Cref{sec:one-hadamard} rewrites a real circuit so that each wire has exactly one Hadamard, and \cref{sec:exact} defines $\Exact$ and proves its correctness. Its security, \cref{sec:equal}, derives the change from $C_0$ to $C_1$ from the four rules.

\subsection{Words and their identities}\label{sec:word-identities}

\begin{definition}[Words]\label{def:word}
A \emph{word} is a finite sequence of Hadamards $H_i$ on single wires $i$ and diagonal signs $D_F$ for Boolean circuits $F$ of the wires' values; as a product it acts from right to left. The wires are divided into input wires $\mathsf W$, which hold an arbitrary state, and plus wires $\pr$, which start in $\ket+$; $\pr$ contains a distinguished wire $p$. After the word, only $p$ is measured, in the computational basis; all other wires are discarded. For a set of wires $S$ write $H_S$ for the product of Hadamards on $S$, and for $f$ independent of $x_i$ put
\[
  E(S, F) = H_S D_F H_S, \qquad X_i(f) = H_i D_{x_i f} H_i .
\]
Since $H Z^{f} H = X^{f}$, the word $X_i(f)$ flips $x_i$ if $f = 1$ and does nothing otherwise.
\end{definition}

\begin{lemma}[Word identities]\label{lem:word-identities}
Under the assumptions of \cref{thm:main}, there is a PPT algorithm that, given a word and polynomial bounds on its number of wires, its number of gates and the sizes of its predicates, and a precision parameter $u$, outputs a classical obfuscation of the word, together with a coherent QPT evaluation circuit that uses one copy of the input. Except with probability $2^{-u}$ over the obfuscation, the evaluation circuit implements the measurement of $p$ that the word specifies, exactly. Two obfuscations, with the same bounds, are $(2^u, 2^{-u})$-indistinguishable if their words differ by one of the following operations, in either direction.
\begin{enumerate}
  \item \textbf{Elementary identities.} Cancel $H_i H_i$; commute Hadamards on distinct wires; commute $H_i$ with $D_F$ if $F$ ignores $x_i$; combine $D_F D_G$ into $D_{F + G}$; replace a predicate by an equivalent circuit; drop $D_0$.
  \item \textbf{Substitution.} Replace $X_i(f) D_G X_i(f)$ by $D_{G(x_i \leftarrow x_i + f)}$.
  \item \textbf{Input.} At the beginning of the word, delete $E(S, x_i F)$ for $i \in S \cap \pr$.
  \item \textbf{Output.} At the end of the word, delete any subword acting only on discarded wires.
\end{enumerate}
The first two operations apply anywhere inside a word. The algorithms run in time polynomial in the bounds and $u$.
\end{lemma}

All four rules preserve the measurement the word specifies. Elementary identities and substitution are equalities of operators. Deleting $E(S, x_i F)$ at the beginning is correct because $H_i$ maps the initial $\ket+$ of wire $i$ to $\ket 0$, on which $D_{x_i F}$ acts trivially, and the Hadamards on $S$ then cancel. Deleting gates on discarded wires at the end does not change the distribution of $p$. \Cref{lem:word-identities} says that the obfuscation hides each of these changes; \cref{sec:encoding,sec:encsec,sec:identities,sec:params} prove it. We write $W_0 \eqc W_1$ when the rules pass from $W_0$ to $W_1$ in finitely many steps, each between words within the common bounds. The number of steps can be exponential; \cref{sec:params} counts it and chooses the precision $u$ accordingly.

\subsection{One Hadamard per wire}\label{sec:one-hadamard}

Let $C$ be a real circuit with $w$ input wires, $h \ge 1$ work wires and $g_0$ Hadamards; the circuits we compare have the same input length $w$, and we pad them to common values of $h$ and $g_0$ with idle work wires and cancelling pairs of Hadamards. We now rewrite $C$ so that each wire has exactly one Hadamard, at the cost of extra wires whose values are classical records.

\paragraph{Transferring a wire.} We represent a logical bit by $b + \alpha$, where $b$ is the current physical wire and $\alpha$ a bit recorded earlier (initially $\alpha = 0$). Diagonal signs of $C$ are evaluated on the represented bits. To apply a Hadamard to the logical bit, take a fresh plus wire $c$, apply the sign $\chi((b + \alpha)c)$, apply $H$ to $b$, and call its new value $\beta$. The logical bit is now represented by $c + \beta$, and $\beta$ is kept as a record that later gates may use as a control.

\begin{lemma}[Transfer]\label{lem:transfer}
Let $\psi \colon \{0,1\} \to \cH$ give the vector-valued amplitudes of the logical bit, for any Hilbert space $\cH$ holding the other wires and a reference. Then for all $\alpha, \beta, c$,
\begin{equation}\label{eq:transfer}
  \frac12 \sum_{b} \chi\bigl((b + \alpha)c + \beta b\bigr)\, \psi(b + \alpha) = 2^{-1/2} \chi(\alpha\beta)\, (H\psi)(c + \beta),
\end{equation}
where $(H\psi)(y) = 2^{-1/2}\sum_a \chi(ay)\psi(a)$. Moreover $\sum_{c} \chi((b + \alpha + j)c) = 2[j = b + \alpha]$ for every bit $j$.
\end{lemma}

\begin{proof}
Substitute $a = b + \alpha$: then $\chi((b+\alpha)c + \beta b) = \chi(ac + \beta a + \alpha\beta) = \chi(\alpha\beta)\chi(a(c + \beta))$, and $\tfrac12\sum_a \chi(a(c+\beta))\psi(a) = 2^{-1/2}(H\psi)(c+\beta)$. The second identity is the sum of $\chi(e c)$ over $c \in \{0,1\}$, which is $2$ for $e = 0$ and $0$ for $e = 1$.
\end{proof}

The left side of \eqref{eq:transfer} is the amplitude of $\ket\beta_b\ket c$ after the transfer, starting from $\sum_b \psi(b+\alpha)\ket b \otimes \ket+_c$: the factor $\tfrac12$ is the normalization of $\ket+_c$ and of $H_b$. So after the transfer the represented bit has the amplitudes $H\psi$, as a Hadamard should, the record $\beta$ is uniform, and the only other effect is the sign $\chi(\alpha\beta)$, which depends on records only. The second identity says that one final transfer, followed by a bare Hadamard on its successor $c$, outputs the represented value $j = b + \alpha$, again up to a sign that depends only on the records and the output.

\paragraph{The rewritten circuit.} Initialize each work wire of $C$ by transferring a plus wire once, which gives the logical value $H\ket+ = \ket0$. Then execute $C$ with each Hadamard replaced by a transfer, and finally perform a final transfer and a bare Hadamard for each of the $w + h$ logical wires, in a fixed order. Every physical wire now has exactly one Hadamard. There are
\[
  q = w + 2h + g_0
\]
records (one per initialization, per Hadamard of $C$ and per final transfer) and $w + h$ outputs, on $n = q + w + h$ wires. We reserve the last $w + h$ wires for the outputs; of the others, the first $w$ hold the input of $C$ at the start. For the resulting circuit $V$, the \emph{preparation}, write $x = (z, y)$ for a column, with $z$ the input and $y$ the initial values of the plus wires, and $r = (\rho, j)$ for a row, with records $\rho$ and outputs $j$.

\begin{lemma}[The preparation]\label{lem:one-hadamard}
There are signs $\sigma(\rho, j) \in \{1, -1\}$ such that for all $z, \rho, j$,
\begin{equation}\label{eq:preparation}
  \bra{\rho, j} V \ket{z, +\cdots+} = 2^{-q/2}\sigma(\rho, j) \bra{j} C \ket{z, 0\cdots0}.
\end{equation}
\end{lemma}

\begin{proof}
Apply \cref{lem:transfer} at each transfer, in order, with the remaining wires and a reference in $\cH$. Each of the $q$ transfers contributes a factor $2^{-1/2}$ and a sign that depends only on records; the initializations turn plus wires into logical zeros, and the final transfers with their bare Hadamards read out the logical values $j$ with a sign that depends on records and outputs. The diagonal signs of $C$ act on represented bits, so in between, the represented state evolves as under $C$.
\end{proof}

\subsection{The construction for equal blocks}\label{sec:exact}

Append a two-bit label $a$ on two plus wires, so that it starts in $\ket{++}$. Let $T$ be the set of rows $(\rho, j)$ for which the $h$ work bits of $j$ are zero. For a label value $e \in \{0,1\}^2$ and a set of rows $A$ put
\[
  M_e(V, A) = V^\dagger D_{p[a = e][x \in A]} V,
\]
where $x$ inside the sign denotes the values of the wires of $V$ after $V$, that is, the row.

\begin{figure}[ht]
\noindent\fbox{\begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}
\textbf{The construction of $\Exact(1^t, 1^s, C)$.} Obfuscate, by \cref{lem:word-identities} with the parameters of \cref{sec:params}, the word
\begin{equation}\label{eq:exact-word}
  H_p M_{00}(V, T),
\end{equation}
and evaluate it coherently, using $p$ as the answer bit.
\end{minipage}}
\end{figure}

\begin{lemma}[Correctness of $\Exact$]\label{lem:exact-correct}
On every input state $\rho$ of the $w$ input wires, the word \eqref{eq:exact-word} gives $p = 1$ with probability $\tfrac14 \Tr\bigl(B(C)^{\mathsf T} B(C)\rho\bigr)$.
\end{lemma}

\begin{proof}
Since $p$ starts in $\ket+$, applying the controlled sign $D_{p f}$ and then $H_p$ writes the bit $f$ into $p$: $(\ket0 + \chi(f)\ket1)/\sqrt2 \mapsto \ket{f}$. Here $f = [a = 00][x \in T]$ is evaluated after $V$, and $V^\dagger$ does not touch $p$, so the probability of $p = 1$ is the squared norm of the part of $V\ket{\psi}\ket{+\cdots+}$ with $a = 00$ and row in $T$, for a pure input $\psi$ (mixed inputs follow by linearity). The label is uniform over four values. By \eqref{eq:preparation}, summing the squared amplitudes over the $2^q$ records cancels $2^{-q}$, and summing over the outputs $j$ with zero work bits gives $\norm{B(C)\psi}^2$, so the probability is $\tfrac14 \bra\psi B(C)^\dagger B(C) \ket\psi$. Since $C$ is real, $B(C)^\dagger = B(C)^{\mathsf T}$.
\end{proof}

With \cref{lem:word-identities}, this proves the correctness part of \cref{lem:equal-blocks}, with failure probability $2^{-u} \le 2^{-t}$ (\cref{sec:params}).

\paragraph{Row signs.} For the security proof we need the entries of $V$ in closed form. Keep the physical input and output wires fixed, and within a preparation use subscripts $i$, ${<}i$, ${\ge}i$ in the order of its Hadamards, so that
\[
  V = H_{x_n} D_{G_n} \cdots H_{x_1} D_{G_1},
\]
where $D_{G_i}$ collects the signs applied after the Hadamard on wire $x_{i-1}$ and before the one on $x_i$.

\begin{lemma}[Row signs]\label{lem:row-signs}
For every row $r$ and column $x$, $\bra r V \ket x = 2^{-n/2}\chi(P_r(x))$, where
\begin{equation}\label{eq:row-sign}
  P_r(x) = r\cdot x + \sum_{i=1}^n G_i(r_{<i}, x_{\ge i}).
\end{equation}
If a preparation has signs after its last Hadamard, their exponent at the row $r$ is added to $P_r(x)$.
\end{lemma}

\begin{proof}
Each wire has one Hadamard, so exactly one path leads from column $x$ to row $r$: before the Hadamard on wire $x_i$, the wires $x_{<i}$ already hold their final values $r_{<i}$ and the others still hold $x_{\ge i}$. Along this path $D_{G_i}$ contributes $\chi(G_i(r_{<i}, x_{\ge i}))$ and the Hadamard on wire $i$ contributes $2^{-1/2}\chi(r_i x_i)$.
\end{proof}

By \cref{lem:row-signs}, the left side of \eqref{eq:preparation} is $2^{-n/2 - (n-w)/2}\sum_y \chi(P_r(z, y))$. Hence, for two circuits $C_0, C_1$ padded to the same bounds and with $B(C_0) = B(C_1)$, and for every marked row $r \in T$, the sums $\sum_y \chi(P_r(z,y))$ of the two preparations agree up to the sign $\sigma_0(r)\sigma_1(r)$, which does not depend on $z$.

%% file: generated-2/sec/equal.tex
\section{Security for equal accepting blocks}\label{sec:equal}

This section proves the security part of \cref{lem:equal-blocks} from the rules of \cref{lem:word-identities}. Suppose $B(C_0) = B(C_1)$ and let $V_0, V_1$ be the two preparations of \cref{sec:one-hadamard}, padded to the same wires. After an initial segment $A \subseteq T$ of the accepting rows has been processed, our word will be
\begin{equation}\label{eq:hybrid-word}
  H_p\, M_{11}(V_1, A)\, M_{00}(V_0, T \setminus A).
\end{equation}
For $A = \emptyset$ this is \eqref{eq:exact-word} for $C_0$, and for $A = T$, after renaming the label $11$ to $00$, it is \eqref{eq:exact-word} for $C_1$. To process the next row $r$ we move its mark from label $00$ to $01$ (\cref{sec:disjoint}), change the sign function of this row on label $01$ from that of $V_0$ to that of $V_1$ (\cref{sec:one-row}), and move the mark on to $11$. In this section $\eqc$ always refers to the rules of \cref{lem:word-identities}.

\subsection{Disjoint controls}\label{sec:disjoint}

Words controlled by complementary conditions act on complementary subspaces, so they commute as operators. The point of the next lemma is that the rules can prove it.

\begin{lemma}[Disjoint controls]\label{lem:disjoint-controls}
Let $c$ be a Boolean predicate, and let $U, V$ be words, no Hadamard of which acts on a bit tested by $c$. Then the words $U^\dagger D_{cF} U$ and $V^\dagger D_{(1+c)G} V$ commute by the elementary identities and substitution, using spare wires that $c$, $F$, $G$, $U$ and $V$ do not touch.
\end{lemma}

\begin{proof}
\emph{A sign and a conjugated sign.} First consider $D_{cF}$ and $E(S, (1+c)G)$. Take a register $y$ of spare wires, as many as $S$ and absent from all predicates, and let $\mathrm{SW}_c$ be the swap of $S$ and $y$ controlled by $c$, written as a product of controlled CNOTs, each of the form $X_{y_i}(c x_i)$ or $X_{x_i}(c y_i)$. We claim that $\mathrm{SW}_c$ commutes with $E(S, (1+c)G)$. Insert cancelling pairs of Hadamards on $y$ to write $E(S, (1+c)G) = H_{S \cup y} D_{(1+c)G} H_{S \cup y}$; this is allowed because $G$ ignores $y$. Conjugating a controlled CNOT by $H_{S\cup y}$ reverses its direction, $H_{S\cup y} X_{y_i}(cx_i) H_{S \cup y} \eqc X_{x_i}(c y_i)$, since both directions use the same sign $D_{c x_i y_i}$ with Hadamards on the target. Either direction commutes with $D_{(1+c)G}$ by substitution, because $(1+c)G(x_i \leftarrow x_i + c y_i) = (1+c)G$ (as $c(1+c) = 0$, and $c$ does not depend on $x_i$). Removing the extra Hadamards proves the claim. Now conjugating $D_{cF}$ by $\mathrm{SW}_c$, which is its own inverse, moves the dependence of $cF$ on the wires $S$ to $y$, by substitution; the result commutes with $H_S$ and therefore with $E(S, (1+c)G)$. Undo the swap.

\emph{Two conjugated signs.} The claim also holds for $E(R, cF)$ and $E(S, (1+c)G)$: conjugate both by $H_R$, which maps the first to $D_{cF}$ and the second to $E(R \triangle S, (1+c)G)$, using $H_i E(S', A) H_i \eqc E(S' \triangle \{i\}, A)$.

\emph{The general case.} We express $U^\dagger D_{cF} U$ as a product of terms $E(R, cA)$. Move the Hadamards of $U^\dagger$ to the center using $H_i E(R, A) H_i \eqc E(R \triangle \{i\}, A)$; each diagonal $D_A$ of $U$ that is met on the way is split as $D_{cA} D_{(1+c)A}$. The parts controlled by $1 + c$ commute past those controlled by $c$, by the two cases above, and cancel with their inverses on the other side of the center. Apply the same argument to $V^\dagger D_{(1+c)G} V$ with $1 + c$ in place of $c$; then every term of the first product commutes with every term of the second.
\end{proof}

\paragraph{Moving a mark.} Suppose the source label $e$ and the destination label $e'$ differ only in bit $b$ of $a$, and let $W$ be the test that the other bit of $a$ has the common value of $e$ and $e'$. Conjugate the current product of marks by
\[
  V^\dagger X_b(W[x = r]) V,
\]
with $V = V_0$ for the move $00 \to 01$ and $V = V_1$ for the move $01 \to 11$.

\begin{lemma}[Moving a mark]\label{lem:move-mark}
This conjugation exchanges the labels $e$ and $e'$ at the row $r$ of the preparation $V$, and leaves all other marks unchanged. The conjugating words can be added at the two ends of the word by the input and output rules.
\end{lemma}

\begin{proof}
The marks of the other preparation have labels outside $W$ (for the move $00 \to 01$, the marks of $V_1$ have label $11$; for $01 \to 11$, those of $V_0$ have label $00$), so by \cref{lem:disjoint-controls} with $c = W$ they commute with the conjugating word. For the marks of $V$ itself, cancel $V V^\dagger$ between the conjugating word and the mark and apply substitution: $X_b(W[x=r])$ flips the label bit $b$ exactly when the row is $r$ and the other label bit agrees, so $D_{p[a = e][x \in A]}$ becomes the mark with $e$ and $e'$ exchanged at $r$. We may split off or combine marks of $V$ by inserting or cancelling $VV^\dagger$.

The left copy of the conjugating word commutes through $H_p$, which it does not touch, and is deleted at the output. For the right copy, write it as $H_b (V^\dagger D_{b W[x=r]} V) H_b$. By the proof of \cref{lem:disjoint-controls}, with $c = b$, the parenthesized word is a product of terms $E(S, bF)$ with $b \notin S$. Conjugating each by $H_b$ adds $b$ to $S$, so each becomes $E(S \cup \{b\}, bF)$, which is deleted at the input since $b$ is a plus wire.
\end{proof}

\subsection{Changing one row}\label{sec:one-row}

With the row $r$ on label $01$, we first show that its mark is equivalent to a word that depends on $V$ only through the sign predicate $P = P_r$ of \eqref{eq:row-sign}, and then transform $P$ into the sign predicate of the same row in $V_1$.

\begin{lemma}[The sign of a row]\label{lem:row-sign}
For $P = P_r$,
\begin{equation}\label{eq:row-sign-word}
  M_{01}(V, \{r\}) \eqc \Lambda(P), \qquad \Lambda(P) = D_P\, E\bigl(x, p[a=01][x=0]\bigr)\, D_P ,
\end{equation}
where $x$ also denotes the set of wires of $V$.
\end{lemma}

\begin{proof}
In both copies of $V$ in $M_{01}(V,\{r\}) = V^\dagger D_{p[a=01][x=r]} V$, replace $G_i$ by $\hat G_i = G_i(r_{<i}, x_{\ge i})$. This is allowed: the gates between $D_{G_i}$ and the mark never apply a Hadamard to $x_{<i}$; the mark requires $x_{<i} = r_{<i}$; and $G_i + \hat G_i$ vanishes when $x_{<i} = r_{<i}$. So the difference $D_{G_i + \hat G_i}$ is controlled by $[x_{<i} \ne r_{<i}]$ and the mark by its complement, and the two copies of the difference cancel by \cref{lem:disjoint-controls}. Each restricted sign $D_{\hat G_i}$ depends on the wires $x_{<i}$ only through constants, so it commutes through the earlier Hadamards, and the preparation becomes $H_x D_{\sum_i \hat G_i}$. Conjugating the mark by constant flips translates $r$ to $0$, and passing these flips through $H_x$ gives the term $r\cdot x$ of $P$. The result is $D_P E(x, p[a=01][x=0]) D_P$.
\end{proof}

\paragraph{Permuting the signs.} With the row on label $01$, conjugate the product of marks by $X_i([a = 01]g)$, for any bit $i$ of $y$ and any predicate $g$ of the other bits of $x$. This flip is deleted at the input and at the output, by the same argument as in \cref{lem:move-mark}, and commutes with the marks on $00$ and $11$ by \cref{lem:disjoint-controls}. It also commutes with the middle factor of $\Lambda(P)$: conjugating both by $H_i$ gives words with disjoint controls on $x_i$: the flip becomes $D_{x_i [a=01] g}$, controlled by $x_i = 1$, and the middle factor becomes $E(x \setminus \{i\}, p[a=01][x=0])$, controlled by $x_i = 0$, so \cref{lem:disjoint-controls} applies with $c = x_i$. Hence substitution replaces $x_i$ by $x_i + g$ in $P$ on label $01$; the changed values of $P$ off this label cancel by \cref{lem:disjoint-controls}. So on label $01$ we may apply to $P$ any permutation of the strings $(z, y)$ that is a product of such flips: flips of one bit of $y$ controlled by a predicate of $z$ and the other bits of $y$.

\begin{lemma}[Pairing the disagreements]\label{lem:pairing}
Let $P, Q \colon \{0,1\}^{w} \times \{0,1\}^{m} \to \Z_2$ satisfy
\[
  \sum_{y} \chi(P(z, y)) = \sum_y \chi(Q(z,y)) \qquad \text{for every } z .
\]
Call a \emph{point flip} a permutation of $\{0,1\}^w \times \{0,1\}^m$ that negates one bit $y_k$ of $y$ when $z$ and the bits $y_i$, $i \ne k$, take fixed values, and does nothing otherwise. Then there are $N \le 2m \cdot 2^{w+m}$ point flips $\pi_1, \dots, \pi_N$ with
\[
  P \circ \pi_1 \circ \cdots \circ \pi_N = Q .
\]
Moreover, for every $j \le N$ there are a number $k$ and at most $2m$ point flips $\rho_1, \dots, \rho_r$ with $P \circ \pi_1 \circ \cdots \circ \pi_j = Q_k \circ \rho_1 \circ \cdots \circ \rho_r$, where $Q_k$ equals $Q$ on the first $k$ strings, in lexicographic order, of each of the sets $\{P = 1, Q = 0\}$ and $\{P = 0, Q = 1\}$, and equals $P$ elsewhere.
\end{lemma}

\begin{proof}
List the strings $(z,y)$ with $(P, Q) = (1, 0)$ in lexicographic order, and separately those with $(P, Q) = (0,1)$. For each $z$, the hypothesis says that $P(z, \cdot)$ and $Q(z, \cdot)$ take the value $1$ equally often, so the two lists contain equally many entries with that $z$. Since the order is lexicographic with $z$ first, entries of equal rank in the two lists have the same $z$; pair them. Applying the transposition of a pair to the argument of $P$ exchanges the values of $P$ at the two strings, so after all pairs have been transposed $P$ has become $Q$.

To transpose a pair $(z, y), (z, y')$, walk along a shortest path from $y$ to $y'$ on the cube $\{0,1\}^m$, flipping one bit at a time, and then retrace the path without its last edge. The composition transposes $y$ and $y'$ and fixes every other string. Each edge flips one bit of $y$ under the condition that $z$ and the other bits of $y$ take the values at that edge, which is an allowed flip.

A path has at most $m$ edges, so each transposition uses at most $2m - 1$ point flips, and there are at most $2^{w+m}$ pairs; hence $N \le 2m \cdot 2^{w+m}$. Since the pairs are disjoint, the transpositions of the first $k$ pairs, applied to the argument of $P$, exchange the values of $P$ within each of these pairs and nowhere else; the result is $Q$ on the strings of the two lists up to rank $k$, and $P$ everywhere else, which is $Q_k$. During the transposition of pair $k+1$, the current predicate is therefore $Q_k$ composed with the flips walked so far, at most $2m - 1$ of them.
\end{proof}

The predicate $Q_k$ is a function of $P$, $Q$ and two cutoffs, the $k$-th strings of the two lists: whether a string is in a processed prefix is decided by a comparison with a cutoff and the values of $P$ and $Q$ at the string. So $Q_k$ has a circuit of size $O(\lvert P\rvert + \lvert Q\rvert + w + m)$. A point flip tests $z$ and the other bits of $y$ against fixed values, a circuit of size $O(w + m)$; computing the flipped bits in order and evaluating $Q_k$ once on the result shows that every intermediate predicate has a circuit of size $O(\lvert P\rvert + \lvert Q\rvert + m(w + m))$.

Let $Q$ be the sign predicate of row $r$ in $V_1$, complemented if necessary so that $\sum_y \chi(P(z,y)) = \sum_y \chi(Q(z,y))$ for every $z$; this is possible because, by \cref{sec:exact}, the two sums agree up to a sign independent of $z$. By \cref{lem:pairing} and the permutations above, $\Lambda(P) \eqc \Lambda(Q)$ on label $01$. The two cutoffs are fixed non-uniformly, so the intermediate words have polynomial size even though the cutoffs may be hard to compute.

\begin{proposition}[Security for equal blocks]\label{prop:equal-blocks-security}
If $B(C_0) = B(C_1)$, then $H_p M_{00}(V_0, T) \eqc H_p M_{00}(V_1, T)$, through at most $2^{2n}\poly(B)$ applications of the rules, for $B$ as in \cref{sec:params}: there are at most $2^n$ marked rows, each processed with $\poly(B)$ applications besides at most $2^n$ transpositions of $\poly(B)$ applications each. Every intermediate word has size polynomial in the bounds.
\end{proposition}

\begin{proof}
Process the rows of $T$ in order. For the next row $r$, the word is \eqref{eq:hybrid-word}. Move the mark of $r$ from $00$ to $01$ (\cref{lem:move-mark} with $V = V_0$) and apply \cref{lem:row-sign} to obtain $\Lambda(P)$, with $P$ the sign predicate of $r$ in $V_0$. Transform it into $\Lambda(Q)$ by \cref{lem:pairing}. Since $\Lambda(Q + 1) \eqc \Lambda(Q)$ (the two constant signs $D_1$ cancel), we may take $Q$ to be exactly the sign predicate of $r$ in $V_1$, and apply \cref{lem:row-sign} backwards with $V_1$. Move the mark to $11$ (\cref{lem:move-mark} with $V = V_1$) and combine it with the processed rows. This gives \eqref{eq:hybrid-word} for $A \cup \{r\}$. At $A = T$, flip both label bits to rename $11$ to $00$; these flips are deleted at the input and output.
\end{proof}

With \cref{lem:word-identities} and the error count of \cref{sec:params}, \cref{prop:equal-blocks-security} proves the security part of \cref{lem:equal-blocks}.

%% file: generated-2/sec/encoding.tex
\section{Obfuscating a word}\label{sec:encoding}

This section constructs the obfuscator of \cref{lem:word-identities} and proves its correctness; \cref{sec:encsec,sec:identities} prove its security. \Cref{sec:computation} turns a word into a measurement-based computation in which every bit is measured once in the Hadamard basis, after a phase. \Cref{sec:encode-bit} encodes each bit of this computation in a superposition over an affine subspace, following Shmueli and Zhandry \cite{SZ25}, and \cref{sec:program} gives the classical program that the evaluator calls. \Cref{sec:word-correctness} proves that evaluation implements the word exactly.

\subsection{The computation}\label{sec:computation}

We use \emph{primary} positions $1, \dots, m$ and two \emph{auxiliary} positions $\Lstar$ and $\Lcirc$, interspersed among them. Each position $j$ holds a bit $x_j$, which starts in $\ket+$. At position $j$ we apply a sign $\chi(\Phi_j)$ and then measure $x_j$ in the Hadamard basis, obtaining the outcome $y_j$. The phase $\Phi_j$ may depend on earlier outcomes, on the initial corrections available so far (below), on $x_j$ and on later primary bits. The input register is separate. We prepare the primaries together at the start and each auxiliary just before it is used.

\paragraph{Input.} Each wire of the word is represented by its next primary bit plus a correction, as in \cref{sec:one-hadamard}. Let $b$ list the first primary bits assigned to the $w$ input wires. XOR $b$ into the input register and measure the input in the computational basis, obtaining $\xi$. Conditioned on $\xi$, the state of these primary bits is
\[
  \sum_b \psi(b + \xi)\ket b
\]
for the vector-valued input amplitudes $\psi$, since the CNOTs map $\sum_{b, i}\psi(i)\ket b\ket i$ to $\sum_{b,i}\psi(i)\ket b \ket{i + b}$. So the initial corrections of the input wires are $\xi$. On the plus wires we use as initial corrections bits $\mu_i$ sampled at $\Lstar$ (\cref{sec:program}); any choice works, since a bit flip preserves $\ket+$.

\paragraph{Schedule.} Reserve one unused primary per wire, then $\Lstar$. Allocate two intervals of primaries separated by $\Lcirc$, each of $2k + 6$ primaries for a bound $k$ on the number of Hadamards of the word. Number the primaries of each interval from $0$; we call those with odd numbers \emph{slots} and those with even numbers \emph{middle positions}. Assign the Hadamards of the word, in order, to consecutive slots of the first interval, starting with slot $1$. Finish with one primary per wire, starting with $p$, and a spare primary.

For a Hadamard on a wire represented by $b + \alpha$, let $c$ be the next primary bit of the wire. Add $(b + \alpha)c$ to the phase at the position of $b$; if the outcome is $\beta$, the wire is now represented by $c + \beta$, by \cref{lem:transfer}. Add each diagonal exponent of the word, evaluated on the represented wires, to the next phase, and place trailing diagonals at the final position of $p$. At that position, copy the represented value of $p$ to the answer before measuring the bit. All unused positions and both auxiliaries have zero logical phase in the construction; \cref{sec:identities} uses them as room to rewrite the word.

\subsection{Encoding a bit}\label{sec:encode-bit}

Each bit $x_j$ of the computation is stored as a superposition of points of an affine subspace, with a classical serial number that names the subspace; the logical bit is one coordinate of the point. Measuring the point in the Hadamard basis then yields, through a linear map, the logical Hadamard outcome.

\begin{definition}[Encoding of a bit]\label{def:encoding}
Put $D = 2r + 1$. At every position choose independent permutations $\sigma_0, \sigma_1$ of $\{0,1\}^r$ and $\pi_o$ of $\{0,1\}^{d_{\mathrm{out}}}$, for some $d_{\mathrm{out}} > r$, as in \cref{lem:permute-outputs}. A triple $(t, X, b) \in \Z_2^r \times \Z_2^r \times \Z_2$ encodes $x_j = b$ by a serial number $S$ and a point $U$,
\begin{align}
  S &= f_0(b, X) = \pi_o^{-1}\bigl(\mathrm{pad}(\sigma_b(X))\bigr), \label{eq:serial}\\
  U &= N t + A + \iota(X, b), \qquad \iota(X, b) = (0^r, X, b)^{\mathsf T}. \label{eq:point}
\end{align}
Here $\mathrm{pad}$ appends zeros, $N$ is a $D \times r$ matrix whose first $r$ rows form $I_r$, and $A \in \Z_2^D$ starts with $r$ zeros. The free entries of $N$ (its last $r + 1$ rows) and of $A$ are pseudorandom (\cref{sec:program}).
\end{definition}

\begin{lemma}[Decoding and the subspace]\label{lem:full-rank}
(a) Given $(S, U)$, the triple is determined: $t$ is the first $r$ coordinates of $U$; $(X, b)$ are the last $r+1$ coordinates of $U + Nt + A$; and $(S, U)$ is a valid encoding exactly when \eqref{eq:serial} holds for these values.
(b) For every serial number $S$, let $z$ be the first $r$ bits of $\pi_o(S)$ and put $X_b = \sigma_b^{-1}(z)$, $a = \iota(X_0, 0)$ and $W = \iota(X_0 + X_1, 1)$; these are defined whether or not the remaining bits of $\pi_o(S)$ are zero. If they are zero, the valid points with serial number $S$ are exactly
\[
  U = Nt + A + a + Wb,
\]
for $t \in \Z_2^r$ and $b \in \Z_2$; otherwise there are none. In either case the matrix $[N \mid W]$ has full column rank $r + 1$.
\end{lemma}

\begin{proof}
(a) The first $r$ coordinates of $Nt$ are $t$, and those of $A$ and $\iota(X,b)$ are zero. (b) A valid encoding with serial number $S$ has $\sigma_b(X) = z$, so $X = X_b$, and $\iota$ is linear, so $\iota(X_b, b) = \iota(X_0, 0) + b\,\iota(X_0 + X_1, 1)$. The columns of $N$ are independent because of $I_r$, and $W$ is not in their span: if $W = Nt$, comparing the first $r$ coordinates gives $t = 0$, but $W \ne 0$ since its last coordinate is $1$.
\end{proof}

\paragraph{Outcomes.} Let the evaluator measure $U$ in the Hadamard basis, obtaining $q \in \Z_2^D$. For a superposition $\sum_{t, b} \phi(b) \ket{Nt + A + a + Wb}$, the amplitude of $q$ is proportional to $\chi(q\cdot(A + a))\sum_t \chi((N^{\mathsf T} q)\cdot t)\sum_b \chi((W^{\mathsf T} q) b)\phi(b)$, which vanishes unless $N^{\mathsf T} q = 0$ and is then the logical Hadamard amplitude at $W^{\mathsf T} q$. With a mask $h \in \Z_2^D$ (\cref{sec:program}) the program uses
\begin{equation}\label{eq:outcome}
  \eta = q + h, \qquad \mathrm{Check} = [N^{\mathsf T}\eta = 0], \qquad y = W^{\mathsf T}\eta .
\end{equation}
The check is defined at every serial number, occupied or not, and uses neither the padding nor $X_0, X_1$. Only $y$ needs $W$, and so the inverse branches $X_0, X_1$.

\subsection{The classical program}\label{sec:program}

At position $j$ the program uses the following strings.
\begin{itemize}
  \item $Y$ lists the serial numbers of all primaries. The \emph{history} $\mathcal{H}_j$ consists of $Y$, the input correction $\xi$, all earlier physical outcomes $q$, and the serial numbers of the auxiliaries seen so far, including $S_j$ if $j$ is an auxiliary position; in that case $\mathcal H_j^-$ is $\mathcal H_j$ without $S_j$.
  \item $R_j$ lists the points of the strictly later primaries.
  \item $\mathcal{B}_j$ is the history at the time $j$ is prepared, including its serial number: $Y$ for primaries and $\mathcal H_j$ for auxiliaries.
\end{itemize}
We use independent P-PRFs at each position, and a further P-PRF, addressed by $S_{\Lstar}$, for the initial corrections $\mu$. The table lists the pseudorandom quantities at position $j$ and the strings at which their P-PRF is evaluated. Each quantity has its own P-PRF with its own uniform key, used only to compute that quantity; in particular the key of the last row is used only to derive the input permutation keys, which are used only through their permutations and inverses, as \cref{lem:permute-outputs} requires.

\begin{center}
\begin{tabular}{ll}
Quantity & Address \\ \hline
free entries of $N_j$ & $S_j$ \\
free entries of $A_j$ & $(\mathcal B_j, R_j)$ \\
mask $h_j$ & $\mathcal H_j$ \\
shared bit $E_j$ & $(\mathcal H_j, R_j)$ \\
input permutation key of an auxiliary & $(\mathcal H_j^-, R_j)$
\end{tabular}
\end{center}

We obfuscate one deterministic program with the following functionalities. Every call checks its own inputs: it checks every history given to it by \eqref{eq:outcome}, in order, and all given points by \eqref{eq:point}, in reverse order, and returns $\bot$ on a failed check or a malformed encoding.

\paragraph{Preparation and its inverse.} For the primaries, permute an $mD$-bit seed by an independent permutation $\pi_{\mathrm{in}}$, parse the result into $m$ triples, and compute $Y$ and then the points, in reverse order (the free entries of $A_j$ depend on $R_j$, the later points), and return both. For an auxiliary position, use the same procedure for a single triple with a $D$-bit seed, given $\mathcal H_j^-$ and $R_j$, with the input permutation keyed at the address in the table. The serial number permutations $\sigma_0, \sigma_1, \pi_o$ at position $j$ are shared by all addresses. Each inverse checks and decodes the points and inverts the input permutation; the inverse for the primaries also returns the vector $b$ used at the input.

\paragraph{Phase and output.} Given $\mathcal H_j$, $U_j$ and $R_j$, return
\begin{equation}\label{eq:phase}
  \Phi_j + h_j \cdot (U_j + A_j) + E_j + \bigl(E_{j^-} + q_{j^-}\cdot A_{j^-}\bigr),
\end{equation}
where $j^-$ is the previous position, and the parenthesized term is omitted at the first position. The suffix that position $j^-$ saw is $R_j$ or $(U_j, R_j)$, so both terms at $j^-$ can be recomputed. At the position where $p$ is read out, also return the represented value of $p$.

\begin{figure}[ht]
\noindent\fbox{\begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}
\textbf{Obfuscating and evaluating a word.}
\begin{itemize}
  \item \emph{Obfuscation.} Sample the keys, pad the program to a common polynomial size, and output its classical iO together with the public format.
  \item \emph{Evaluation.} Prepare the primaries on a uniform superposition of seeds. Use the inverse to erase the seed and XOR $b$ into the input. Measure $Y$ and the input, to obtain the initial history. Prepare each auxiliary just before it is used, likewise erasing its seed and measuring its serial number. At each position apply \eqref{eq:phase} as a sign, copy the answer if there is one, and measure $U_j$ in the Hadamard basis; append the outcome to the history.
\end{itemize}
Classical calls are implemented reversibly, with temporary work uncomputed. For coherent evaluation, all measured strings are kept in separate registers instead of being measured. On rejection, a fixed fallback answer is used.
\end{minipage}}
\end{figure}

\subsection{Correctness}\label{sec:word-correctness}

\begin{proposition}[Correctness of the word obfuscator]\label{prop:word-correctness}
If the classical obfuscation is correct on every input, then evaluation implements the measurement that the word specifies, exactly, on every input state, including states entangled with a reference.
\end{proposition}

\begin{proof}
Condition on simultaneous correctness of iO (\cref{rem:io-simultaneous}). We first evaluate the formulas as if failed outcome checks were not rejected, and show at the end that failed checks have probability zero.

Fix the occupied serial numbers, the input correction $\xi$, all physical outcomes and the answer. The preparation permutations disappear when the seeds are erased; this holds also for the auxiliary permutations, which are controlled by suffix points. Each logical assignment $x$ and each tuple of free coordinates $(t_j)_j$ determine exactly one tuple of points, by substituting in reverse order (\cref{lem:full-rank}). The input amplitude $\psi(b + \xi)$ and the indicator of the answer do not depend on the $t_j$.

The Hadamard measurements contribute $\sum_j q_j\cdot U_j$ to the phase exponent. Adding \eqref{eq:phase} over all positions cancels consecutive copies of $E_j$, and, up to a final sign that depends only on the transcript, gives
\[
  \sum_j \bigl(\Phi_j + \eta_j \cdot (U_j + A_j)\bigr) = \sum_j \bigl(\Phi_j + x_j y_j + t_j \cdot N_j^{\mathsf T}\eta_j + \eta_j\cdot a_j\bigr),
\]
by \cref{lem:full-rank}(b) and \eqref{eq:outcome}, since $U_j + A_j = N_j t_j + a_j + W_j x_j$. The last term at each position depends only on the transcript. Summing over $t_j$ annihilates every transcript that fails the check \eqref{eq:outcome}. Since each continuation of the evaluation is isometric, every prefix that fails a check has probability zero. What remains is the exponent $\sum_j(\Phi_j + x_j y_j)$ of the logical computation of \cref{sec:computation}, with initial corrections $\mu$.

It remains to compare normalizations. At each position, the preparation and the Hadamard layer each use $D - 1$ more bits than the logical computation, and summing over $t_j$ gives the relative amplitude factor $2^{r - (D - 1)} = 2^{-r}$. There are $2^r$ serial numbers at each position, and for fixed serial numbers and each logical outcome string there are $2^r$ choices of $q_j$ at each step, by the full rank of $[N_j \mid W_j]$. Summing squared amplitudes therefore gives exactly the output distribution of the logical computation, for every fixed $\mu$. The argument applies to vector-valued amplitudes, and hence to inputs entangled with a reference.
\end{proof}

%% file: generated-2/sec/encsec.tex
\section{Security of the encoding}\label{sec:encsec}

This section proves that five changes to the obfuscated program of \cref{sec:program} are undetectable. \Cref{sec:changes} treats changes of variables: moving phase terms between positions, and translating an outcome or a bit by a function of the available data. \Cref{sec:unused-bit,sec:unused-outcome} treat the two operations that \cref{sec:overview} described: fixing the outcome of an unused bit, and fixing an unused bit to a function of its serial number. \Cref{sec:identities} combines them into the rules of \cref{lem:word-identities}.

Each change below gives computationally indistinguishable obfuscations. A change substitutes throughout: in the logical phases $\Phi_i$, in the input vector returned by the inverse, and in the answer. A variable that is absent from all these functions is \emph{unused}. Equivalence of programs is checked on all strings, with a fixed default for failed decodings.

\subsection{Changes of variables}\label{sec:changes}

Write $P = \sum_j (x_j y_j + \Phi_j)$ for the total exponent, treating bits and outcomes as formal variables. A \emph{schedule} places each logical phase term at a position where its bits and its history are available. The terms are independent of the keys of the bits $E_j$.

\begin{lemma}[Equality of phases]\label{lem:phases}
Keeping the input and answer functions fixed, two schedules $(\Phi_i)$ and $(\Phi'_i)$ give indistinguishable obfuscations if, for each formal history, the difference of their total exponents does not depend on any bit $x_i$.
\end{lemma}

\begin{proof}
Put $\Delta_i = \Phi_i + \Phi'_i$ and $D_j = \sum_{i \le j}\Delta_i$. Neither the full sum $\sum_i \Delta_i$ nor the suffix $\sum_{i > j}\Delta_i$ depends on any $x_i$ with $i \le j$: the full sum depends on no bit at all, and the suffix uses only bits at later positions and the history. Hence $D_j$, the sum of the two, does not depend on these bits either, and we compute it from $(\mathcal H_j, R_j)$ by setting them to zero in the prefix.

Mask $E_j$ by $D_j$ for every $j$, using \cref{lem:mask-prf}. At position $j$ the two masks contribute $D_{j^-} + D_j = \Delta_j$ to \eqref{eq:phase}, taking the missing first mask to be zero, so the masked program with schedule $\Phi$ computes the phases of schedule $\Phi'$. The call at $j$ receives all arguments of both masks; if it accepts, it decodes their common variables consistently, and the formal identity needs no valid extension of the history. The two programs compute the same function, so iO applies.
\end{proof}

\begin{lemma}[Translating an outcome]\label{lem:translate-outcome}
For a bit $\rho$ computed from $\mathcal H_j$ and independent unchanged data, we may substitute $y_j \leftarrow y_j + \rho$ throughout, including in $P$.
\end{lemma}

\begin{proof}
We omit the index $j$. Translate the mask $h$ by $e = \rho\,(N_{D,*}, 0^r, 1)^{\mathsf T}$, where $N_{D,*}$ is the last row of $N$, so that $e$ has $\rho N_{D,*}$ in its first $r$ coordinates and $\rho$ in its last. Then
\[
  e\cdot(U + A) = \rho b, \qquad N^{\mathsf T} e = 0, \qquad W^{\mathsf T} e = \rho ,
\]
by \eqref{eq:point}: $U + A = Nt + \iota(X, b)$ and $(Nt)_D = N_{D,*}\cdot t$, so $e\cdot(U + A) = \rho(N_{D,*}\cdot t + (Nt)_D + b) = \rho b$; $N^{\mathsf T}e = \rho(N_{D,*}^{\mathsf T} + N_{D,*}^{\mathsf T}) = 0$, and $W^{\mathsf T} e = \rho$ since the first $r$ coordinates of $W$ are zero and its last is $1$. Thus the phase \eqref{eq:phase} absorbs the extra term $\rho x_j$ coming from the character $\chi(x_j y_j)$; the check is unchanged; and the outcome $y$ shifts by $\rho$ at every serial number. The next phase uses $q$ itself, not $\eta$, in its correction, so it does not change. Apply iO and \cref{lem:mask-prf}.
\end{proof}

\begin{lemma}[Translating a bit]\label{lem:translate-bit}
For a bit $d$ computed from $(\mathcal B_j, R_j)$ and independent unchanged data, we may substitute $x_j \leftarrow x_j + d$ throughout, including in $P$. If $x_j$ is unused, we may replace the outcome check by $N_j^{\mathsf T} \eta_j = \theta y_j$ for an independent $\theta \in \Z_2^r$ shared by all addresses at $j$.
\end{lemma}

\begin{proof}
We omit the index. Take $\theta = 0$ for the first claim and $d = 0$ for the second. On the triples $u = (t, X, b)^{\mathsf T}$ and on the masks make the simultaneous changes
\begin{equation}\label{eq:translate-bit}
  u' = u + W(d + \theta^{\mathsf T} t), \qquad N' = N + W\theta^{\mathsf T}, \qquad A' = A + Wd .
\end{equation}
Adding $W$ to the last $r + 1$ coordinates exchanges $(X_0, 0)$ and $(X_1, 1)$, so the map on triples is an involution that preserves $t$, $S$ and $U$. Compose the input permutation with this involution, and undo it in the inverse. All point checks still agree, including on invalid padding. For $\theta = 0$ we decode $b + d$, so the substitution restores every use of $b$, including in the inverse. The new check $(N')^{\mathsf T}\eta = \theta y$ is equivalent to $N^{\mathsf T}\eta = 0$, since $(N')^{\mathsf T}\eta = N^{\mathsf T}\eta + \theta (W^{\mathsf T}\eta)$.

The changes to the two consecutive phases in \eqref{eq:phase} are $h \cdot Wd$ and $q\cdot Wd$. XOR $h\cdot Wd$ into $E$ to cancel the first; this leaves $(h + q)\cdot Wd = yd$ at the successor, which cancels the extra term from the character $\chi(x_j y_j)$. At the last position the character correction depends only on the transcript and is omitted. Thus iO compares equal functions on every string.

Finally remove the involution by \cref{lem:permute-outputs}. For a primary, the address it needs is computed from $Y$ and, in reverse order, $R_j$ from the permuted seed. For an auxiliary, the address gives $\mathcal H_j^-$ and $R_j$, and the triple gives $S_j$. Refresh $N$, $A$ and $E$ by \cref{lem:mask-prf}.
\end{proof}

\subsection{When the bit is unused}\label{sec:unused-bit}

\begin{lemma}[Fixing the outcome of an unused bit]\label{lem:unused-bit}
If $x_j$ is unused, we may require $y_j = 0$ in the outcome check. We may then make changes that are valid under this restriction, and undo the restriction while $x_j$ remains unused.
\end{lemma}

\begin{proof}
Apply \cref{lem:translate-bit} with $d = 0$ and a uniform $\theta$. The only use of $\theta$ is now in the check $N_j^{\mathsf T}\eta_j = \theta y_j$. For $y_j = 1$ this check tests whether $N_j^{\mathsf T}\eta_j$ equals the random point $\theta$; replace it by zero by \cref{lem:sparse-trigger}. For $y_j = 0$ it is the original check. Now the program rejects $y_j = 1$; apply iO to the restricted programs, and reverse the changes.
\end{proof}

\subsection{When the outcome is unused}\label{sec:unused-outcome}

The second operation needs a statistical lemma about lossy keys. For a key $k$ of \cref{def:lossy} with domain $\Z_2^d$, sample independent uniform $x, z \in \Z_2^d$ and put $V = (F_k(x), z)$ and $b = \langle x, z\rangle$.

\begin{lemma}[Lossy keys hide inner products]\label{lem:stat-diff}
For every key $k$,
\[
  \mathbb{E}_V\bigl|\mathbb{E}[\chi(b) \mid V]\bigr|^2 = \frac{|\im F_k|}{2^d}.
\]
Take $\ell$ independent samples $(V_i, b_i)$ with the same key, let $Y$ be the tuple of the $V_i$ and $B = \sum_i b_i$, and put $\mathcal D_\beta = (Y, B + \beta)$ for $\beta \in \{0,1\}$. If $F_k$ is injective, $\mathcal D_0$ and $\mathcal D_1$ have disjoint supports. If $2|\im F_k| \le 2^d$, then $\TV(\mathcal D_0, \mathcal D_1) \le 2^{-\ell/2}$.
\end{lemma}

\begin{proof}
Fix $y \in \im F_k$ and $z$. Given $V = (y, z)$, $x$ is uniform on the fiber $F_k^{-1}(y)$, so
\[
  \mathbb E_z\bigl|\mathbb E[\chi(b) \mid V = (y,z)]\bigr|^2 = \frac{1}{|F_k^{-1}(y)|^2}\sum_{x, x' \in F_k^{-1}(y)} \mathbb E_z\, \chi(\langle x + x', z\rangle) = \frac{1}{|F_k^{-1}(y)|},
\]
by orthogonality of the characters: only the terms $x = x'$ remain. Averaging over $y$, which has probability $|F_k^{-1}(y)|/2^d$, gives $\sum_{y \in \im F_k} 2^{-d} = |\im F_k|/2^d$.

If $F_k$ is injective, each $V_i$ determines $x_i$ and so $b_i$, and $Y$ determines $B$. In general, $\TV(\mathcal D_0, \mathcal D_1) = \mathbb E_Y|\Pr[B = 0 \mid Y] - \Pr[B = 1 \mid Y]| = \mathbb E_Y|\mathbb E[\chi(B)\mid Y]|$. By independence of the samples, $\mathbb E[\chi(B) \mid Y] = \prod_i \mathbb E[\chi(b_i) \mid V_i]$, so by the Cauchy--Schwarz inequality and the first part,
\[
  \mathbb E_Y\bigl|\mathbb E[\chi(B) \mid Y]\bigr| = \prod_i \mathbb E_{V_i}\bigl|\mathbb E[\chi(b_i) \mid V_i]\bigr| \le \prod_i \Bigl(\frac{|\im F_k|}{2^d}\Bigr)^{1/2} \le 2^{-\ell/2}. \qedhere
\]
\end{proof}

\begin{lemma}[The serial switch]\label{lem:serial-switch}
For a parameter $r$, let $\sigma_0, \sigma_1$ be independent permutations of $\{0,1\}^r$ and $\pi_o$ one of $\{0,1\}^{d_{\mathrm{out}}}$, as in \cref{lem:permute-outputs}, and for $i \in \{0,1\}$ let $f_i(b, X) = \pi_o^{-1}\bigl(\mathrm{pad}(\sigma_b(X) \,\|\, i \cdot b)\bigr)$ on $b \in \{0,1\}$ and $X \in \{0,1\}^r$, where $\mathrm{pad}$ appends zeros. For a sufficiently large polynomial $d_{\mathrm{out}} = d_{\mathrm{out}}(r)$ and cryptographic parameters there is a constant $\delta > 0$ such that, for all sufficiently large $r$, every quantum test of size at most $2^{r^\delta}$ accepts obfuscations of $f_0$ and of $f_1$, padded to a common size, with probabilities that differ by at most $2^{-r^\delta}$.
\end{lemma}

For $i = 0$ this is the map $f_0$ of \eqref{eq:serial}, and $f_1$ is \eqref{eq:f1} below. Apart from the one-way functions of \cref{lem:lf-owf}, this lemma is the one place where lossy functions enter, through \cite{CN128}.

\begin{proof}
\emph{The reduction.} The obfuscations of $f_0$ and $f_1$ are exactly the distributions $R(\mathsf{Same})$ and $R(\mathsf{Disj})$ of \cite[Construction 6.6]{CN128}, and we apply the reduction in the proof of \cite[Proposition 9.1]{CN128}. Fix a challenge key $k$ of \cref{def:lossy} with domain length $d = a + 1$; a good key in lossy mode has image size at most $2^a$. Take $\ell = 6a$ samples in \cref{lem:stat-diff}: the two samplers $\mathcal D_0, \mathcal D_1$ have disjoint supports for an injective key and are within $2^{-3a}$ in total variation for a lossy one.

\emph{Parameters.} In the notation of that reduction let $n = r$, and let $0 < c < 1$ be the common security exponent of \cite[Section 6.3]{CN128}, taken at most $\beta$ after the constant-factor losses of the reductions. Put $\ell' = \lceil r^{c/2}\rceil$ (the auxiliary parameter $\ell$ of \cite{CN128}) and $a = \lfloor r^{1/d_0}\rfloor$, and take the parameter $u$ of \cite{CN128} equal to $a$, with a constant $d_0$ large enough that the two samplers have size $o(\ell')$. Take the parameters $N = d_{\mathrm{out}} \ge r^2$ of \cite{CN128}, large enough for these samplers, and $S$, a sufficiently large polynomial in $N$, and key length $S^{\lceil 2/c\rceil}$. (These $N$ and $S$ are those of \cite{CN128}, not our matrix and serial number.)

Let $\Gamma$ be the difference of the acceptance probabilities of the distinguisher on $\mathsf{Disj}$ and on $\mathsf{Same}$. Let $C_j$ sample $y \leftarrow \mathcal D_\beta$ for a uniform $\beta$ and append $j$ independent uniform bits, and let $C'_j$ append $\beta$ as well; pad both to $4r$ bits. As in \cite[Proposition 9.1]{CN128}, set
\[
  \Sigma = \sum_{j = 0}^{3r - 1} \bigl(\Psi(C'_j) - \Psi(C_j)\bigr).
\]
In injective mode, $y$ determines $\beta$, so $C'_j$ agrees with $C_j$ up to a permutation of the outputs. In lossy mode, $C'_j$ is within $2^{-3a}$ of $C_{j+1}$ in statistical distance, so the sum telescopes up to this error. Here $C_0$ takes fewer than $2^{\ell'}$ values and $C_{3r}$ has maximum point probability at most $2^{-3r}$. For a good key in mode $i$, \cite[Theorem 9.7 and Lemma 9.9]{CN128} give
\[
  |\Sigma - i\Gamma| \le O(r 2^{-a^c}) + 2^{-\Omega(r^{c^2/2})}.
\]
Indeed \cite[Theorem 9.7]{CN128} costs $O(\delta(a)) = O(2^{-a^c})$ per term, where $\delta(k) = 2^{-k^c}$ as in \cite{CN128}. The small-image extreme case of \cite[Lemma 9.9]{CN128} costs $O(2^{-\ell'^c} + 2^{2\ell' - \lfloor (r - \ell')/8\rfloor^c} + 2^{1 - (r - \ell')/2})$, which is $2^{-\Omega(r^{c^2/2})}$ since $2\ell' = O(r^{c/2}) = o(r^c)$, by \cite[Lemma 9.3(c)]{CN128}. The other extreme case costs $O(r^4 2^{-r}) + 2^{O(r) - r^2} + O(2^{-S})$, by the variance and collision estimates there.

Choose $0 < \delta' < \min(c/d_0, \vartheta/d_0, c^2/2)$ and put $t' = 2^{-\lceil r^{\delta'}\rceil}$. If $|\Gamma| > 2t'$, estimate $\Sigma$ to within $t'/4$ and test whether its absolute value exceeds $t'$. Each of the $O(r)$ summands is a difference of expectations of bounded variables, using two calls each \cite[Definition 9.6]{CN128}, so $\poly(r)/t'^2$ independent trials give error at most $1/20$. Including bad keys, the difference in acceptance probabilities between the two modes is at least $4/5$, contradicting \cref{def:lossy}. For a distinguisher of size $2^{r^{\delta'}}$ the reduction has size $\poly(r) 2^{O(r^{\delta'})} < 2^{d^\vartheta}$.

\emph{Adversary sizes.} \cite[Proposition 9.1]{CN128} is stated for distinguishers of polynomial size and for perfectly correct iO. We use its proof, not its statement, against distinguishers of size $2^{r^{\delta'}}$, and we check each step it uses. The primitives are instantiated as follows: iO by \cref{def:io} with simultaneous correctness (\cref{rem:io-simultaneous}); generators and P-PRFs by \cref{lem:prg-pprf}; the permutable family of \cite[Section 6.3]{CN128} by the quantum version in \cref{lem:permute-outputs}\iflean, which gives the Lean reference\fi. At a parameter $q$, each is $(2^{q^\beta}, 2^{-q^\beta})$-secure for one constant $\beta > 0$, after shrinking the exponents of \cref{def:io,def:lossy} and \cref{lem:prg-pprf} to a common value, and each reduction to it has size at most the size of the distinguisher plus $\poly(q, r)$, except the whole-table tests and the estimate of $\Sigma$, whose sizes are given below.
\begin{itemize}
  \item \emph{Program changes.} \cite[Lemma 7.2]{CN128} makes $2^{O(S\log S)}$ changes, each reduced to one primitive at key length $S^{\lceil 2/c\rceil}$, where the error is at most $2^{-S^2}$ against size $2^{S^2}$, which exceeds $2^{r^{\delta'}} + \poly(S)$. The total is $2^{O(S\log S) - S^2}$.
  \item \emph{Shorter parameters.} The generators of \cite[Lemmas 7.3, 8.2, 9.3 and 9.5]{CN128} have parameters $r^{\Omega(1)}$, among them $a = \lfloor r^{1/d_0}\rfloor$, so each costs $2^{-r^{\Omega(1)}}$ against size $2^{r^{\Omega(1)}}$; the exponents are at least $\min(c, \beta)/d_0$, and $\delta' < c/d_0$ and $\delta' < \vartheta/d_0$ keep the distinguisher below these sizes.
  \item \emph{Distributions.} The comparisons of \cite[Lemmas 9.4 and 9.8]{CN128} use the P-PRF at a parameter at least $r^2$, with error $2^{-r^2}$ against size $2^{r^2}$.
  \item \emph{Whole tables.} The tests in \cite[Lemma 9.9]{CN128} examine the table of P-PRF values, at cost $2^{O(r)}$, and do not run the distinguisher; against the bound $2^{r^2}$ they cost $2^{O(r) - r^2}$.
  \item \emph{Correctness.} Every iO change in \cite[Sections 7 to 9]{CN128} compares obfuscations of programs that compute equal functions, which needs only security of iO. Perfect correctness enters only when an obfuscated program is run inside another program; there we lose the simultaneous correctness error $2^{-\kappa}$ of \cref{rem:io-simultaneous} once per inserted obfuscation, in \cref{lem:unused-outcome}.
  \item \emph{Quantum advice.} All challenges are classical strings, and each reduction samples the rest of its experiment classically \cite[Section 12]{CN128}. Every reduction except the estimate of $\Sigma$ runs the distinguisher once, using one copy of its advice. The estimate runs it $\poly(r)/t'^2 = 2^{O(r^{\delta'})}$ times, each time on a fresh copy, and this factor is in the size bound above.
\end{itemize}
The bounds quoted from \cite{CN128} already sum their elementary hybrids: at most $2^{O(S\log S)}$ program changes in Lemma 7.2, $2^{\ell'}M$ count corrections in Theorem 8.3, $2^{r}$ address changes in Lemma 9.4 and $2^{4r}$ thresholds in Lemma 9.8, each against an elementary error small enough that the sum is $2^{-r^{\Omega(1)}}$, $2^{-\Omega(r^2)}$ or $2^{O(S\log S) - S^2}$. Each of these aggregated errors is at most $2^{-2r^{\delta'}}$ for large $r$, and only polynomially many in $r$ are added. So the analytic error in $|\Sigma - i\Gamma|$ is $o(t')$, as the estimate needs. Taking $\delta < \delta'$ absorbs the polynomial losses.
\end{proof}

\begin{lemma}[Fixing an unused bit by its serial number]\label{lem:unused-outcome}
Let $j$ be a position whose outcome $y_j$ is unused in the logical phases and the output. For a sufficiently large polynomial $d_{\mathrm{out}} = d_{\mathrm{out}}(r)$ and cryptographic parameters, there is a distribution of programs in which the serial number $S_j$ determines a bit $\rho(S_j)$ equal to $x_j$ at every valid point. The change does not depend on the phases, and $\rho(S_j)$ is available as soon as $S_j$ is. For some constant $\delta > 0$, the change costs at most $2^{-r^\delta}$ against adversaries of size $2^{r^\delta}$.
\end{lemma}

\begin{proof}
\emph{The switch.} Only the computation of $y_j$ in \eqref{eq:outcome} needs the inverse branches $X_0, X_1$; since $y_j$ is unused, we erase this computation by iO. By \eqref{eq:serial} and \eqref{eq:point}, the preparation and all point checks, including the inverse, now use the three permutation keys only through forward calls to $f_0$. Change all these calls to
\begin{equation}\label{eq:f1}
  f_1(b, X) = \pi_o^{-1}\bigl(\mathrm{pad}(\sigma_b(X)\,\|\,b)\bigr),
\end{equation}
and let $\rho(S)$ be bit $r + 1$ of $\pi_o(S)$. At every valid point this bit is $b$. We replace $x$ by $\rho(S)$ only after checking the point. On later histories, all identities used below hold for both values of $\rho$, including at invalid serial numbers. Any extra uses of $\rho$ are removed before the switch is reversed.

It remains to justify the switch from $f_0$ to $f_1$. Inside the program, use a single independently obfuscated copy of $f_i$ for all its calls. For each $i$ this costs one iO hybrid and the simultaneous correctness error of the inner obfuscation, and the rest of the program can be generated given this copy. \Cref{lem:serial-switch} then changes $f_0$ to $f_1$, and $\delta$ is the constant of that lemma, decreased to absorb the two iO hybrids.
\end{proof}

%% file: generated-2/sec/identities.tex
\section{Proof of the word identities}\label{sec:identities}

This section derives the four rules of \cref{lem:word-identities} from the changes of \cref{sec:encsec}. Throughout, we work with the total exponent $P$ modulo functions of the history, which \cref{lem:phases} allows us to drop or move. We substitute in the Hadamard characters $\chi(x_j y_j)$ as well, even when we display only the phases $\Phi_j$. Two restrictions are available: if $x_j$ is unused, we may set $y_j = 0$ (\cref{lem:unused-bit}); if $y_j$ is unused, we may fix $x_j$ to $\rho(S_j)$ (\cref{lem:unused-outcome}). We undo each restriction or fixing after use, and while one is in force we translate bits and outcomes only at other positions.

\subsection{Elementary identities}\label{sec:elementary}

\begin{lemma}[Cancellation]\label{lem:cancel}
Two successive Hadamards on the same wire can be removed.
\end{lemma}

\begin{proof}
Write $b, a$ for the bits at the positions of the two Hadamards, $\beta, \gamma$ for their outcomes, $\alpha$ for the correction with which the wire enters, and $c$ for the successor bit after the second Hadamard. By the schedule of \cref{sec:computation}, the two phases are
\[
  (b + \alpha)a, \qquad (a + \beta)c .
\]
Substitute $b \leftarrow b + c$ by \cref{lem:translate-bit}. The first phase gains $ca$ and the character $\chi(b\beta)$ gains $c\beta$, and together they cancel the second phase $(a + \beta)c$; so the phases reduce to $(b + \alpha)a$. Now $\beta$ is unused. Fix $b$ to $\rho = \rho(S_b)$ (\cref{lem:unused-outcome}) and substitute $\gamma \leftarrow \gamma + \rho + \alpha$ by \cref{lem:translate-outcome}; the character $\chi(a\gamma)$ then contributes $(\rho + \alpha)a$, which cancels the remaining phase. As $a$ is unused, set $\gamma = 0$ (\cref{lem:unused-bit}). Earlier uses of $b$, including the input if $b$ is an input bit, now read $c + \rho$, and the continuation uses $c + \rho + \alpha$. Substitute $c \leftarrow c + \rho$, which is possible since $S_b$ is part of $Y$ and so available at $c$. The two positions are now unused, and the original correction is restored.
\end{proof}

\paragraph{Placements.} A \emph{placement} of a word assigns its Hadamards to slots of the two intervals of \cref{sec:computation}, increasing in the order of the word, and places the exponent of each diagonal at the phase of some position after the slot of the preceding Hadamard and not after the slot of the following one (the first and last diagonals are bounded only on one side, by $\Lstar$ and by the readout position). All middle positions stay vacant. The schedule of \cref{sec:computation} is a placement, and any placement is a valid schedule: a diagonal reads represented values, that is, outcomes of earlier positions, corrections, and the successor bits of the wires, which sit at the slots of later Hadamards or at the readout positions and are therefore later primary bits.

\begin{lemma}[Moving a Hadamard]\label{lem:move-hadamard}
(a) Any two placements of the same word give indistinguishable obfuscations, through polynomially many applications of \cref{lem:phases,lem:cancel}.
(b) If two Hadamards on different wires are consecutive in the word, exchanging them in the word gives indistinguishable obfuscations.
(c) A first Hadamard of a wire, with no gate of the word before it on that wire, may move from slot $1$ of the first interval to the reserved primary of its wire before $\Lstar$.
\end{lemma}

\begin{proof}
\emph{Diagonals.} Moving a diagonal's exponent between two positions allowed by the definition does not change the total exponent, and its variables are available at both positions, so \cref{lem:phases} applies. We may therefore move diagonals freely within their allowed ranges.

\emph{One step.} Let a Hadamard on wire $i$ be at slot $a$, let the slot $a + 2$ be vacant, and push the diagonals that follow it in the word to a phase strictly after $a + 2$, at the slot of the next Hadamard or at the readout position; this is allowed since the next Hadamard is after $a + 2$, and a diagonal that reads the moved wire needs its outcome at the destination slot, which is available only after that slot. The middle position $a + 1$ is vacant. Insert a pair of Hadamards on wire $i$ at $a + 1$ and $a + 2$; this is \cref{lem:cancel} read backwards, since the two are successive on wire $i$. Now cancel the pair at $a$ and $a + 1$ by \cref{lem:cancel}. The Hadamard is now at slot $a + 2$. The calculation of \cref{lem:cancel} involves only the variables of wire $i$ at the two positions and the successor bit of the wire, so Hadamards of other wires placed between them do not matter; diagonals placed between them would, which is why we pushed them away. The step also applies when $a$ is the last slot of the first interval and $a + 2$ stands for slot $1$ of the second: the middle position is then the primary numbered $0$ of the second interval, and the auxiliary position $\Lcirc$ between them has zero phase, so all corrections the calculation needs are available. Each step is reversible.

\emph{Connectivity.} Let $P$ and $P'$ be two placements, and let $M$ place the $\ell$-th Hadamard at the earlier of its two slots in $P$ and $P'$. Then $M$ is increasing, hence a placement. To pass from $M$ to $P$, move the Hadamards, last one first, to their slots in $P$ by steps to the right: when the $\ell$-th Hadamard moves, the later ones are already at their slots in $P$, which lie after its target, so every slot it passes is vacant. In the same way we pass from $M$ to $P'$. Together with moves of the diagonals this proves (a); the number of steps is at most the number of Hadamards times the number of slots.

\emph{Exchanging.} For (b), by (a) place the two Hadamards at slots $a$ and $a + 2$ with $a + 4$ vacant, and the diagonals away from $(a, a+4]$. Insert a pair on the wire of the first Hadamard at $a + 1$ and $a + 4$; they are successive on that wire, because the Hadamard at $a + 2$ is on another wire. Cancel the pair at $a$ and $a + 1$. The first Hadamard is now at $a + 4$, after the second, which is the exchanged word in a placement. The intervals have room for this gap, since they have $2k + 6$ primaries.

\emph{Across $\Lstar$.} For (c), let $b$ be the reserved primary of the wire, before $\Lstar$, and let $0$ and $1$ denote the middle position $0$ and slot $1$ of the first interval, both after $\Lstar$. Insert a pair of Hadamards on the wire at $b$ and $0$ (\cref{lem:cancel} read backwards), and cancel the pair at $0$ and $1$; the Hadamard is now at $b$. In the calculation of \cref{lem:cancel} for the pair at $b$ and $0$, the first phase is $(b + \alpha)a$, with $a$ the bit at $0$ and $\alpha$ the initial correction of the wire (\cref{sec:computation}). For an input wire, $\alpha = \xi_i$ is part of the history from the start, so the calculation applies as it stands. For a plus wire, $\alpha = \mu_i$ is sampled at $\Lstar$, after $b$; we place $ba$ at $b$ and $\alpha a$ at $\Lstar$, where both are available, a schedule of the same total exponent, which \cref{lem:phases} allows. We use this move only when no gate precedes the Hadamard on the wire, so that nothing before $\Lstar$ needs $\mu_i$.
\end{proof}

\paragraph{Diagonals.} A diagonal that ignores a wire commutes with its Hadamard by \cref{lem:phases}: the two schedules have the same total exponent. Diagonals combine by adding their exponents, and iO permits replacing a predicate by an equivalent one. Together with \cref{lem:cancel,lem:move-hadamard}, this proves the elementary identities of \cref{lem:word-identities}: cancelling $H_iH_i$ in the word is \cref{lem:cancel} after moving the two Hadamards to successive slots, and commuting Hadamards on distinct wires is \cref{lem:move-hadamard}(b).

\subsection{A common identity for substitution and input}\label{sec:common}

\begin{lemma}[A common identity]\label{lem:common}
Let $(\ell, L)$ (bit, outcome) be an unused auxiliary position before a primary $(x, X)$ that is not the last on its wire, with the bit written first. Suppose that $x$ and a variable $\tau$ occur only in the exponent, with joint contribution
\begin{equation}\label{eq:common}
  xX + (x + \tau)F,
\end{equation}
including the Hadamard characters. Here $F$ ignores $x$ and $\tau$, and $xF$ can be placed at the auxiliary position. Take $\tau$ to be an outcome strictly between the two positions or, when the auxiliary position is $\Lstar$, a component of $\mu$. Then we may add $(X + F)g$ to the exponent, for any $g$ that ignores $\tau$ and uses only outcomes and corrections available at the auxiliary position and primary bits strictly after $x$. The continuation may use $X$ arbitrarily.
\end{lemma}

\begin{proof}
\emph{Inserting $\ell F$.} We may insert $\ell F$ at the auxiliary position. To see this, fix $\ell$ to $\rho(S_\ell)$ (its outcome $L$ is unused). Substituting $\tau \leftarrow \tau + \rho(S_\ell)$ adds $\rho(S_\ell)F$ by \eqref{eq:common}, which cancels the inserted term; use \cref{lem:translate-outcome} if $\tau$ is an outcome and \cref{lem:mask-prf} if it is a component of $\mu$. Undo the fixing. The same argument removes $\ell F$ after the change.

\emph{The change.} With $\ell F$ inserted, the relevant part of the exponent, including the character $\ell L$, is $\ell(L + F) + x(X + F) + \tau F$. Make the substitutions $\ell \leftarrow \ell + x$ (\cref{lem:translate-bit}) and $X \leftarrow X + L$ (\cref{lem:translate-outcome}):
\[
  \ell(L + F) + x(X + F) \;\longrightarrow\; \ell(L + F) + xX .
\]
Now $x$ is unused, so restrict $X$ to zero (\cref{lem:unused-bit}). Translating $\ell$ by $g$ adds $(L + F)g$, which equals $(X + L + F)g$ under the restriction. Place $Fg$ at the auxiliary position and $(X + L)g$ after $x$, and keep $X + L$ in the continuation. Restore the check and reverse both substitutions. The added term becomes $(X + F)g$. Remove $\ell F$.
\end{proof}

\begin{lemma}[Substitution]\label{lem:substitution}
Within the common bounds, the obfuscations of the words $D_G X_i(f)$ and $X_i(f) D_{G(x_i \leftarrow x_i + f)}$ are indistinguishable, with error at most a polynomial in the bounds of the words times the error that \cref{sec:encsec} gives for one change of the encoding, one for each change used in the proof below, including the polynomially many changes of \cref{lem:move-hadamard} that place and restore the word. With the parameters of \cref{sec:params}, which make the error of one change at most $2^{-(B+u)^2}$, this is at most $2^{-u}$, as \cref{lem:word-identities} requires. Hence the substitution rule of \cref{lem:word-identities} is sound.
\end{lemma}

\begin{proof}
Write $G = G^{(0)} + x_i g$ with $G^{(0)}, g$ independent of $x_i$, and move $D_{G^{(0)}}$ aside: since $G^{(0)}$ ignores $x_i$, it commutes with $X_i(f)$ by the elementary identities, and the substitution does not change it. Place the prefix of the word before $\Lcirc$, and the flip and the suffix after it. Write $(b, \beta)$ and $(x, X)$ for the positions of the two Hadamards of the flip $X_i(f) = H_i D_{x_i f} H_i$, $\alpha$ for the entering correction and $z$ for the successor. Including the characters, the exponent is
\[
  b\beta + xX + (b + \alpha)x + (x + \beta)(z + f) = xX + (x + \beta)\underbrace{(b + \alpha + z + f)}_{F} + \alpha\beta .
\]
Drop the history term $\alpha\beta$. The other wires do not change during the flip, so $f$ and $g$ use only corrections and outcomes known at $\Lcirc$ and primary bits after $x$. Thus $F$ is available at $\Lcirc$, including the bit $b$. Apply \cref{lem:common} with $\tau = \beta$ and the auxiliary position $\Lcirc$: the term $(z + X)g$, which is how $x_i g$ reads after the flip, becomes
\[
  (z + X)g + (X + F)g = (b + \alpha + f)g ,
\]
which is $x_i g$ evaluated before the flip with $x_i$ replaced by $x_i + f$. Restore the schedule. The substitution rule follows by applying this to $X_i(f) D_G X_i(f)$ and cancelling the two consecutive copies of the flip by the elementary identities.
\end{proof}

\begin{lemma}[Input]\label{lem:input}
At the beginning of a word, $E(S, x_i G)$ with $i \in S \cap \pr$ can be deleted.
\end{lemma}

\begin{proof}
Replacing $G$ by $G(x_i \leftarrow 1)$ does not change $x_i G$, so we may assume that $G$ ignores $x_i$. Put the first Hadamard $H_i$ (in the order of the word) just after $\Lstar$, and the other Hadamards of the first layer $H_S$ just before $\Lstar$. No successor bit is measured within this layer, so all arguments of $G$ are available at $\Lstar$. Write $(x, X)$ for the position of $H_i$ and $v$ for its successor. Including the character, the relevant terms are
\[
  xX + (x + \mu_i)v + (X + v)G .
\]
Since $\mu_i$ occurs only here, \cref{lem:common} with $\tau = \mu_i$, $F = v$ and $g = G$ cancels $(X + v)G$. Restore the schedule, and cancel the two Hadamard layers by \cref{lem:cancel}.
\end{proof}

\begin{lemma}[Output]\label{lem:output}
At the end of a word, any subword acting only on discarded wires can be deleted.
\end{lemma}

\begin{proof}
We work backwards from the end. Put a final diagonal at the readout position. Fix the final primary bits of the discarded wires that it uses, which is possible since their outcomes are unused (\cref{lem:unused-outcome}). The phase now depends only on the history, so delete it by \cref{lem:phases}, and undo the fixings.

On a discarded wire ending at $b$ we may append a transfer to any later unused primary $c$. To remove such a transfer, fix $c$ and delete $(b + \alpha)\rho$ by \cref{lem:phases,lem:translate-outcome}, since the outcome at $b$ is unused; undo the fixing. Thus we may remove the last transfer $b \to c$ and append the transfers $b \to a$ and $a \to c$ for a vacant primary $a$ between them, and cancel this pair by \cref{lem:cancel}. This deletes the final Hadamard of the wire while keeping its terminal position $c$ unchanged.
\end{proof}

\Cref{lem:cancel,lem:substitution,lem:input,lem:output} and the moves of \cref{sec:elementary} give the four rules. With the error count of \cref{sec:params}, they prove \cref{lem:word-identities}.

%% file: generated-2/sec/params.tex
\section{Setting the parameters}\label{sec:params}

This section chooses the parameters of \cref{sec:equal,sec:encoding,sec:encsec,sec:identities} and adds up the errors, which completes the proofs of \cref{lem:word-identities} and \cref{lem:equal-blocks}, and so, through \cref{sec:compile,sec:construction}, of \cref{thm:main}.

\begin{lemma}[Parameters]\label{lem:parameters}
With the choices below, every word identity of \cref{lem:word-identities} costs at most $2^{-u}$ against adversaries of size $2^u$, the evaluation fails with probability at most $2^{-u}$, and the total error over all word identities used in \cref{prop:equal-blocks-security} is at most $2^{-t}$. All programs have size polynomial in $s$, $t$ and $n$.
\end{lemma}

The proof occupies the rest of this section.

\paragraph{The word identities.} Put $B = 10 + n + s + t$, for $n$ the number of wires of the preparations in \cref{sec:one-hadamard}. The programs of the hybrids in \cref{sec:equal} store the two preparations, the current row and the two cutoffs of its sign predicate. A partial transposition in \cref{lem:pairing} uses $O(n)$ flips; we compute the updated bits in order and evaluate the predicate once on the result, so the circuit grows by the sum of the sizes of the controls, each updated bit being reused. After each substitution we replace the predicate by this equivalent circuit. \Cref{lem:disjoint-controls} needs $O(B)$ reusable spare wires. Hence $m = \poly(B)$ primaries suffice, allowing one per wire before $\Lstar$, a spare just after it, and room for the whole word with gaps on either side of $\Lcirc$.

There are at most $2^n$ marked rows and $2^n$ transpositions per row. Take $u = B^2$ in \cref{lem:word-identities}. The total error over all word identities in \cref{prop:equal-blocks-security} is then at most
\[
  2^{2n}\poly(B)\, 2^{-u} \le 2^{-t},
\]
against adversaries of size $2^t \le 2^u$; with the failure probability $2^{-u} \le 2^{-t}$ of \cref{lem:word-identities}, this proves \cref{lem:equal-blocks}.

\paragraph{Cryptographic parameters.} For precision $u$, take $r$ polynomially large so that $r^\gamma, r^\delta \ge (B + u)^2$ in \cref{lem:sparse-trigger,lem:unused-outcome}. Use $d_{\mathrm{out}}$ from \cref{lem:unused-outcome} and $D = 2r + 1$. All addresses and permutation block lengths in \cref{sec:program} are bounded by
\[
  I = B + u + 4m(d_{\mathrm{out}} + D) + w + 10,
\]
independently of key lengths. Choose the permutation parameters and then the P-PRF parameters for error $2^{-I^2}$ against size $2^{I^2}$ in the elementary comparisons of \cref{lem:mask-prf,lem:permute-outputs}, and enlarge the parameter $S$ in \cref{lem:unused-outcome} accordingly. Sections 7 to 9 of \cite{CN128} compare obfuscations of equal functions; we need simultaneous correctness (\cref{rem:io-simultaneous}) when inserting the inner obfuscation in \cref{lem:unused-outcome}.

Choose the outer iO last, with the same error and size guarantees. Each puncturing step stores one exceptional value and a cutoff, and each partial permutation has efficient circuits in both directions. The prefix masks of \cref{lem:phases} evaluate the two original schedules with some bits set to zero. Thus one polynomial padding bound works throughout.

\paragraph{The error per identity.} Each word identity takes polynomially many changes from \cref{sec:encsec}. At each position a single trigger, or a single set of serial number keys, serves all histories. Counting addresses and neighbor swaps costs $2^{O(I)}$, and only in \cref{lem:mask-prf,lem:permute-outputs}. Hence the total error per identity against size $2^u$ is at most
\[
  \poly(B + u)\Bigl(2^{-(B + u)^2} + 2^{O(I) - I^2}\Bigr) \le 2^{-u}
\]
for all sufficiently large parameters. Simultaneous correctness of the outer iO bounds the failure probability by $2^{-u}$. This proves \cref{lem:word-identities}, hence \cref{lem:equal-blocks}, \cref{lem:rect-blocks} and \cref{thm:main}.

%% file: generated-2/sec/apps.tex
\section{Applications}\label{sec:apps}

This section derives the applications from \cref{thm:main}. Each obfuscates a channel with classical output whose behavior is close to a fixed function, so we first bound the diamond distance of such channels and amplify their errors (\cref{sec:classical-output}). \Cref{sec:classical-inputs} obtains iO for pseudo-deterministic circuits and null-iO; \cref{sec:we,sec:snarg} obtain witness encryption and succinct arguments for QMA, and \cref{sec:poq} a publicly verifiable proof of quantumness.

\subsection{Diamond-distance bounds and amplification for channels with classical output}\label{sec:classical-output}

For an effect $A$, an operator with $0 \preceq A \preceq I$, and two classical strings $z_0, z_1$ of the same length, let $\mathcal M_A$ be the channel that measures $\{I - A, A\}$ and outputs $z_0$ on the first outcome and $z_1$ on the second.

\begin{lemma}[Binary measurements]\label{lem:binary-measurement}
For effects $A, A'$ on the same register and a fixed pair of strings,
\begin{equation}\label{eq:binary-measurement}
  \norm{\mathcal M_A - \mathcal M_{A'}}_\diamond \le 2\norm{A - A'}_{\op}.
\end{equation}
More precisely, $\norm{((\mathcal M_A - \mathcal M_{A'}) \otimes \mathrm{id})(X)}_1 \le 2\norm{A - A'}_{\op}\norm X_1$ for every reference system and every operator $X$. Let two channels first measure a classical input $x$ in the computational basis and then apply $\Psi_x$, respectively $\Psi'_x$, and suppose that $\norm{((\Psi_x - \Psi'_x) \otimes \mathrm{id})(X)}_1 \le c_x\norm X_1$ for every reference system and every $X$. Then their diamond distance is at most $\max_x c_x$.
\end{lemma}

\begin{proof}
On a joint input $X$ with a reference, the difference of the two outputs is
\[
  \bigl(\ket{z_1}\bra{z_1} - \ket{z_0}\bra{z_0}\bigr) \otimes \Tr_{\mathrm{in}}\bigl(((A - A') \otimes I)X\bigr).
\]
The first factor has trace norm at most $2$, and the second at most $\norm{A - A'}_{\op}\norm{X}_1$, since the partial trace does not increase the trace norm. This argument holds for every reference system. For a classical input, the measurement of $x$ dephases the input, which does not increase the trace norm; the dephased operator is block diagonal, with blocks $X_x$ on the remaining input and the reference, whose trace norms add up to at most $\norm X_1$. By the triangle inequality, the difference of the outputs has trace norm at most $\sum_x c_x\norm{X_x}_1 \le \max_x c_x \norm X_1$.
\end{proof}

\paragraph{Amplification.} For a circuit $Q$ with a binary answer write $A_Q$ for its acceptance effect. We apply three steps of the amplification of Marriott and Watrous \cite[proof of Theorem 3.3]{MW05}. Starting from the known outcome of the zero-work test, alternate the answer test and the zero-work test, recording the outcomes coherently, and accept if at least two of the three comparisons give agreement. On an eigenvector of the effect $A$ with eigenvalue $p$ the agreements are independent Bernoulli trials with mean $p$ \cite{MW05}, so the new effect is $g(A)$ for
\[
  g(p) = 3p^2(1 - p) + p^3 = 3p^2 - 2p^3 .
\]
Let $s$ bound the sizes of the unamplified circuits and all their input and output lengths. Iterate $k = \lceil 2\log_2(\lambda + s + 2)\rceil$ times and put $h = g^{\circ k}$. Each level uses a constant number of calls to the previous circuit and its inverse, so the amplified circuit has polynomial size.

\begin{lemma}[Amplification]\label{lem:amplification}
With $\eta = 2^{-2^k}$, we have $h(1/6) \le \eta$ and $h(5/6) \ge 1 - \eta$; $h$ is increasing, $h(p) \le p$ for $p \le 1/2$, and $h(p) \le 2p$ and $1 - h(p) = h(1 - p)$ for all $p \in [0,1]$. For all sufficiently large $\lambda$, $4\eta \le 2^{-64(\lambda + 1 + 2s + 2)}$, so two channels with input and output lengths at most $s$ and diamond distance at most $4\eta$ satisfy the hypothesis of \cref{thm:main} at parameter $\lambda + 1$.
\end{lemma}

\begin{proof}
Since $g(p) \le 3p^2$, the numbers $p_0 = 1/6$ and $p_{i+1} = g(p_i)$ satisfy $3p_{i+1} \le (3p_i)^2$, so $3p_k \le (1/2)^{2^k}$ and $h(1/6) \le \eta$. Since $g(1-p) = 1 - g(p)$, also $h(1 - p) = 1 - h(p)$, which gives $h(5/6) \ge 1 - \eta$. The derivative $g'(p) = 6p(1 - p)$ is nonnegative, so $g$ and $h$ are increasing. For $p \le 1/2$, $g(p) \le p$ is equivalent to $(1 - 2p)(1 - p) \ge 0$, and $g$ maps $[0, 1/2]$ to itself, so $h(p) \le p$ there; for $p > 1/2$, $h(p) \le 1 < 2p$. Finally $4\eta \le 2^{2 - (\lambda + s + 2)^2}$ since $2^k \ge (\lambda + s + 2)^2$, and $(\lambda + s + 2)^2 \ge 64(\lambda + 2s + 3) + 2$ for all sufficiently large $\lambda$. The parameter $R$ of \cref{thm:main} at $\lambda + 1$ is at most $\lambda + 1 + 2s + 2$.
\end{proof}

\subsection{iO for Pseudodeterministic circuits and null iO}\label{sec:classical-inputs}

\begin{corollary}[Pseudo-deterministic iO {\cite[Definitions 3.3, 3.5]{BKNY23}, \cite[Definition 18]{BGMS25}}]\label{cor:pseudo-det}
Let $Q$ be a quantum circuit with classical input $x$, $l$ output bits and a predominant function $b_Q$, with $\max_x \Pr[Q(x) \ne b_Q(x)]$ negligible. Under the assumptions of \cref{thm:main}, there is an obfuscator such that, except with probability $\negl(\lambda)$ over the obfuscation, evaluation recovers $b_Q(x)$ with overwhelming probability for every $x$, and circuits with the same lengths, the same size bound and the same predominant function have indistinguishable obfuscations.
\end{corollary}

\begin{proof}
Let $Q'$ measure $x$ in the computational basis, run $Q(x)$ independently $r = 4 \cdot 2^k + 1$ times, and output the most frequent string, breaking ties lexicographically; it has polynomial size since $2^k \le 2(\lambda + s + 2)^2$. Obfuscate $Q'$ by \cref{thm:main} at parameter $\lambda + 1$. For sufficiently large $\lambda$ a single run errs with probability at most $1/6$, so by Hoeffding's inequality at least $r/2$ runs err with probability at most $e^{-2r/9} \le \eta$. Hence for each $x$ the output distribution of $Q'$ is within $\ell_1$ distance $2\eta$ of the point mass at $b_Q(x)$. After measuring $x$, the channel of $Q'$ ignores the rest of its input and outputs a classical state $\sigma_x$, so with any reference $((\Psi_x - \Psi'_x) \otimes \mathrm{id})(X) = (\sigma_x - \sigma'_x) \otimes \Tr_{\mathrm{in}}X$, of trace norm at most $\norm{\sigma_x - \sigma'_x}_1\norm X_1$. For two circuits with the same predominant function $\norm{\sigma_x - \sigma'_x}_1 \le 4\eta$, so \cref{lem:binary-measurement} bounds the diamond distance of their channels by $4\eta$. \Cref{lem:amplification,thm:main} give security, and the evaluation errs with probability at most $\eta + 2^{-\lambda - 1}$, except with probability $2^{-\lambda - 1}$ over the obfuscation.
\end{proof}

\begin{corollary}[Null-iO with quantum inputs]\label{cor:null-io}
Under the assumptions of \cref{thm:main}, there is an obfuscator, with one-copy evaluation algorithm $\Eval_{\mathrm{null}}$, such that, except with probability $\negl(\lambda)$ over the obfuscation $P$ of a circuit $Q$ with a binary answer, for every state $\rho$ and bit $b$,
\[
  \Pr[\Eval_{\mathrm{null}}(P, \rho) \ne b] \le 2\Pr[Q(\rho) \ne b] + 2^{-\lambda}.
\]
Any two families of null circuits with the same bounds have indistinguishable obfuscations, where $Q$ is null if $\norm{A_Q}_{\op}$ is negligible.
\end{corollary}

\begin{proof}
Pad to $s$ inputs, ignoring the extra wires, amplify, and obfuscate the channel of the amplified circuit at parameter $\lambda + 1$; it is the binary measurement $\mathcal M_{h(A_Q)}$ with outputs $0, 1$. For null circuits $\norm{A_Q}_{\op} \le 1/6$ for large $\lambda$, so $0 \preceq h(A_Q) \preceq \eta I$, since $h$ is increasing. By \eqref{eq:binary-measurement} two null circuits give channels within $2\eta$, and \cref{lem:amplification,thm:main} give security. For correctness, $\Tr(h(A_Q)\rho) \le 2\Tr(A_Q\rho)$ and $\Tr((I - h(A_Q))\rho) = \Tr(h(I - A_Q)\rho) \le 2\Tr((I - A_Q)\rho)$, by \cref{lem:amplification} applied to the spectrum of $A_Q$; the evaluation adds an error of at most $2^{-\lambda - 1}$.
\end{proof}

\subsection{Witness encryption for QMA}\label{sec:we}

Fix a QMA verifier with classical statement $x$ and quantum witness $\rho$. Amplify it as in \cref{sec:classical-output} at $\lambda = \mu$, after first reducing both errors below $1/6$ by a constant number of in-place steps \cite{MW05}, and write $A_x$ for the acceptance effect of the amplified verifier on statement $x$. Call a witness \emph{valid} if the amplified verifier accepts it with probability at least $1 - \eta$; every yes instance has a valid witness. For a Boolean circuit $g$ with $\ell$ output bits, let the circuit $Q_g$ measure the statement register in the computational basis to obtain $x$, run the amplified verifier on $x$ and the witness, and output $g(x)$ on acceptance and $0^\ell$ otherwise. Let $\mathsf P_g$ be the obfuscation of $Q_g$ at parameter $\mu + 1$, with $s$ covering the verifier and the computation of $g$.

\begin{lemma}[The witness program]\label{lem:we-program}
If $g_0, g_1$ agree everywhere except possibly on no instances, then $\mathsf P_{g_0} \approx_{2^\mu, 2^{-\mu}} \mathsf P_{g_1}$ for common bounds. Moreover, except with probability $2^{-\mu}$ over $\mathsf P_g$, one copy of any valid witness suffices to recover $g(x)$ with error at most $2^{-\mu}$.
\end{lemma}

\begin{proof}
On statement $x$ the channel of $Q_g$ is $\mathcal M_{A_x}$ with outputs $0^\ell$ and $g(x)$. On a no instance $\norm{A_x}_{\op} \le \eta$, so by \eqref{eq:binary-measurement} each of the two channels is within $2\eta$ of the constant channel with output $0^\ell$, which is $\mathcal M_0$. On every other statement the two channels coincide. By the first bound of \cref{lem:binary-measurement}, which holds for every reference system, and its second part with $c_x = 4\eta$, the diamond distance is at most $4\eta$, and \cref{lem:amplification,thm:main} give security at parameter $\mu + 1$, hence the claimed bound. For a valid witness the channel outputs $g(x)$ except with probability $\eta$; except with probability $2^{-\mu - 1}$ over the obfuscation, the evaluation adds an error of at most $2^{-\mu - 1}$, and $\eta + 2^{-\mu - 1} \le 2^{-\mu}$.
\end{proof}

\begin{corollary}[Witness encryption for QMA]\label{cor:we}
Under the assumptions of \cref{thm:main}, every QMA promise problem has a witness encryption scheme with classical encryption and ciphertexts, and quantum decryption with one copy of a valid amplified witness. On no instances, encryptions of any two messages of the same polynomial length are $(2^\mu, 2^{-\mu})$-indistinguishable.
\end{corollary}

\begin{proof}
To encrypt a message $M$ under the statement $x^*$, output $\mathsf P_g$ for $g(x^*) = M$ and $g(x) = 0^\ell$ for $x \ne x^*$. To decrypt, recover $g(x^*)$. If $x^*$ is a no instance, the functions for two messages agree everywhere except at the no instance $x^*$. Both claims follow from \cref{lem:we-program}.
\end{proof}

\subsection{Adaptive soundness for QMA}\label{sec:snarg}

\begin{corollary}[Publicly verifiable succinct arguments for QMA]\label{cor:snarg}
Under the assumptions of \cref{thm:main}, every QMA promise problem has a preprocessing succinct non-interactive argument with adaptive soundness against non-uniform QPT provers in the model of Definition~\ref{def:indist} and statistical zero knowledge for valid amplified witnesses. Setup and public verification are classical. The prover uses one such witness and sends $\lambda + 1$ classical bits. On $n$-bit statements, the size of the verification key and the verification time are $\poly(n, \lambda)$, independently of the size of the QMA verifier.
\end{corollary}

The construction combines the encrypted proof of Bartusek and Malavolta \cite[Figure 2]{BM22} with the two candidate proofs of Waters and Wu \cite[Construction 4.1]{WW}. Fix $n = \poly(\lambda)$ and put $\mu = 4(n + \lambda)$ for the witness program. Choose the P-PRF and classical iO parameters so that each comparison below costs $O(\epsilon)$ in acceptance probability, with $\epsilon = 2^{-3(n + \lambda)}$, and $\mathsf{vk}$ is simultaneously correct except with probability $\epsilon$. Pad the verifier to a common size bound that covers the punctured keys and the one-way-function check used below. This bound is polynomial in $n$ and $\lambda$ and independent of the QMA verifier. Separately pad the proving program to a common bound for the witness programs below.

\begin{figure}[ht]
\noindent\fbox{\begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}
\textbf{A preprocessing zero-knowledge succinct argument for QMA.}
\begin{itemize}
  \item $\mathsf{Setup}(1^\lambda)$. Sample independent P-PRFs $S, F_0, F_1$ on $n$ bits, with output lengths $1$, $\lambda$, $\lambda$. Define
  \[
    g(x) = \bigl(S(x), F_{S(x)}(x)\bigr), \qquad \mathsf V(x, (b, y)) = [y = F_b(x)].
  \]
  Output $\mathrm{CRS} = (\mathsf{vk}, \mathsf{pk})$, where $\mathsf{vk} = \iO(\mathsf V)$ and $\mathsf{pk} = \mathsf P_g$, with independent coins.
  \item $\mathsf{Prove}(\mathrm{CRS}, x, \rho)$. Recover $\pi = g(x)$ using $\rho$ as in Lemma~\ref{lem:we-program}, and output $\pi$.
  \item $\mathsf{Verify}(\mathsf{vk}, x, \pi)$. Reject malformed inputs; otherwise output $\mathsf{vk}(x, \pi)$.
\end{itemize}
\end{minipage}}
\end{figure}

\begin{lemma}[Proofs with the other selector bit]
Under the assumptions of \cref{thm:main}, every non-uniform QPT adversary given the CRS has negligible probability of producing an accepted proof $(b,y)$ for a statement $x$ with $b \ne S(x)$.
\end{lemma}

\begin{proof}
We adapt the verifier hybrids of Waters and Wu \cite[Lemmas 4.6 and 4.14]{WW}. Draw the key $K$ of the injective one-way function of Lemma~\ref{lem:injective-owf} on $\lambda$ bits and draw a uniform $y^* \in \{0,1\}^\lambda$. Put $z^* = f_K(y^*)$. In every hybrid we test whether the adversary's output satisfies $b \ne S(x)$ and is accepted by the published verifier. At a cutoff in lexicographic order, the verifier tests
\[
  f_K\bigl(y \oplus F_b(x)\bigr) = z^*
\]
for statements before the cutoff with $b \ne S(x)$. On all other inputs it keeps the original test $y = F_b(x)$. The first cutoff uses the original verifier circuit. The last cutoff uses the one-way-function check on the branch $b \ne S(x)$ at every statement.

Fix the data $K,y^*$ with $f_K$ injective. To move the cutoff past one statement $x^*$, fix $S$ and put $b^* = 1 - S(x^*)$. Puncture $F_{b^*}$ at $x^*$ in both programs and hardwire $F_{b^*}(x^*)$ at the affected verifier input. This preserves the verification function. It also preserves $g$ on every input, since $g(x^*)$ uses $F_{S(x^*)}(x^*)$. Classical iO and Lemma~\ref{lem:we-program} therefore justify the two replacements. By P-PRF security, the hardwired value can now be replaced by a uniform $r \in \{0,1\}^\lambda$ independent of the punctured key.

Replace the test $y = r$ at $(x^*, b^*)$ by $f_K(y \oplus (r \oplus y^*)) = z^*$. Injectivity makes these tests equivalent on every input, so classical iO justifies the change. The value $r \oplus y^*$ is again uniform and independent of the punctured key. Use P-PRF security in reverse to replace it by $F_{b^*}(x^*)$, then restore the full key in both programs. The restored programs give the next cutoff.

The puncturing point and branch are fixed before each P-PRF challenge. Each reduction constructs the remaining CRS from classical data, runs the adversary once, and tests its classical output using $S$ and the published verifier. Thus the stated post-quantum guarantees apply to each comparison. A verifier needs only the current cutoff and keys, so its circuit size is polynomial. The sum over the $2^n$ statements costs $O(2^n\epsilon)$ for every fixed $K,y^*$ with $f_K$ injective. Averaging over the common draw of $K,y^*$ adds the negligible probability of a noninjective key once.

A reduction given $(K,z^*)$ can generate the final CRS using the one-way-function check at every statement on the branch $b \ne S(x)$. By simultaneous correctness, an accepted proof on that branch gives a preimage $y \oplus F_b(x)$, except with probability $\epsilon$. The reduction runs the adversary once and has polynomial size, so Lemma~\ref{lem:injective-owf} bounds its success by a negligible function. This proves the claim.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:snarg}]
\emph{Completeness and statistical zero knowledge.} By Lemma~\ref{lem:we-program} and the correctness of iO, with overwhelming probability over the setup every valid amplified witness yields the accepting proof $g(x)$ with overwhelming probability. The simulator runs the setup, keeps the keys, and outputs $g(x)$. Even in the presence of a reference system, the trace distance $\tfrac12\norm{\cdot}_1$ between a real and a simulated proof is at most the probability that the prover outputs something other than $g(x)$, since forgetting the proof leaves the reference unchanged. Summing over polynomially many adaptively chosen requests with valid witnesses gives a negligible distance.

\emph{Adaptive soundness.} Let $\cA$ output $(x,b,y)$ after seeing the CRS, and count only well-formed outputs. For a fixed no instance $x^*$ let $E$ be the event that $x = x^*$ and $\mathsf{vk}(x,(b,y)) = 1$, and let $E' = E \cap \{b \ne S(x^*)\}$. In the proving program, puncture $S$ at $x^*$ and set $g(x^*) = 0^{\lambda+1}$. Since $x^*$ is a no instance, Lemma~\ref{lem:we-program} bounds the change in each event probability by $O(\epsilon)$. The verifier uses only $F_0$ and $F_1$, so after puncturing, $S(x^*)$ occurs only in the test of $E'$. P-PRF security lets us replace it there by an independent fair bit. In that experiment $\Pr[E'] = \Pr[E]/2$. Returning to the real experiment and summing over all no instances gives
\[
  \Pr[x \in L_{\mathrm{no}},\ \mathsf{vk}(x,(b,y)) = 1]
  \le 2\Pr[\mathsf{vk}(x,(b,y)) = 1,\ b \ne S(x)] + O(2^n\epsilon).
\]
The preceding lemma bounds the first term by a negligible function, and $2^n\epsilon$ is negligible. Each reduction fixes one $x^*$ non-uniformly, so the sum does not require a procedure for deciding membership in $L_{\mathrm{no}}$.
\end{proof}

\subsection{Publicly verifiable proofs of quantumness}\label{sec:poq}

\begin{corollary}[Proofs of quantumness {\cite[Theorem 4.7]{GGHL26}}]\label{cor:poq}
Under the assumptions of \cref{thm:main}, if $\mathsf{BQP} \not\subseteq \mathsf{i.o.BPP}$, there is a publicly verifiable two-message proof of quantumness with classical communication, overwhelming completeness, and negligible soundness error against uniform classical PPT provers.
\end{corollary}

Let $f_\lambda$ be a one-way function with input length $t = t(\lambda)$, which exists by \cref{lem:lf-owf}. Write $\cO(C)$ for the pseudo-deterministic obfuscation of \cref{cor:pseudo-det}, and $C_b$ for the circuit with no input that outputs the bit $b$, all with a common polynomial size bound.

\begin{figure}[ht]
\noindent\fbox{\begin{minipage}{\dimexpr\textwidth-2\fboxsep-2\fboxrule\relax}
\textbf{A publicly verifiable proof of quantumness} \cite[Figure 3]{GGHL26}.
\begin{itemize}
  \item \textbf{Challenge.} The classical verifier samples $b \leftarrow \{0,1\}^t$ and sends $(P_1, \dots, P_t, y)$, where $P_i \leftarrow \cO(C_{b_i})$ with independent coins and $y = f_\lambda(b)$.
  \item \textbf{Response.} The quantum prover evaluates each $P_i$ and returns the resulting string $b'$.
  \item \textbf{Public verification.} Accept if and only if $b' \in \{0,1\}^t$ and $f_\lambda(b') = y$.
\end{itemize}
\end{minipage}}
\end{figure}

\begin{proof}[Proof of \cref{cor:poq}]
\emph{Hiding the bits from classical algorithms.} Here $L \in \mathsf{i.o.BPP}$ means that some uniform randomized polynomial-time algorithm decides $L$ with probability at least $2/3$ on every input of infinitely many lengths; this is \cite[Definition 4.2]{GGHL26}. As in \cite[Lemma 4.4]{GGHL26}, fix $L \in \mathsf{BQP} \setminus \mathsf{i.o.BPP}$. For $x \in \{0,1\}^\lambda$, let $Q_x$ be the amplified decision circuit for $L$ with $x$ hardwired, padded to the common size bound. It has no input and predominant output $L(x)$, so by \cref{cor:pseudo-det}, $\cO(Q_x)$ and $\cO(C_{L(x)})$ are indistinguishable, uniformly over the choice of $x$. Suppose a uniform classical PPT algorithm distinguishes $\cO(C_0)$ from $\cO(C_1)$ with gap at least $1/q(\lambda)$ for infinitely many $\lambda$. On input $x$, estimate its acceptance probabilities on $\cO(Q_x)$, $\cO(C_0)$ and $\cO(C_1)$ to within $1/(8q(\lambda))$ by independent sampling; $\Obf$ is classical, so these obfuscations can be sampled. Returning the bit whose estimate is closer to the first decides $L$ with probability at least $2/3$ on every input of infinitely many lengths, which contradicts $L \notin \mathsf{i.o.BPP}$.

\emph{Completeness and soundness.} Completeness follows from \cref{cor:pseudo-det} by a union bound over the $t$ programs. For soundness, keep $y$ fixed and replace the programs one at a time by independent obfuscations of $C_0$. A uniform distinguisher samples $b$ and an index $i$, uniform up to an exponentially small error by rejection sampling with a capped number of trials, places its challenge at position $i$ if $b_i = 1$ and a fresh $\cO(C_0)$ otherwise, fills the positions before $i$ with fresh obfuscations of $C_0$ and the positions after $i$ as in the protocol, runs the classical prover and tests acceptance. Its gap is the total change in acceptance probability divided by $t$, so the change is negligible. In the final hybrid the programs do not depend on $b$, so an inverter given $y = f_\lambda(b)$ for uniform $b$ can generate the whole challenge. Every accepting response is a preimage of $y$, so the final acceptance probability is negligible.
\end{proof}

%% file: generated-2/sec/lean.tex
\section{Formalisation}\label{sec:lean}

The proofs are being formalised in Lean~4 with Mathlib, in the folder \texttt{lean} next to this paper. The formalisation covers \cref{thm:main}, including its security proof, and \cref{cor:unitary-io}; the applications of \cref{sec:apps} are not formalised. Operators are complex matrices indexed by finite types, with the operator norm, and adversaries are modelled as in the formalisation of the cited cryptographic results \cite{CN128}, which is reused. This section will list the statements that are proved, and the commit at which they were checked, once the formalisation is complete.